\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.38in,top=1in,bottom=1in,headheight=15pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm,mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage{microtype,enumitem,booktabs,xcolor,fancyhdr,hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{array}
\definecolor{pine}{HTML}{12504E}
\definecolor{nav}{HTML}{1C4668}
\hypersetup{pdfsubject={Version 3.0, 1 January 2027},colorlinks=true,linkcolor=nav,citecolor=pine,urlcolor=pine,pdfauthor={Jared Tilton-Linder},pdftitle={Complex quantum statistics from reciprocal information exchange},bookmarksnumbered}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\mA}{\mathfrak g_A}\newcommand{\mB}{\mathfrak g_B}
\newcommand{\kA}{\mathfrak k_A}\newcommand{\kB}{\mathfrak k_B}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\HH}{\mathbb H}
\newcommand{\Span}{\operatorname{span}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\operatorname{id}}\newcommand{\ad}{\operatorname{ad}}\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\U}{\mathcal U}\newcommand{\Obs}{\mathcal O_A}
\setlist{itemsep=.35ex,topsep=.7ex}
\begin{document}
\begin{center}
{\sffamily\bfseries\color{nav}\fontsize{20}{24}\selectfont
Complex quantum statistics from\\[3pt] reciprocal information exchange\par}
\vspace{.75em}
{\large Jared Tilton-Linder\par}
\vspace{.35em}
{\sffamily\small
\href{https://orcid.org/0009-0000-7085-6646}{ORCID 0009-0000-7085-6646}
\quad\textperiodcentered\quad
\href{https://github.com/jlinder8787/reciprocal-information-exchange}{GitHub repository}
\quad\textperiodcentered\quad Version 3.0 \quad 1 January 2027\par}
\end{center}

\begin{abstract}
When do reversible interactions determine the quantum statistics of two systems? We allow joint states that agree on all pairs of local tests. Each local state difference must be detectable at the opposite output after some sequence of interactions. At one designated output, the sender, states with the same table of product probabilities must remain indistinguishable after every such sequence. We also exclude nonconstant local observables conserved by all the interactions.

In a finite-dimensional circuit model with continuously generated interactions, unrestricted local effects and conditioning, we derive complex density matrices at both sites, the full quantum cone of joint tables and unitary conjugation on tables from independent preparations. The proof classifies a common orbit of sender observables across matrix representations. A Lean~4 formalization of this classification uses an alternative higher-rank argument.

We then characterize which interaction families guarantee correct table predictions through arbitrary local interventions in \emph{every} compatible realization. This holds exactly when transported sender tests distinguish all tables. If they miss any direction, resets on either preassigned site can expose a failure in a suitable realization. In an example with two local qubits and an additional joint record, identical tables lead to opposite certain outcomes while the sender remains protected. A separate sufficient condition uses continuity after discarding one fresh probe per interaction under a common bilinear placement rule.
\end{abstract}

\section{Introduction}

Prepare two systems independently, let them interact and measure just one output. Can a change at the other input be detected? Now imagine preparing the pair in two ways that agree on every pair of local measurements. Can the same apparatus reveal which preparation was used? The first question concerns information transmitted between the sites. The second concerns information absent from their joint table of local probabilities.

We require an affirmative answer to the first question for every local difference, in both directions. The probe and the interaction sequence may depend on the difference to be detected. For the second question we require a negative answer at one designated output, called the \emph{sender} by the convention of forward transmission. We call this condition \emph{sender protection}.

\paragraph{Why protect one output?}
Suppose an experimenter calibrates a readout by recording the input table and the sequence of pulses. A prediction for that readout is well defined only if two preparations with the same table give the same reading. Sender protection imposes exactly this requirement for all local tests at one output. The other output may still reveal a hidden difference. Even a device that locally resets one wire can alter what a later pulse reveals. This is why the set of allowed histories matters.

Protection is an independent physical assumption. A reversible interaction in real quantum theory can convert a correlation invisible to product tests into a local signal (Appendix~\ref{app:independence}). Conversely, an extra joint record can remain accessible to a joint test even when protection holds and every table prediction composes (Section~\ref{sec:discussion}). Thus the assumption has observable consequences while leaving open whether local tomography holds.

\paragraph{Two questions and two results.}
Theorem~\ref{thm:main} reconstructs the local state spaces, the possible joint probability tables and the dynamics of the specified contacts from independent starts. The sites may differ. A key step, Theorem~\ref{thm:matrix}, determines both local matrix fields and their relative orientation from a common expression for the transported tests of just one site. We do not assume that the entire space of product observables is invariant.

Theorem~\ref{thm:uniform} concerns what these data determine about later experiments. Fix the unitary action of \emph{every} contact sequence on independent starts. Two physical realizations of that same family may disagree after an intervention. We prove that a single linear span computed from the family decides whether all compatible realizations agree with the table predictions. The converse is constructive. Every missing direction permits a discrepancy in a realization that still satisfies protection on its entire state space. This result can be read independently of the reconstruction.

\paragraph{Relation to reconstruction results.}
Hardy's axioms \cite{Hardy} relate the number of state parameters to the number of distinguishable states. Masanes and M\"uller \cite{MM} require local tomography, and Chiribella, D'Ariano and Perinotti \cite{CDP} combine local distinguishability with purification and other operational axioms. Here the table can have many physical preimages. The first task is to determine the cone of tables and whether the specified linear insertion is positive on that cone.

Homogeneity and pure transitivity already have strong implications for Jordan structure \cite{BUW}. Barnum and Wilce \cite{BW} use Jordan composites, local tomography and a qubit in their selection of complex quantum systems. The structure of composites of Euclidean Jordan algebras and the relative-transpose alternative are developed in \cite{BGW}. The ball-interaction theorems of \cite{Ball} constrain continuous dynamics under additional local and composite structure. Here neither system is initially known to be a ball, and the chosen controls need not include local rotations. In contrast to quantum probe control \cite{Kato}, even the matrix representation of the accessible observables must be obtained. Reconstructions with purification and local equivalence \cite{Nakahira} address a larger operational conclusion. The frame and determination assumptions of \cite{Zhou} also differ from the exchange tests here.

The distinction between entangling and reading out is important. In the hybrid construction of \cite[Sections 2--5]{Nistal}, unitary dynamics can entangle the quantum factors, while the two disk coordinates at a site rotate locally. Varying these coordinates alone leaves the opposite output unchanged under the indicated connected controls. Such contact families fail reciprocal readout. The embedding theorem of Garner and M\"uller \cite{Garner,MG} characterizes models admitting quantum embeddings. Here the problem includes deriving a representation in which the interaction itself has the required matrix form.

The intervention problem is related to descent of transformations through locally tomographic shadows \cite{Shadows}. The failure of prediction with restricted interventions is familiar from the theory of processes with memory \cite{Pollock,Milz,Taranto}. Here histories consist of specified pair contacts interspersed with actual local operations, which may differ as extended operations despite having the same isolated action. The universal criterion asks what the observed contact family forces across realizations. A reset of one wire is only a partial replacement of the observed system.

\paragraph{Readout, calibration and prior work.}
Reciprocal readout allows the detecting interaction to depend on the state difference. Compare the calibrated transmission and response hypotheses in Li's monograph \cite[Theorems~69.34 and~77.1]{Li137} and guide \cite{LiGuide}.
The short exchange in \cite[Theorem~2]{Li13258} implements a swap on identical systems, preserves equality of product tables along the path and satisfies a length bound.
The projected instruments of \cite[Theorem~1]{Li13249} use jointly irreducible marginal responses, a curvature condition and extensions of the dynamics.

We require no single sequence of contacts that transmits every state. Only one output must remain insensitive to hidden differences on all joint inputs.
The single two-qutrit pulse in Appendix~\ref{app:drift} passes these tests even though both marginal velocity families preserve a common nonzero proper subspace.
It follows that irreducibility of those initial responses cannot be inferred from our hypotheses for the given pulse. Instead we use the common orbit of sender observables to identify both local fields and align the relative orientations across blocks (Theorem~\ref{thm:matrix}).

We draw on Li's local slices \cite{Li03937}, minimum projections, bounded conjugations and treatment of idle systems \cite{Li05347}, and analysis of matrix multiplicities \cite{Li05341}.
Li's argument in \cite[Lemma~11]{Li05347} uses a continuous semigroup on the extension. Under a common bilinear placement rule, Theorem~\ref{thm:probe} uses a limit on the original pair. After discarding a fresh probe, the induced map must tend to the identity as the pulse duration tends to zero.

Li gives the reachable-space criterion for prediction in a fixed realization \cite[Eq.~(69.64) and following discussion]{Li137}.
His marked pairs \cite[Proposition~13]{Li05347} and moving record \cite[Proposition~69.151]{Li137} illustrate how additional joint information can affect later readings.
Theorem~\ref{thm:uniform} fixes the observed family and asks when predictions hold in \emph{every} compatible realization.
Whenever the transported sender tests miss a table direction, we construct a protected realization in which resets at either preselected site expose a discrepancy starting from independent preparations.

\paragraph{Proof strategy.}
We first turn a local marginal identity into a family of positive quadratic polynomials in a variable detector setting. Their spectral factors provide reversible filters up to scale. Ordered derivatives make the orbit of the mass row open. This yields the Jordan cones. The filters are mathematical limits of scaled outcomes whose physical success probabilities may go to zero. Next we retain the part of the pair seen by the mass after generated filters. Joint frame weights and a compact stabilizer put this quotient in matrix form. The classification in Theorem~\ref{thm:matrix} is independent of how the quotient was obtained. It uses the fact that \emph{all} translates of the sender occupy the same product space. A forbidden representation would force controlled gates, a multiplicative partial adjoint on their group and ultimately commuting sender coefficients. This contradicts readout. A separate stabilizer argument lifts entangled projectors through the specified insertion.

Sections~\ref{sec:intervention}--\ref{sec:continuity} can be read independently assuming the resulting table law. Two mechanisms give descent. Transported sender tests can determine the whole table, or continuity of a physical procedure can supply enough reversible filters on the original physical pair. The latter proof uses a limiting argument that does not differentiate an unknown placement.

\paragraph{Two proofs of the classification.}
After reducing the problem to an irreducible space of odd directions, the main proof uses a polynomial current algebra to organize the commuting directions. Appendix~\ref{sec:alternative} gives the alternative argument used in the Lean formalization. It keeps two commuting directions and follows their matrix entries in a common receiver basis. The verification note on page~\pageref{sec:verification} identifies the formal hypotheses and the precise scope of the check.

\clearpage
\setcounter{tocdepth}{1}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\normalsize
\renewcommand*\contentsname{Contents}
\tableofcontents
\endgroup

\medskip
\subsection*{Three statements about prediction}
\noindent
Write $\pi$ for the observed table, $\iota$ for the insertion of products and $g$ for a word of contacts. A bar denotes replacement of each letter by its predicted table action. The domain of the equality is part of each result.

\smallskip
{\small\noindent\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule
\textbf{Equality} & \textbf{What is fixed and what may vary}\\\midrule
$\pi g\iota=\mathcal U_g$ &
Start with independent preparations and use contacts alone. Theorem~\ref{thm:main} determines the action of every such word.\\
$\pi w\iota=\bar w$ &
Allow contacts and local interventions. Proposition~\ref{prop:reach} tests this in one realization. Theorem~\ref{thm:uniform} asks when it holds in all compatible realizations of the same contact family.\\
$\pi gz=\mathcal U_g\pi z$ &
Allow an arbitrary initial physical state $z$. Theorem~\ref{thm:probe} gives a sufficient experimental condition. The local placement identities then give the corresponding law for all $w$.\\
\bottomrule
\end{tabular}}

\smallskip
\noindent
The example in Section~\ref{sec:clock} satisfies the first equality and violates the second. The third implies both. A realization satisfying all three can still have distinct physical states with identical tables (Section~\ref{sec:discussion}).
\clearpage
\section*{Proof map and notation}\phantomsection\label{sec:map}
\addcontentsline{toc}{section}{Proof map and notation}
\noindent
The upper path derives the table law from the circuit assumptions and the three tests on contacts. The two lower paths address later interventions under different hypotheses. Readers interested only in prediction can start with the table law and the assumptions listed at the beginning of Section~\ref{sec:intervention}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 box/.style={draw=nav!50, fill=nav!3, rounded corners=2pt, inner sep=4pt, minimum height=1.16cm,align=center,font=\sffamily\small,text width=4.33cm},
 wide/.style={box,draw=pine!70,fill=pine!6,text width=14.95cm,minimum height=1.01cm},
 low/.style={box,text width=7.10cm,minimum height=1.54cm},
 flow/.style={-{Stealth[length=2mm]},line width=.65pt,draw=nav!85}]
\node[box] (a) at (-5.28,0) {\textbf{Circuit assumptions}\\Readout, protection, scores\\\S\ref{sec:setup}};
\node[box] (b) at (0,0) {\textbf{Local geometry}\\Filters and Jordan cones\\Theorem~\ref{thm:local}};
\node[box] (c) at (5.28,0) {\textbf{Matrix quotient}\\Common sender rows\\Theorem~\ref{thm:quotient}, Prop.~\ref{prop:blocks}};
\node[box] (d) at (5.28,-2) {\textbf{Classification}\\Fields and orientations\\Theorem~\ref{thm:matrix}};
\node[box] (e) at (0,-2) {\textbf{Positive insertion}\\Lift entangled projectors\\Theorem~\ref{thm:insertion}};
\node[box, draw=pine,fill=pine!6] (f) at (-5.28,-2) {\textbf{Table law}\\$\pi g\iota=\mathcal U_g$\\Theorem~\ref{thm:main}};
\node[wide] (g) at (0,-3.9) {\textbf{Interventions}\enspace Positive sections and reachable inputs in a fixed realization\\Theorem~\ref{thm:section} and Proposition~\ref{prop:reach}};
\node[low] (h) at (-3.94,-5.91) {\textbf{Fix a family of table motions}\\An exact criterion across realizations\\Theorem~\ref{thm:uniform}};
\node[low] (i) at (3.94,-5.91) {\textbf{Fix a physical placement}\\A sufficient discarded-probe test\\Theorem~\ref{thm:probe}};
\foreach \a/\b in {a/b,b/c,c/d,d/e,e/f} \draw[flow] (\a) -- (\b);
\draw[flow] (f.south) -- (f.south |- g.north);
\draw[flow] (h.north |- g.south) -- (h.north);
\draw[flow] (i.north |- g.south) -- (i.north);
\end{tikzpicture}
\end{center}
\noindent
\textbf{Inside Theorem~\ref{thm:matrix}.} Sections~\ref{sec:spin}--\ref{sec:symmetric} reduce the problem to commutation on irreducible summands. For the last step, read Section~\ref{sec:axial} and Section~\ref{sec:currents}, or take the matrix-entry argument in Appendix~\ref{sec:alternative}. Both paths return to Section~\ref{sec:insert}.

\medskip
{\small\noindent
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.21\linewidth}p{.625\linewidth}r@{}}
\toprule
\textbf{Symbols}&\textbf{Meaning}&\textbf{Section}\\\midrule
$A,B,V$ & Sender, receiver and physical pair spaces & \ref{sec:setup}\\
$u,v,m_V$ & Mass rows on $A,B,V$, respectively & \ref{sec:setup}\\
$T,\mathcal T$ & Real product space $A\otimes_\R B$ and table cone $\pi V_+$ & \ref{sec:setup}\\
$\iota,\pi,H$ & Insertion into $V$, table map onto $T$, and $\ker\pi$ & \ref{sec:setup}\\
$a_0,b_0,a,b$ & Table marginals and physical marginals $a_0\pi,b_0\pi$ & \ref{sec:setup}\\
$g,\mathcal U_g$ & Contact word and its reconstructed action on tables & \ref{sec:setup}\\
$\widetilde F,D_F$ & Placed local event and corresponding map on tables & \ref{sec:setup}\\
$Q_D,\mathfrak g_D$ & Rescaled event cone and filter Lie algebra on system $D$ & \ref{sec:local}\\
$P,U$ & Minimum projection and range $U=PV$ & \ref{sec:local}\\
$J_s,r_g(x)$ & Block representation and common transported row & \ref{sec:algebra}\\
$\Gamma,\mathfrak k,\mathfrak p$ & Partial adjoint and the even and odd spaces in Section~\ref{sec:symmetric} & \ref{sec:delta}--\ref{sec:symmetric}\\
$d,m,D$ & Complex local orders and joint order $D=dm$ & \ref{sec:insert}\\
$\Obs,R,N$ & Sender test span, reachable space and unobservable space & \ref{sec:intervention}\\
\bottomrule
\end{tabular}}
\clearpage
\section{The experiment and the conclusions}\label{sec:setup}

A system is a finite-dimensional real vector space with a closed pointed generating cone and a strictly positive linear functional called mass. Its mass-one base is compact. States may be subnormalized. Effects are linear functionals between zero and mass in the dual order. An event is a physical outcome of a procedure. Its isolated map is positive and mass nonincreasing. We use the same symbol for the event and this map when no ambiguity arises. A channel preserves mass. A row means a linear functional without the bounds of an effect.

\paragraph{Sites and tables.}
Let $A,B$ be two nonscalar sites with mass rows $u,v$ and let $V$ be their physical pair with mass $m_V$. Every normalized local state can be prepared, also as a private input to a circuit. All local effects are available. Write $T=A\otimes_\R B$ and take linear maps
\[
 \iota:T\longrightarrow V,\quad \pi:V\longrightarrow T,\quad
 \pi\iota=I,\qquad m_V=(u\otimes v)\pi .
\]
The vector $\iota(x\otimes y)$ is an independent preparation, positive for positive $x,y$. The product table $\pi z$ gives every product probability by contraction with local effects. Conditioning on a local effect contracts the table against it, giving a positive state on the other site. Hence
$\mathcal T=\pi V_+$ lies between the cone generated by positive products and the cone nonnegative on product effects. It is closed by compactness of the normalized image. Put
\[
 H=\ker\pi,\qquad a_0=I\otimes v,\quad b_0=u\otimes I,\qquad
 a=a_0\pi,\quad b=b_0\pi .
\]
Local tomography would say $H=0$. Even positivity of $\iota$ on $\mathcal T$ has yet to be proved.

\paragraph{Circuit rules.}
Allow independent preparation, conditioning, discard, composition, classical randomization and coarse graining of outcomes. These are finite linear circuits, with disjoint actions commuting and probabilities obtained by mass. Every local event $F$, including one built with private ancillary systems, tests and contacts, can act with the other wire idle. Its actual placement $\widetilde F$ satisfies
\begin{equation}\label{eq:lifts}
 \widetilde F\iota=\iota D_F,\qquad \pi\widetilde F=D_F\pi ,
 \qquad D_F=F\otimes I\ \text{or}\ I\otimes F .
\end{equation}
These conditions hold separately for each realization of $F$. Equality on isolated inputs need not imply equality of placements. A circuit touching both wires does not count as local merely by satisfying these identities. Compositions are understood branchwise, including conditional preparations. Physical event sets need not be closed.

\paragraph{Contacts.}
A finite list of normalized one-parameter groups $e^{tX}$ is available on the pair for both signs near zero. Use $g$ for a word of contacts, including the empty word, with the rightmost operation first. All real times follow by repetition. Reversal and continuity here concern the isolated pair. The closure $G$ is a compact connected Lie group. Each map and its inverse takes a normalized basis into a compact set, so limits stay invertible and preserve the cone in both directions. The generated subgroup is path connected. We impose the following conditions only for the specified words.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \textbf{Reciprocal readout.} For each $0\ne w\in\ker u$ there are a word $g$ and a normalized $y$ with $bg\iota(w\otimes y)\ne0$. For each $0\ne z\in\ker v$ there are a word $g$ and a normalized $x$ with $ag\iota(x\otimes z)\ne0$. These are forward and reverse readout, respectively.
\item \textbf{Sender protection.} $agH=0$ for every word $g$.
\item \textbf{No conserved local score.} A row $\alpha$ on $A$ satisfying $\alpha ag\iota=\alpha a_0$ for every $g$ is proportional to $u$. A row $\beta$ on $B$ satisfying $\beta bg\iota=\beta b_0$ for every $g$ is proportional to $v$.
\end{enumerate}
Every mass-zero direction is a scaled difference of normalized states. Thus (2) compares any two pair preparations agreeing on all product effects. It tests only the sender after exchange. Equalities extend to $G$ by continuity.

Finiteness of the list is a convenience. In an arbitrary collection the two separation tests and the two score tests each specify an intersection of kernels in a finite-dimensional space. Finitely many words already realize these intersections, by successively decreasing dimension. Their letters form a sufficient list. In the proof below one may also use the entire collection, since only finite products, their closure and linear spans in fixed finite dimensions enter.

\begin{theorem}[Reconstruction on the table]\label{thm:main}
Under the circuit assumptions and conditions \textup{(1)}--\textup{(3)} above there are trace coordinates
\[
 A=\Herm_d(\C),\quad B=\Herm_m(\C),\quad T=\Herm_{dm}(\C),\quad d,m\ge2 ,
\]
using the ordinary tensor identification on products. Both local cones and $\mathcal T$ are exactly the positive semidefinite cones. The specified $\iota$ is positive on this entire table cone. There is a continuous representation $g\mapsto\U_g$ by unitary conjugations with
\[
 \pi g\iota=\U_g,\qquad ag=a_0\U_g\pi,\qquad
 \pi g|_{PV}=\U_g\pi|_{PV}
\]
for every minimum projection $P$ of Lemma~\ref{lem:minimum}. These are least-rank idempotents among limits of rescaled pair events fixing both insertion and readout. For each pulse $\U_{\exp(tX)}=\Ad_{\exp(-itH_X)}$ with $H_X$ Hermitian, unique up to an additive scalar. Here $\Ad_U x=UxU^*$. In matrix coordinates $m$ denotes the receiver order. We retain $m_V$ for the mass row and its restriction to a subspace.
\end{theorem}

\paragraph{Dependencies.}
Section~\ref{sec:local} uses reverse readout first to span receiver rows, then a return identity and forward readout to span sender rows. The score tests remove invariant summands. Section~\ref{sec:quotient} transfers the protected rows to a matrix quotient without assuming positivity on entangled inputs. In Sections~\ref{sec:algebra}--\ref{sec:currents} the reverse rows generate the receiver algebra, while forward readout excludes every remaining representation with commuting sender coefficients. Only Section~\ref{sec:insert} identifies the positive lift with the original insertion. This order matters because surjectivity of an ordered quotient by itself gives no such identification.

Positive sections and the meaning of the restrictions on the initial state are treated in Section~\ref{sec:intervention}. Theorem~\ref{thm:uniform} gives a criterion uniform over realizations and Theorem~\ref{thm:probe} a separate physical sufficient condition.
\section{Conditional events and the local cones}\label{sec:local}

For a system $D$ write $Q_D$ for the closure, in real matrix coordinates, of the nonnegative multiples of its physical endomorphism events. It is a convex cone closed under composition by randomization, coarse graining and continuity. Each member preserves the state cone. A nonzero limit can require success probabilities tending to zero. Write $\mathfrak g_D$ for the Lie algebra of the relatively closed group
\[
 \{F\in\mathrm{GL}(D): F,F^{-1}\in Q_D\}
\]
and $K_D$ for the identity component of the mass stabilizer in that group, with Lie algebra $\mathfrak k_D$. We call the displayed group the filter group and its elements filters. Scalars belong to $\mathfrak g_D$. Positive mass-preserving maps are uniformly bounded by evaluating them on a basis of normalized states. This applies also to the inverses in the stabilizer, which is therefore compact. We use the closed subgroup theorem, elementary Lie theory and the standard finite-dimensional representation results in \cite{LocalKnapp}.

A Euclidean Jordan algebra is a finite-dimensional real unital commutative algebra with $x^2\circ(x\circ y)=x\circ(x^2\circ y)$ and a positive definite inner product for which every multiplication $L_x y=x\circ y$ is symmetric. Its order is given by the cone of squares. The Jordan trace assigns value one to each primitive idempotent. An idempotent is primitive if nonzero and not a sum of two nonzero orthogonal idempotents, where orthogonality means zero product. A frame is a complete list of mutually orthogonal primitive idempotents summing to the unit.

\begin{theorem}[Local geometry]\label{thm:local}
Under the hypotheses of Section~\ref{sec:setup}, both sites are simple Euclidean Jordan algebras in linear coordinates identifying their units of mass with Jordan trace. For each site the entire connected cone automorphism group lies in its rescaled event cone.
\end{theorem}

We prove this in stages. The main issue is to obtain the tangent space of the orbit of the mass row. A linear span of observable trajectories, even when full, need not give that tangent space.

\subsection{Two reductions of the experiment}

For a two-sided differentiable path $S(t)\in Q_V$ with $\pi S(0)\iota=I$, its derivative on products satisfies
\begin{equation}\label{eq:slice}
 \pi S'(0)\iota\in\mA\otimes\mB .
\end{equation}
Indeed, putting a state $y$ and effect $f$ on $B$ with $f(y)>0$, the slice divided by $f(y)$ has form $I+tZ+o(t)$ in $Q_A$. Its $n$th power at $t/n$ tends to $e^{tZ}$ for both signs, so $Z\in\mA$. This uses the local event rule also for slices of limits, by continuity. Undo the scalar division and approximate zero denominators by mixing with an interior state, omitting the zero effect. Inputs and effects span, so the derivative belongs to $\mA\otimes\operatorname{End}(B)$. Intersect with the exchanged constraint using linear complements. This is the conditional filter method of \cite{Li03937,Li05347}.

For a listed generator $X$ put $D_X=\pi X\iota$. For an expression $g=\prod_j e^{t_jX_j}$ let $D(g)=\prod_j e^{t_jD_{X_j}}$ in the same order. Then
\begin{equation}\label{eq:prefix}
                         ag=a_0D(g)\pi .
\end{equation}
In fact every prefix row $ah$ factors through $\pi$. Differentiating all its parameters at zero gives the same factorization for $aX_1\cdots X_k$, with arbitrary order and repetitions. Appending the next letter and evaluating on $\iota$ therefore multiplies the table coefficient on the right by $D_{X_{k+1}}$. Exponentiating proves the formula. It gives no corresponding formula for $bg$.

\begin{lemma}[Minimum range and simultaneous lifts]\label{lem:minimum}
The set $\mathcal P=\{S\in Q_V:S\iota=\iota,\ \pi S=\pi\}$ contains an idempotent $P$ of least rank among all its elements. On any such $U=PV$, the two local filter groups have continuous commuting lifts intertwining both the insertion and the table, with invertible lifts and inverses in the compressed event cone.
\end{lemma}
\begin{proof}
This refines the minimum-rank construction of \cite[Lemma~5]{Li05347}. The set $\mathcal P$ is a nonempty compact convex semigroup since its members preserve mass. The Ces\`aro means of positive powers of a least-rank member converge to the projection onto its fixed space by power boundedness and Jordan normal form. Rank cannot increase since all images lie in the initial range. Thus this projection is as claimed. Give $U$ the cone $PV_+=U\cap V_+$ and define $Q_U$ by $S\in Q_U$ if $SP\in Q_V$, regarding outputs in $V$. Write $\mathfrak h_U$ for its filter Lie algebra. A member of $Q_U$ fixing insertion and table must be identity, since its fixed-space projection extended by $P$ belongs to $\mathcal P$ and must have full rank on $U$.

For a local filter with inverse in the rescaled cone, approximate it by rescaled events and take their actual lifts. Their output masses on normalized joint inputs are bounded by the known local action on the marginal. A subsequence thus converges. Compress the limit by $P$ and repeat with the local inverse. The two possible compositions fix both data, so are identity. The same inverse works with any choice of the first lift, proving uniqueness on $U$. Products and commutation follow by uniqueness, and convergence along any convergent sequence follows by the same uniform bound and uniqueness of subsequential limits. Continuous Lie group homomorphisms are smooth. We use hats for the resulting Lie lifts, which send each scalar identity to $I_U$.
\end{proof}

Henceforth fix any such $P$, write $H_U=H\cap U$ and restrict rows to $U$ where appropriate. The limits of $(P e^{tX/n}|_U)^n$ give
\[
 Y_X=PX|_U\in\mathfrak h_U,\qquad \pi Y_X\iota=D_X .
\]
For $Z\in\mathfrak h_U$, apply \eqref{eq:slice} to $e^{tZ}P$. In particular, with $E_A=u\mA$, $E_B=v\mB$, define the real spaces
\[
 \mathcal Z=\{Z\in\mathfrak h_U:aZH_U=0\},\qquad
 \mathcal S=\{Y\in\mathcal Z:m_VY=0\}.
\]
Then $a\mathcal Z\iota\subset\mA\otimes E_B$ and $a\mathcal S\iota\subset\kA\otimes E_B$, with $Y_X\in\mathcal S$. The latter space of generators is stable under compact local conjugations. We use no closure of it under brackets.

\subsection{What a return through the apparatus fixes}

A row fixed by $K_A$ annihilates each sender derivative $aX$ on independent inputs, since after fixing the receiver input and discarding its output the derivative is in $\kA$. It then annihilates $aX$ everywhere by protection. It is conserved for all words, hence proportional to $u$. Compact averaging gives dually a unique fixed vector line, through an interior state $\omega$. The sender cone is indecomposable. To see this, take a basis of extreme rays and join indices that occur together with nonzero coefficients in some extreme vector. The connected components give the finest direct-sum splitting, since extreme rays generate the cone and any splitting partitions those rays. The connected group preserves each summand, and each would supply a separate invariant mass row.

\begin{lemma}[Return]\label{lem:return}
If $T:V\to V$ is positive and $ahT=ah$ for every word $h$, then $\pi T\iota=I$. In particular, for every word $g$,
\begin{equation}\label{eq:return}
 \pi g^{-1}Pg\iota=I,\qquad
 (u\otimes E_B)\pi g\iota\ \subseteq\ E_A\otimes E_B .
\end{equation}
\end{lemma}
\begin{proof}
Fix a normalized receiver input $y$. For any receiver effect $f$ the map
$(I\otimes f)\pi T\iota(\,\cdot\,\otimes y)$ is positive and dominated by the identity in positive-map order because $aT=a$. It is scalar. Indeed every extreme vector is an eigenvector and the eigenvalues agree along the connected components just described, as in \cite[Theorem~3.3]{LocalSteering}. Linearity and spanning therefore give $\pi T\iota=I\otimes M$ for one mass-preserving positive $M$. Protection gives $ah\iota(I\otimes M)=ah\iota$, so reverse readout implies $M=I$.

Take $T=g^{-1}Pg$ and use factorization of every $ahg^{-1}$. Now \eqref{eq:slice} applies to $g^{-1}e^{tZ}Pg$, $Z\in\mathfrak h_U$. Taking mass gives $m_VZPg\iota\in E_A\otimes E_B$. The lifts of $\mB$ give the last inclusion.
\end{proof}

\subsection{A positive quadratic from a sender frequency}

Fix a maximal torus in $K_A$ and a complex weight row $\alpha$ on $A_{\C}$. Normalize $\max_{x\ge0,\,ux=1}|\alpha x|=1$, choose a maximizer $x$ and fix phase so $\alpha x=1$. Average any $Y\in\mathcal S$ by conjugating with the lifted torus, retaining the letter $Y$ for the average. The coefficients of $aY\iota$ in $\kA$ then lie in the toral algebra, since that is the centralizer of the torus in $\kA$. If $aY\iota=\sum C_j\otimes f_j$ and $\alpha C_j=i c_j\alpha$, set
\begin{equation}\label{eq:phase}
 T=(\operatorname{Im}\alpha\otimes I)\pi Y\iota(x\otimes\,\cdot\,)\in\mB,
 \qquad \alpha aY=i(\alpha\otimes vT)\pi .
\end{equation}
Here $c_j$ are real, $vT=\sum c_j f_j$, and the equality on all $U$ uses $Y\in\mathcal Z$. For these fixed choices of torus, row and input let $W$ be the real linear space of all such $T$.

\begin{lemma}[Spectral multipliers]\label{lem:multipliers}
For each $T\in W$ there is a finite set $\Lambda\subset\R$ and a real direct splitting of $B$ into spaces indexed by unordered pairs $\{\lambda,\mu\}$ in $\Lambda$, allowing repetitions and zero spaces. On them $T$ is scalar $(\lambda+\mu)/2$. For every real list $(r_\lambda)$ the map with scalars $r_\lambda r_\mu$ on these spaces belongs to $Q_B$. In particular $vT^j\in E_B$ for all $j\ge0$.
\end{lemma}
\begin{proof}
Condition $e^{tY}P$ on input $x$ and the sender effect
$(u-\operatorname{Re}(e^{-ict}\alpha))/2$ for $c\in\R$. This is an allowed effect by the modulus bound. The constant term vanishes. Positivity at both time signs and pointedness force the linear term on every positive input to vanish. Multiplication by $4/t^2$ and passage to the limit give
\begin{equation}\label{eq:quad}
 Z_c=D-2cT+c^2 I\in Q_B,\quad
 D=((u-\operatorname{Re}\alpha)\otimes I)\pi Y^2\iota(x\otimes\,\cdot\,),
 \quad vD=vT^2 .
\end{equation}
Indeed the real part of $\alpha aY^2$ on these inputs is $-vT(\operatorname{Im}\alpha\otimes I)\pi Y\iota(x\otimes\,\cdot\,)=-vT^2$ by \eqref{eq:phase}, and $m_VY=0$. Minimizing $f_j Z_c y$ separately for each positive row in any decomposition $v=\sum_j f_j$ yields
\[
              \sum_j (f_jTy)^2/(f_j y)\le vT^2y \qquad(y\ge0).
\]
A zero denominator forces zero numerator and contributes zero. This is an inequality for positive rows without an assumption of simultaneous implementation.

Suppose the inequality holds for all decompositions of a nonzero positive row $w$ in place of $v$, including the replacement on the right. Taking the one-term decomposition at $e^{tT}y$ shows $\log(w e^{tT}y)$ is convex for interior $y$. Let $\lambda$ be the greatest real part of an exponent occurring in the row exponential $w e^{tT}$. Its growth at $+\infty$ is bounded by a polynomial times $e^{\lambda t}$, so convexity bounds the logarithmic derivative above by $\lambda$. Hence $e^{-\lambda t}w e^{tT}$ decreases in row order and converges to $0\le e_\lambda\le w$ by evaluation on an interior basis. The limit is nonzero and exhausts the leading exponent. Indeed convergence rules out positive polynomial degree among leading terms by dividing by the largest power of $t$ and averaging squared norms over $[0,R]$ as $R\to\infty$. Distinct imaginary frequencies become orthogonal, forcing all leading coefficients of that degree to vanish. Subtracting the limit gives the same test for nonconstant frequencies of degree zero. Translation gives $e_\lambda T=\lambda e_\lambda$.

Adjoin $e_\lambda$ to any positive decomposition of $w-e_\lambda$. Its contribution $\lambda^2 e_\lambda y$ cancels from both sides, so the bound descends to the remainder. Starting at $v$ this finite recursion gives
\[
 v=\sum_{\lambda\in\Lambda} e_\lambda,\qquad
 e_\lambda T=\lambda e_\lambda,\qquad e_\lambda D=\lambda^2e_\lambda .
\]
For the last identity, $e_\lambda Z_\lambda\ge0$ gives the lower bound, and equality follows by summing and using \eqref{eq:quad}.

The conjugates $e^{-tT}D e^{tT}$ retain the polynomial condition and these eigenrows, hence have the fixed mass row $vT^2$. They are uniformly bounded by positivity on a state basis. A subsequential limit of their averages over $[0,R]$ commutes with $T$ by translating the interval. Replace $D$ by that limit. Now $\prod_\lambda Z_\lambda=0$ because it is positive of zero mass. Also, for $M_\lambda=\prod_{\mu\ne\lambda} Z_\mu$, any $z=M_\lambda y$, $y\ge0$, has $Z_\lambda z=0$. For each positive row $f$, the nonnegative quadratic $fZ_c z$ has derivative zero at $c=\lambda$. Spanning gives
\[
             TM_\lambda=\lambda M_\lambda,\qquad
             DM_\lambda=\lambda^2 M_\lambda .
\]

On any simultaneous generalized eigenspace over $\C$ let $\tau,\delta$ be the eigenvalues of $T,D$. Then $\delta-2c\tau+c^2$ has a root in $\Lambda$ by the zero product. With only one distinct such root $\lambda$, $M_\lambda$ is invertible there and the range equations give both scalar actions. With two distinct roots $\lambda,\mu$, their midpoint $\tau$ differs from both, so $M_\lambda=M_\mu=0$ there. Cancelling the remaining invertible factors gives $Z_\mu=Z_\lambda=0$ there. Subtraction forces $T=(\lambda+\mu)I/2$ and $D=\lambda\mu I$. This eliminates all nilpotent parts and gives the real splitting.

On each pair $Z_c$ has scalar $(\lambda-c)(\mu-c)$. Interpolate the desired list by a real polynomial $q$ of degree below $|\Lambda|$. For large $a>0$ the polynomial
$a\prod_{\lambda\in\Lambda}(t-\lambda)+q(t)$ has only simple real roots $c_j$, by continuity at the distinct roots after division by $a$. Thus $a^2\prod_j Z_{c_j}$ realizes the list. Nonzero entries throughout permit the reciprocal list for an inverse. The list equal to $e^{t/2}$ at one label $\lambda$ and one elsewhere yields a one-parameter group with generator $P_\lambda$. Each row $e_\nu$ is supported on the pair $\{\nu,\nu\}$ by its two eigenvalue equations, so $vP_\lambda=e_\lambda$. Since $vT^j=\sum_\lambda\lambda^j e_\lambda$, this proves the claim.
\end{proof}

\subsection{From single frequencies to ordered words}

We record a bracket observation for reuse. Work in any filter Lie algebra with mass row $w$. Suppose $P,Q$ are real diagonalizable with eigenvalues in $\{0,1/2,1\}$, their zero and one spaces are each spanned by positive vectors, and $0\le wP,wQ\le w$. Put $\beta=w[P,Q]$. For positive $z$ in the zero space of $P$ the function $wP e^{tQ}z$ has a minimum at zero, hence $wPQz=0$. On the one space apply this argument to $I-P$, obtaining $wPQz=wQz$. Thus $\beta$ vanishes on both endpoint spaces of $P$ and, by symmetry, of $Q$. Consequently $\beta P=\beta Q=\beta/2$, and $w e^{t[P,Q]}=w+t\beta$ is positive for all real $t$. Pointedness of the dual gives
\begin{equation}\label{eq:endpoint}
                              w[P,Q]=0 .
\end{equation}
Each $P_\lambda$ of Lemma~\ref{lem:multipliers} has these properties, since the projections onto its endpoints are positive limits of $e^{-tP_\lambda}$ and $e^{t(P_\lambda-I)}$ as $t\to\infty$. Also $T=\sum\lambda P_\lambda$.

For a fixed family $W$ the commuting lifts show $[\kB,W]\subset W$ by receiver conjugation. Equation~\eqref{eq:endpoint} gives $[W,W]\subset\kB$. Hence
\begin{equation}\label{eq:wordspan}
 v\,\operatorname{Alg}(W+\kB)=\Span\{vT^j:T\in W,\ j\ge0\}\subset E_B ,
\end{equation}
where $\operatorname{Alg}$ denotes unital associative generation. Indeed, move compact letters left to annihilate $v$, leaving shorter words from brackets. Modulo shorter words a pure $W$ word may be symmetrized. Polarizing powers within this one linear family proves the assertion by induction.

\begin{lemma}[Choice of the weight]\label{lem:weightchoice}
The sender algebra $\mA$ acts completely reducibly. For each irreducible complex constituent $M$ of $A_\C$ there is one choice of $W$ with
\[
 D_X|_{M\otimes B_\C}\ \in\
 \operatorname{End}_{\C}(M)\otimes (W+\kB)_{\C}
 \quad\text{for every listed } X .
\]
\end{lemma}
\begin{proof}
Let $\mathfrak r$ be the solvable radical of $\mA$. Its complexification can be triangularized by Lie's theorem. Its diagonal characters form a finite multiset invariant under conjugation by the connected filter group, since they are the composition factors. Each is thus fixed. Differentiating shows $\mathfrak n=[\mA,\mathfrak r]$ strictly upper triangular in that basis. Its common kernel contains a nonzero positive vector. Start with any such vector $z$ in the cone. If $Tz\ne0$ for $T\in\mathfrak n$, replace $z$ by its last nonzero iterate $T^jz$, positive by taking the limit of $j!t^{-j}e^{tT}z$ at $+\infty$. The flag index decreases, so this terminates. The kernel is invariant because $\mathfrak n$ is an ideal. Averaging over $K_A$ puts the interior fixed vector $\omega$ there. The bounded order interval $[-\omega,\omega]$ is a neighborhood of zero preserved by every $e^{tT}$, $T\in\mathfrak n$. These bounded polynomials are constant. Thus $\mathfrak n=0$ and the radical is central.

Each central $Z$ has $uZ\in\R u$ by the fixed row line. The center therefore consists of scalars and compact directions, and Weyl complete reducibility for the semisimple part together with compact averaging gives the assertion on constituents. The compact algebra $\kA$ consists of a maximal compact subalgebra of the semisimple part and the compact center. Indeed every compact subgroup containing $K_A$ fixes $u$, as its average of $u$ is an interior $K_A$-fixed row. To apply the maximal compact theorem, the connected linear semisimple subgroup has finite center by its faithful finite sum of irreducibles, in each of which central elements act by scalars of determinant one. The scalar projection of $\kA$ vanishes by trace, and the compact central part already lies in $\kA$. A maximal compact in the semisimple subgroup containing the projected compact directions, together with the compact central torus, now gives the claim. In particular each real simple ideal $\mathfrak s$ has nonzero compact part $\mathfrak k_{\mathfrak s}$, since an all-complement Cartan decomposition would have zero bracket.

The image $\mathcal I=a\mathcal Z\iota\subset\mA\otimes E_B$ is invariant under the full sender adjoint action by the lift identities. Its intersection with $\kA\otimes E_B$ is exactly $a\mathcal S\iota$ since $m_V=ua$ and $aZ$ factors. Project separately onto each real simple ideal and the actual center. These projections preserve $\mathcal I$ by complete reducibility and distinct annihilators. For an absolutely simple real ideal its component is $\mathfrak s\otimes F_{\mathfrak s}$ by the real Schur lemma. For a complex simple algebra regarded as real, intersect the isolated component with $\mathfrak k_{\mathfrak s}\otimes E_B$ first. The compact form is simple with absolutely irreducible adjoint, so the normalized component in either case has form $\mathfrak k_{\mathfrak s}\otimes F_{\mathfrak s}$ for a real subspace $F_{\mathfrak s}\subset E_B$. This argument also separates directions central in a compact part from the true center of $\mA$.

On $M$ each nontrivially acting real simple ideal acts faithfully, so its compact part acts nontrivially. By the tensor product description of irreducibles of a direct sum, one can choose a dual torus weight nonzero on every active compact part at once. Indeed choose a nonzero weight in the factors of each real ideal separately, restricting the paired factors of a complex-type ideal to its diagonal compact form first. Extend the tensor weight by zero on an invariant complement and normalize and phase it as in \eqref{eq:phase}. This weight and its maximizing input are now fixed for all letters on $M$. For any $f\in F_{\mathfrak s}$ with $\mathfrak s$ active, use $C\otimes f$ in the normalized image with $C$ toral of nonzero frequency. Averaging retains this row, so $f\in vW$. A compact central component can have linked receiver coefficients, but only their combination by the scalar character on $M$ divided by $i$ occurs there. That combination is in $vW$ by the same computation applied to the entire central component.

Finally $D_X\in\mA\otimes\mB$, and applying $T\mapsto vT$ on its receiver factor gives $aY_X\iota$. On $M$ the preceding paragraph puts every resulting receiver coefficient in $(vW)_\C$, including the case where all vanish. The kernel of the map on $\mB$ is $\kB$, proving the inclusion.
\end{proof}

In \eqref{eq:prefix} use Lemma~\ref{lem:weightchoice} and \eqref{eq:wordspan} on each constituent separately, then sum. Every receiver coefficient is in $(E_B)_\C$ and real rows therefore have coefficients in $E_B$. Reverse readout and $v\in E_B$ give $E_B=B^*$. Now \eqref{eq:return}, forward readout and $u\in E_A$ give $E_A=A^*$. Moreover the $vP_\lambda$ over the tested families span $B^*$ by \eqref{eq:wordspan} and the eigenrow expansion.

\subsection{Homogeneity, self-duality and simplicity}

Use $D$ for either site with mass $w$. The orbit of $w$ under its connected filter group is open in the dual interior by full tangent rank, and relatively closed. In fact $c w\le w g_j\le C w$ with $0<c<C$ bounds both $g_j$ and $g_j^{-1}$ on a positive basis, giving a convergent subsequence inside the group. Such bounds hold near any interior limit. Thus the action on the dual interior is transitive.

For clarity recall the characteristic function construction \cite[Ch.~I]{LocalFK}. For a dual interior point $\ell$ let
\[
 \Psi(\ell)=\log\int_{D_+}e^{-\ell z}\,dz,\qquad G_w=D^2\Psi(w).
\]
Exponential decay on the cone, locally uniform in $\ell$, permits differentiation, and the Hessian is a positive definite covariance. The identity $\Psi(\ell g)=\Psi(\ell)-\log|\det g|$ makes $-d\Psi$ equivariant for the inverse action on states. Its values are interior by the positive integral. It is onto the primal interior. For interior $z$, minimize $\Psi(\ell)+\ell z$. At infinity $\ell z$ dominates by logarithmic homogeneity and the uniform lower bound for the integral on unit directions obtained from a fixed ball. At a finite boundary point, a nonzero positive ray annihilated by the limiting row gives disjoint translates of an interior ball with identical integrals. Fatou's lemma proves divergence there. The interior minimum gives $-d\Psi(\ell)=z$. In particular the primal action is also transitive.

On $B$ let $\mathfrak p$ be the span of all the $P_\lambda$. We have $v\mathfrak p=B^*$ and $v[\mathfrak p,\mathfrak p]=0$. Put $G=G_v$ for this paragraph. For $P,Q,R\in\mathfrak p$ let $L(P,Q,R)=G(vPQ,vR)$, symmetric in the first two arguments. Differentiating Hessian covariance along $e^{tQ}$ gives
\[
 L(P,Q,R)+L(R,Q,P)=-D^3\Psi(v)(vP,vQ,vR).
\]
The three permuted equations give each summand half the right side. Since $v\mathfrak p=B^*$, every $Q$ acts symmetrically on rows for $G$, while $\kB$ acts by skew operators. Together they span $\mB$ by tangent rank, so the group is adjoint-stable. Logarithmic homogeneity gives $G(v,\cdot)=-d\Psi(v)$. The Riesz identification thus carries the entire dual interior onto the primal interior by adjoint stability and transitivity. Closure yields self-duality.

On $A$ any nonzero invariant real subspace contains a vector of nonzero mass by $u\mA=A^*$. Averaging gives the fixed line through $\omega$ and hence its spanning orbit. A commuting endomorphism is scalar by the same line and orbit. Complete reducibility gives absolute irreducibility, since the complexified commutant consists only of scalars. Thus the center is scalar. Choose the Cartan decomposition with compact part $\kA$. The compact real form trick gives an inner product making the compact directions skew and the complementary directions symmetric, by averaging a Hermitian form on the complexification for the compact form and taking real parts. Include scalars with the symmetric directions. The vector representing $u$ lies on the fixed line and pairs positively with $\omega$. Adjoint stability and transitivity again give self-duality.

Apply the symmetric cone theorem and the structure of Euclidean Jordan algebras \cite[Chs.~III--V]{LocalFK} on the dual spaces with these metrics. To specify the unit, the full orthogonal cone group fixes $u$ on $A^*$ since it preserves the average of an interior row, which is on the unique $K_A$-fixed line. On $B^*$ it fixes the unique minimizer $v$ of $\Psi(\ell)+G_v(\ell,\ell)/2$ by the gradient formula. Hence the symmetric-cone construction takes the mass as Jordan unit. Equivalently its canonical unit and this fixed interior row differ only by positive factors on simple summands, absorbed by rescaling the products. Each such rescaling preserves symmetry of multiplication for the given metric since the summands are orthogonal. Use the Jordan trace pairing to transport the state cone to the same algebra. Mass becomes Jordan trace.

In these coordinates there is at most one symmetric infinitesimal cone automorphism with a given value at the unit. The difference would exponentiate into a compact stabilizer while real diagonalizable. Every Jordan multiplication is such a symmetric generator, and the symmetric directions already obtained have full tangent rank. They therefore give all multiplications. The stabilizer of the unit acts by Jordan automorphisms, since it preserves extreme points of the unit interval (idempotents) and their orthogonality by sums, then squares by spectral expansion. All derivations are spanned by $[L_x,L_y]$. Indeed a derivation $D$ trace-orthogonal to these commutators satisfies
\[
 0=\operatorname{Tr}(D[L_x,L_{Dx}])
 =\operatorname{Tr}([D,L_x]L_{Dx})=\operatorname{Tr}(L_{Dx}^2),
\]
so $Dx=0$ for every $x$. Here the stabilizer is orthogonal by the Hessian or the Jordan trace metric, hence trace pairing is nondegenerate on its Lie algebra. This proves availability of the full connected cone groups.

It remains to exclude multiple receiver sectors. For each simple summand let $P_j$ be its coordinate projection, a limit of positive sector scalings obtained by exponentiating multiplication by central idempotents. Take positive lifts $J_j$ on $V$ inducing $I\otimes P_j$ on tables by the mass-bound limit. Since $\pi\sum J_j=\pi$, the map $\sum g^{-1}J_jg$ fixes every $ah$ by protection, so Lemma~\ref{lem:return} gives table identity on inserted products.

For normalized extreme $x,y$ the product table is extreme. In any decomposition each marginal lies on its prescribed ray, and conditioning on each opposite effect refines that ray, forcing a product by spanning. Thus the returned term for $j$ has table $p_j(g)x\otimes y$ with $p_j(g)\ge0$ its mass. If $y$ belongs to another sector and $p_j(g)>0$ along a sequence approaching identity, normalize $J_jg\iota(x\otimes y)$ by that mass. A limit point has receiver in sector $j$, while undoing the vanishing motion shows its receiver is $y$, impossible. Thus $p_j$ vanishes near identity and hence everywhere by analyticity on the connected group. Here the return equalities extend to the group closure by continuity. Sector weights are therefore conserved on independent inputs by spanning, contradicting the receiver score condition. The sender is already indecomposable, completing Theorem~\ref{thm:local}.

\section{The observable quotient of the pair}\label{sec:quotient}

Two changes of space enter the argument. First we restrict to the range $U=PV$ of a minimum projection. Lemma~\ref{lem:transfer} shows that compression preserves the product-table readouts of every contact word on inputs in $U$, even when a contact takes a state out of $U$. We then identify vectors in $U$ that give the same mass after every product of the generated filters. The resulting quotient retains every product observable and may retain more. It is this quotient that we represent by matrices.

Take Jordan coordinates from Theorem~\ref{thm:local}, identifying states and rows by the trace pairing. For each simple site its filter algebra is the structure algebra, the sum of the scalar direction and a noncompact simple algebra $\mathfrak s$. The compact part of $\mathfrak s$ consists of derivations, and its Cartan complement consists of traceless multiplications. These are standard simple-cone facts \cite[Chs.~III--V]{LocalFK}, including for spin factors of vector dimension at least two. In particular the compact group acts transitively on ordered frames and the traceless subspace is irreducible. For the last assertion diagonalize a nonzero traceless vector and subtract a permutation to obtain a difference of two frame elements. Its translates span by the spectral theorem. The connected filter representation is absolutely irreducible on either site by the fixed-line argument above. Lifted multiplications are real diagonalizable, since they are scalars plus elements of the Cartan complement, symmetric in a compact-real-form metric in any finite-dimensional representation.

\subsection{Exact transfer without invariance of the range}

\begin{lemma}[Transfer of words]\label{lem:transfer}
Let $d_g$ denote the ordered product on $U$ with $e^{tX}$ replaced by $e^{tY_X}$. Then
\begin{equation}\label{eq:transfer}
                          \pi g|_U=\pi d_g .
\end{equation}
\end{lemma}
\begin{proof}
For any prefix $h$ the row $(ah e^{tX})|_U$ satisfies the right multiplication differential equation with coefficient $Y_X$, since $ah e^{tX}P=ah e^{tX}$. Iterating gives $(ah)|_U d_g=(ahg)|_U$. Thus $T=Pg|_U d_g^{-1}$ is positive and fixes every restricted prefix row, including $a$.

For each sender multiplication lift $L$, $e^{tL}Te^{-tL}$ is positive and preserves mass by $aT=a$ and the local intertwining identities. Boundedness at both signs in a real eigenbasis implies $[L,T]=0$, as in the bounded conjugation argument of \cite[Lemma~9]{Li05347}. Such lifts generate the connected sender group. Therefore, writing $f_h=ah\iota$, we have
\[
 f_h(F\otimes I)\pi T=f_h(F\otimes I)\pi
\]
on $U$ for every connected sender filter $F$. Their real span equals $\operatorname{End}_{\R}(A)$ by absolute irreducibility and Burnside's theorem after complexification. Matrix units thus put every sender row times every receiver coefficient of $f_h$ among the rows fixed by $T$. These coefficients span $B^*$ by reverse readout and the empty word. Thus $\pi T=\pi$, proving \eqref{eq:transfer}. The map $d_g$ may have depended on the chosen expression.
\end{proof}

\begin{theorem}[Matrix quotient]\label{thm:quotient}
Let the local ranks be $d,q$ and write $N=dq\ge4$. There is a linear quotient of $U$ onto a finite sum of spaces $\Herm_{n_s}(\mathbb F_s)$, $\mathbb F_s=\R,\C$ or $\HH$, with the following properties.
\begin{enumerate}
\item The image cone is the direct sum of the positive matrix cones. Mass is the sum of real traces. The image Lie algebra constructed below contains the infinitesimal generators of independent special linear congruences in the summands.
\item Each local test space embeds by a unital Jordan homomorphism into each summand. The two images commute as matrices, and product tests are their products. Each primitive product projection has rank $n_s/N$.
\item The compressed contacts act by orthogonal, unitary or quaternionic unitary conjugations. The transported sender rows for their words are represented by the same abstract product-table rows in every summand.
\end{enumerate}
\end{theorem}

For matrix quotients in ordered and selected contact models see \cite[Theorems~69.88 and~69.207]{Li137}. Here the local fields and their relative orientation are still unknown at the quotient step.
The purpose is to derive a matrix model before imposing a Jordan product on the pair. The universal tensor product restrictions on Jordan composites \cite[Theorems~4.12 and 4.15]{BGW} start at a different point. We prove the theorem in the next four subsections.

\subsection{Independent copies of the sender algebra along a receiver frame}

Write $R_p=(I\otimes p)\pi$ on $U$ for a receiver row $p$. There is a bilinear section $Z(X,p)\in\mathcal Z$, for $X\in\mathfrak s_A$, satisfying
\begin{equation}\label{eq:conditional}
 a Z(X,p)= X R_p,\qquad Z(X,v)=\widehat X ,
\end{equation}
equivariant under sender adjoints and receiver rotations (acting contragrediently on rows). Indeed if every listed sender derivative were local, protection would give $aX=C a$ for a local $C$ for each listed $X$, making reverse readout impossible. There is thus a nonzero mixed part in $a\mathcal S\iota$, isolated by subtracting its receiver rotational average. This lies in $\kA\otimes B_0$, with $B_0$ the traceless space. The sender compact algebra is a sum of inequivalent simple adjoints and at most one trivial line (the disk case), by the simple Jordan list. The adjoints are absolutely irreducible. Consequently the image contains one whole such factor tensored with $B_0$ by compact complete reducibility and irreducibility of $B_0$. In the larger image $a\mathcal Z\iota$, full sender adjoints now generate $\mathfrak s_A\otimes B_0$ by real simplicity. Split the surjection equivariantly on this subspace by semisimple complete reducibility and averaging over the commuting compact receiver group. Use the local section on the constant row. This proves \eqref{eq:conditional}.

Here is the estimate needed to pass to a joint frame. Suppose commuting real diagonalizable generators $B_j$ on $U$ sum to $I$ and
\[
 m_VB_j=r_j\ge0,\qquad r_i B_j=\delta_{ij} r_i .
\]
The joint weights $\lambda$, defined by $B_j z=\lambda_j z$ on a common eigenspace, have nonnegative entries summing to one, since
$m_V e^{-tB_j}=m_V+(e^{-t}-1)r_j$ bounds the positive maps for $t\ge0$. For $0\le f\le c r_j$ and any $Z\in\mathfrak h_U$,
\begin{equation}\label{eq:half}
                f Z z=0\quad\text{on weights with }\lambda_j<1/2 .
\end{equation}
For positive $z$ the function $s\mapsto f e^{sZ}e^{-tB_j}z$ is nonnegative, has value $O(e^{-t})$ at zero and has uniformly bounded second derivative for $|s|\le1$. Taylor bounds at $s=\pm e^{-t/2}$ give $|fZ e^{-tB_j}z|=O(e^{-t/2})$. Extend to all $z$ by differences and apply to a weight vector. This argument requires no normalization of $Z$.

Fix a receiver frame $e_1,\ldots,e_q$. Apply the estimate with $B_j=\widehat L_{e_j}$ and $r_j=e_j b$, where $\widehat L_{e_j}$ lifts the receiver multiplication. Split endomorphisms into components for the commuting $\ad B_j$ and let $\mathcal E$ project onto their common zero eigenspace. This is a polynomial in the adjoints and preserves $\mathfrak h_U$. Set
\[
                          Y_j(X)=\mathcal E Z(X,e_j).
\]
These maps commute with all $B_k$, are equivariant for the sender and sum to $\widehat X$. We claim
\begin{equation}\label{eq:diagonal}
                  R_{e_k}Y_j(X)=\delta_{kj}\,X R_{e_k}.
\end{equation}
The row $R_{e_k}$ reads only the vertex weight $\varepsilon_k$ by local intertwining. After projection it suffices to evaluate on that weight, where $R_{e_k}Y_j(X)=R_{e_k}Z(X,e_j)$. For $\ell\ne k$ all $R_{e_\ell}Z(X,e_j)$ vanish there by \eqref{eq:half} applied to each positive sender effect times $e_\ell$. The remaining output equals the sum $a Z(X,e_j)$, giving \eqref{eq:diagonal}. This uses the whole vertex space, including any part invisible to the table. We need no identity for off-diagonal outputs of $Z(X,p)$.

Every $D\in\mathfrak h_U$ with $aD=0$ commutes with the lifted sender algebra. In fact its conjugates by a sender multiplication group remain mass-annihilating generators. In a metric invariant under the compact mass stabilizer they are skew with common squared norm $-\operatorname{Tr}(D^2)$. Bounded conjugation in a real eigenbasis gives the assertion. By \eqref{eq:diagonal} it applies to
\[
              [Y_i(X),Y_j(W)]-\delta_{ij}Y_i([X,W]).
\]
By equivariance this defect is an invariant bilinear form with values in a trivial module. After complexification it is a sum of Killing forms on simple ideals times fixed operators, by the adjoint Schur lemma. Symmetry kills the defect for $i=j$. For $i\ne j$ choose opposite root vectors $X,W$ in a simple factor with coroot $H'=[X,W]$. In Jacobi for $Y_i(X),Y_i(W),Y_j(H')$ both cross brackets vanish by Killing orthogonality. Thus $[Y_i(H'),Y_j(H')]=0$, which kills the coefficient of that factor by the nonzero Killing square of $H'$. This proves the commuting-copy relations.

Take a sender frame $x_i$. The joint generators and rows
\[
 P_{ij}=Y_j(L_{x_i}-I/d)+B_j/d,\qquad
 r_{ij}=(x_i\otimes e_j)\pi
\]
satisfy
\begin{equation}\label{eq:frameid}
 \sum_{ij}P_{ij}=I,\qquad m_VP_{ij}=r_{ij},\qquad
 r_{kl}P_{ij}=\delta_{ik}\delta_{jl}r_{ij}.
\end{equation}
They commute by the copy relations and are real diagonalizable by the Cartan complement property in each copy. Equation~\eqref{eq:diagonal} gives the row identities. Their row and column sums are the lifted local multiplications. Rotations permuting the local frames permute these generators transitively, since the simultaneous zero-shift projection is invariant under permutations of the $B_j$.

\subsection{Weights and the sign of the trace form}

Relabel the $N$ joint indices by single letters. Write $\mathfrak k$ for all mass-annihilating generators in $\mathfrak h_U$ and $K$ for their connected compact group. Generate $\mathfrak h$ by $\mathfrak k$ and $P_i$. Pass to the dual of the row space
\[
                       \mathcal L=m_V\operatorname{Alg}(\mathfrak h),
\]
the quotient of $U$ by its annihilator. This quotient contains every product observable in its dual by \eqref{eq:frameid} and local rotations. The image cone is closed, pointed and generating with compact base since mass factors. Use the faithful image Lie algebra and the same letters for its elements. All exponentials act by cone automorphisms, and every element of $\mathfrak h$ killing mass on the quotient belongs to the image of $\mathfrak k$ since its lift kills mass on $U$.

Joint weights lie in the simplex by \eqref{eq:frameid}. For $Y\in\mathfrak k$, \eqref{eq:half} and $\sum r_iY=0$ allow $r_iY$ to be nonzero only on a weight with two entries $1/2$, one at $i$. Decompose $Y$ into simultaneous components for $\ad P_i$. A component of shift $\alpha$ maps a weight $\lambda$ to $\lambda+\alpha$, and projection onto it preserves $\mathfrak h$ by polynomial interpolation. For a fixed input weight and output vertex only one shift can contribute. Thus a nonzero shift other than $(\varepsilon_i-\varepsilon_j)/2$ has component annihilating mass. That component is compact and nilpotent by repeated shift, hence zero.

Starting at $m_V=\sum r_i$, a row word in $P_i$ and $\mathfrak k$ therefore uses only half-integral weights. By definition of $\mathcal L$ this exhausts the quotient, so all its weights are vertices $\varepsilon_i$ or midpoints $(\varepsilon_i+\varepsilon_j)/2$, called half-pairs. Now the same shift conclusion holds for \emph{every} element of $\mathfrak h$. Indeed by \eqref{eq:half}, $r_iZ$ can only have input from vertex $i$ or a half-pair meeting $i$. Every other nonzero shift would again be normalized and nilpotent.

Put $\mathfrak p=\Span\{\Ad(k)P_i:k\in K\}$. Each generating conjugate has spectrum in $\{0,1/2,1\}$, has positive endpoint projections by exponential limits, and its mass derivative lies between zero and $m_V$. Thus \eqref{eq:endpoint} gives $[\mathfrak p,\mathfrak p]\subset\mathfrak k$. Since $[\mathfrak k,\mathfrak p]\subset\mathfrak p$ we have $\mathfrak h=\mathfrak k+\mathfrak p$.

The invariant form $B(S,T)=\operatorname{Tr}(ST)$ is negative definite on $\mathfrak k$ by compactness, and $B(\mathfrak k,\mathfrak p)=0$. Indeed only the zero-shift part $Y_0$ of $Y\in\mathfrak k$ contributes against $P_i$. It kills mass since $r_jY$ vanishes on vertex $j$. This compact component preserves every weight space and has trace zero on it. Conjugate to obtain the full orthogonality. In particular the sum is direct.

The radical of the form is an ideal in $\mathfrak p$ commuting with $\mathfrak p$ by the bracket inclusion. If $T\in\mathfrak k$ is orthogonal to all $[\mathfrak p,\mathfrak p]$, then $[T,P]$ is radical for each $P\in\mathfrak p$ by invariance. Hence $(\ad P)^2T=0$ for each conjugate frame generator, and real diagonalizability gives $[P,T]=0$. Moving compact letters to the left gives $\mathcal L=m_V\operatorname{Alg}(\mathfrak p)$. Thus $T=0$ by cyclicity, proving $\mathfrak k=\Span[\mathfrak p,\mathfrak p]$. The radical is therefore central. The center is contained in $\mathfrak p$, since a compact component commuting with $\mathfrak p$ vanishes by the same argument. The $K$-fixed space in $\mathfrak p$ is $\R I$, by averaging the generating orbit, using transitivity on the frame and $\sum P_i=I$. Since $B(I,I)>0$, the radical is zero.

Split $\mathfrak p$ into $B$-orthogonal positive and negative $K$-invariant subspaces by diagonalizing relative to an invariant metric. The two subspaces commute by invariance of $B$ and nondegeneracy on $\mathfrak k$. If the negative subspace is $D$, then $D+\Span[D,D]$ is an ideal with negative definite trace form by the bracket inclusions and Jacobi. Every conjugate frame adjoint is skew on that ideal for $-B$, yet real diagonalizable, hence zero. It follows that $D$ is central and thus vanishes.

The involution $\theta$ equal to $+1$ on $\mathfrak k$ and $-1$ on $\mathfrak p$ makes the adjoint representation closed under adjoints for $-B(\cdot,\theta\cdot)$. Invariant orthogonal complements split the algebra into its scalar center and simple ideals. On the semisimple part this is a Cartan involution, since $\ad X$ there has adjoint $-\ad\theta X$, giving the defining positivity for the Killing form. There is no compact ideal, as it would be in $\mathfrak k$ and commute with $\mathfrak p$.

\subsection{The compact-fixed cyclic row}

We use the usual restricted roots, the weights of the adjoint action of a maximal abelian subspace $\mathfrak a$ in the semisimple Cartan complement. Choose $\mathfrak a$ containing $H_i=P_i-I/N$. The scalar part of each $P_i$ is indeed $I/N$ by the transitive permutations and their sum. Every restricted root takes values $0,\pm1/2$ on the $H_i$ by the shift bound. Consider the complexified rows with action $X\cdot\ell=-\ell\theta(X)$. This is a left representation acting by right multiplication on $\mathfrak p$. Decompose into irreducibles. On each, the component of $m_V$ is compact-fixed and cyclic. Indeed the projection onto any summand intertwines the action, so it sends the spanning set of words applied to $m_V$ onto a spanning set there. In particular a summand cannot have zero projection of $m_V$. The central element $I$ acts by $+1$ on rows, so only the semisimple part remains to be identified.

We recall the required uniqueness argument for spherical representations. For a choice of positive restricted roots let $\mathfrak n^-$ be the sum of negative restricted root spaces. The Iwasawa decomposition in the order $\mathfrak n^-,\mathfrak a,\mathfrak k$ and the ordered enveloping algebra theorem show that the compact-fixed vector generates by weight-preserving and lowering operators alone. More explicitly, write $v$ for the fixed vector and $\lambda$ for the highest restricted weight. In an ordered monomial acting on $v$ the rightmost compact factors annihilate $v$. Of the surviving monomials, any containing a negative root vector has zero projection onto the $\lambda$-space, since no higher weight was available to lower to $\lambda$. The remaining monomials act on that space by scalars. Since $v$ is cyclic, its projection must therefore be nonzero and span that space. The compact centralizer of $\mathfrak a$ kills the projection since it fixes the original vector and preserves weights. Enlarge $\mathfrak a$ to a complex Cartan using a compact Cartan of this centralizer and order roots by restricted signs first. The full highest weight is determined by the restricted one and vanishes on the added compact Cartan. Thus the restricted highest weight determines the irreducible. The compact-fixed space has dimension one, since every nonzero vector in it is cyclic and has nonzero projection onto the same line. These arguments use standard real semisimple structure and highest-weight theory \cite{LocalKnapp}.

If $\lambda$ is this restricted highest weight, every member $\nu$ of its restricted Weyl orbit occurs in the mass component by compact invariance. Using $m_VP_i^2=m_VP_i$ from \eqref{eq:frameid} and projecting onto these weights gives
\begin{equation}\label{eq:binary}
             1/N+\nu(H_i)\in\{0,1\},\qquad
             \sum_i\big(1/N+\nu(H_i)\big)=1 .
\end{equation}
In particular the binary constraint is on the weights occurring in the fixed vector. A midpoint may occur elsewhere in the module. To see the distinction, let $(m_V)_\nu$ denote the projection in question. The identity $m_V(P_i^2-P_i)=0$ gives
\[
 \big((1/N+\nu(H_i))^2-(1/N+\nu(H_i))\big)(m_V)_\nu=0.
\]
We used $(m_V)_\nu\ne0$ on the Weyl orbit, where compact representatives of the Weyl group carry the highest projection to each of the others.

Each $H_i$ has a nonzero component on every simple ideal. Otherwise transitivity by connected rotations would kill the components of every $H_i$ there, contradicting generation of the noncompact directions. On each ideal supporting $\lambda$, the Weyl orbit spans and has mean zero, so its values at that component of $H_i$ take at least two values. Two participating ideals would give at least three sums by independent choices, contradicting \eqref{eq:binary}. A trivial summand is excluded by $1/N\notin\{0,1\}$. On any simple ideal of the semisimple part where the restricted highest weight vanishes, the full highest weight also vanishes by the compact centralizer argument above. That ideal acts trivially. Thus exactly one simple ideal acts nontrivially on each constituent.

Let $\mathcal W\lambda$ be the restricted Weyl orbit on this ideal. Under uniform sampling from it the binary variable $1/N+\nu(H_i)$ has mean $1/N$. Its two probabilities determine the value of the Weyl-invariant cubic
\[
 p(H)=\frac{1}{|\mathcal W\lambda|}\sum_{\nu\in\mathcal W\lambda}\nu(H)^3,
 \qquad
 p(H_i)=\frac1N\left(1-\frac1N\right)^3
       -\left(1-\frac1N\right)\frac1{N^3}
       =\frac{(N-1)(N-2)}{N^3}.
\]
Here $H_i$ in the evaluation denotes its component on the chosen ideal. Thus the cubic is nonzero. Only type $A$ allows one. Indeed all sign changes occur in $B,C,BC$ and even sign changes suffice in $D_n$, $n\ge4$, to exclude every cubic monomial. The Weyl groups of $G_2,F_4,E_7,E_8$ contain $-I$, as can also be seen for $E_8$ using the eight orthogonal roots $e_{2j-1}\pm e_{2j}$ and for $E_7$ by taking the seven perpendicular to one of them. In $E_6$ a $D_5$ subsystem fixes a line. Its invariant cubic must have the form $at^3+bt\|x\|^2$ with $t$ along that line and $x$ perpendicular. If nonzero, the orbit of its linear factor under the full Weyl group would span six dimensions by irreducibility, impossible for degree three. The coincidence $D_3=A_3$ is included.

Use trace-zero coordinates of $A_{n-1}$. Each $2H_i$ on this ideal has coordinate differences $0,\pm1$, so it is the indicator of a proper nonempty subset $S_i$ minus its coordinate mean. The sizes $l$ agree since compact-conjugate elements of $\mathfrak a$ are Weyl conjugate. For a root $\alpha$ with $\alpha(H_i)\ne0$, comparing $\nu$ and its reflection in \eqref{eq:binary} gives $\nu(\alpha^\vee)\in\{0,\pm2\}$. All roots are conjugate and all Weyl translates of $\lambda$ are allowed. Hence $\lambda/2$ is also a centered indicator, of a subset of size $k$, $1\le k<n$. As the $k$-subset $T$ varies, 
\[
                  \nu(H_i)=|T\cap S_i|-kl/n .
\]
The largest intersection has size $\min(k,l)$ and the smallest has size $\max(0,k+l-n)$, by filling positions inside or outside $S_i$ first. Their difference is $\min(k,n-k,l,n-l)$ and equals one by \eqref{eq:binary} and nonconstancy. If $2\le k\le n-2$, either all $S_i$ are singletons or all are complements of singletons. Then the binary functions test respectively membership or nonmembership of a single index. Two can be simultaneously one for a suitable $T$, contradicting the sum rule. Thus $k=1$ or $n-1$.

Choose the sign of the trace-zero coordinates so $k=1$. The binary functions are the indicators of the $S_i$ on one index, forcing $l/n=1/N$ and a partition of the indices. Hence $n\ge N\ge4$. No constituent on this ideal can require opposite sign, since that would also give $1-l/n=1/N$. The unique spherical module cannot repeat. In an isotypic component $W\otimes\C^r$ the fixed part of $m_V$ has the form $v\otimes c$ for a fixed-line generator $v\in W$ and one vector $c\in\C^r$. Its orbit spans at most $W\otimes\C c$, forcing $r=1$ by cyclicity. Faithfulness supplies every ideal.

By the classification of irreducible symmetric spaces \cite[Ch.~X]{LocalHelgason} (see also the noncomplex tables in \cite[Appendix]{LocalGH}), restricted type $A_{n-1}$ with $n\ge4$ gives $\mathfrak{sl}_n$ over $\R,\C$ or $\HH$, with the complex case regarded as real. The exceptional EIV has restricted type $A_2$. On $\Herm_n(\mathbb F)$ the congruence derivative $z\mapsto Xz+zX^*$ has restricted highest weight twice a coordinate, with the fixed line through identity. Its complexification is irreducible, respectively the symmetric square, an external product of two defining modules or the exterior square of the defining $2n$-dimensional module (multiply by the symplectic matrix in the last case). The trace pairing identifies the Cartan-twisted row representation with the same model. The reverse sign is implemented by a Cartan involution. Uniqueness above now identifies the modules. This identification descends to the real spaces, since each type is absolutely irreducible with its displayed real form, occurs once and the equations for intertwiners are real.

Normalize the compact-fixed row to real trace in each summand. The diagonal $H_i$ there acts by the congruence derivative at $(\mathbf 1_{S_i}-1/N)/2$ in diagonal coordinates. Adding back $I/N$ gives Jordan multiplication by the projection on $S_i$.

\subsection{Recovering the entire cone and the product observables}

The image Lie algebra supplies special linear congruences independently in every summand by exponentiation. For a unit column $w$ in one summand of order $n$, take the determinant-one positive matrix of eigenvalues $e^t$ on $w$ and $e^{-t/(n-1)}$ on its orthogonal complement. Apply its congruence there and identity elsewhere, scaling the \emph{whole} result by $e^{-2t}$. For a vector $z$ in the image cone the limit of the mass gives $w^*z_s w\ge0$. Some positive vector has nonzero component there by spanning. Choosing $w$ with strictly positive expectation, the vector limit gives a nonzero single-summand rank-one ray by closedness. Compact rotations and sums now yield the entire direct sum cone. This avoids assuming independent scalar dilations.

For any pair of local frames, compact local lifts carry the preceding frame construction to that pair. Thus in each summand their product tests are a partition into orthogonal projections, since these tests are the mass rows of the conjugated $P_i$. The two local maps, say $j_A,j_B$ in this summand, obtained by testing against the opposite unit are therefore unital and take frames to orthogonal projections. Spectral expansion and polarization give Jordan homomorphisms. Simplicity makes them injective. For any two local arguments choose their frames separately. The corresponding row and column sums of joint projections commute and their products are the joint projections. Linearity represents the product tests by $j_A(x)j_B(y)$. In particular neither site is the exceptional Jordan algebra, by its nonspeciality \cite{BGW}.

The normalized compressed contacts belong to $K$ and hence act by matrix conjugations. Equality of the transported sender rows with the original protected product-table rows follows by the prefix identity in Lemma~\ref{lem:transfer} and surjectivity of the quotient. This proves Theorem~\ref{thm:quotient}.

\subsection{Passing to irreducible blocks}

\begin{proposition}[Removal of multiplicities]\label{prop:blocks}
The model of Theorem~\ref{thm:quotient} supplies the data of Theorem~\ref{thm:matrix}, including the common row condition \eqref{eq:common}. Independent preparations give a fixed mixture of trace-normalized product preparations. The normalized table image is the convex hull of the restrictions to product tests of all complex density matrices in all represented blocks, even those of weight zero.
\end{proposition}
\begin{proof}
In a native summand let $T_s$ be the image of the inserted product of the Jordan units. For a pair of primitive inputs the image has total mass one and expectation zero outside the corresponding product projection. Positivity forces support in that projection in every summand. Summing over any pair of frames therefore shows that $T_s$ commutes with every product projection and recovers the inserted input by multiplying by that projection. By spanning, the image of any independent input $x,y$ there is
\[
                           T_s j_A(x)j_B(y).
\]

Represent the native summands in complex matrices, using the usual doubled symplectic representation with half the complex trace for $\HH$. Let $\mathcal D$ be the unital complex star algebra generated by the two local images in the direct sum. We claim it is generated by the conjugates of sender tests under the compressed words alone. Protection gives one inclusion. The empty word gives the sender envelope, including the projections onto its simple blocks. In any such block it acts by a full matrix algebra with multiplicity, and the receiver images act in the commutant. The restricted sender Jordan map is injective by unitality and simplicity. Its Hermitian basis remains complex-linearly independent by taking real and imaginary Hermitian parts. Multiplying any transported sender row on either side by sender matrix units therefore extracts all its receiver coefficients, repeated on the multiplicity factor after summing identical diagonal copies. The coefficients span all receiver observables by reverse readout and the mass row. Reassembling these expressions over the sender blocks proves the claim.

Each compressed word thus normalizes $\mathcal D$ by translating the orbit. The closure of the continuous word group is compact and connected, fixes the finite central projections, and acts by inner automorphisms on each simple block. The restrictions of both local envelopes to such a block have scalar center since together they generate the full algebra and they commute. By the matrix unit decomposition one acts on a defining factor with multiplicity, the other fills the commutant. We obtain precisely the tensor product of two irreducible unital Jordan representations. The restriction of the formula for the inserted inputs amounts to tracing out the remaining multiplicities of $\mathcal D$. The commuting $T_s$ give nonnegative weights. Within each irreducible local representation the matrix trace is Jordan trace times the common rank of a primitive projection, since primitive projections form a connected set and rank is integral. Explicitly, let $r_{A,b},r_{B,b}$ denote those ranks in a simple block $b$ of $\mathcal D$. Write $T_s|_b=I_b\otimes T_{s,b}$ on its copies in summand $s$, with zero contribution if the block is absent. The weight of the block is
\[
 w_b=r_{A,b}r_{B,b}\sum_s c_s\tr(T_{s,b}),\qquad
 c_s=\begin{cases}1/2&\mathbb F_s=\HH,\\1&\mathbb F_s=\R\text{ or }\C.\end{cases}
\]
Indeed this is its mass on any normalized independent input. Thus the weights are independent of that input and sum to one.

For the cone assertion, positive native matrices give positive restrictions to $\mathcal D$. Conversely each simple block occurs in the complex realization of some native summand. Put any desired density there with a pure multiplicity state. For real summands average with entrywise conjugation, for quaternionic summands with the symplectic conjugation, multiplying the result by two in the latter case for trace normalization. These averages preserve the expectations of all native Hermitian test matrices, in particular the product observables. This proves the claimed convex hull by Theorem~\ref{thm:quotient} and $\pi P=\pi$.

By Lemma~\ref{lem:transfer} the independent word readouts have the stipulated separation, the forward one already with the fixed weights. The common row relation is an equality on the whole quotient, so passes to every block and to the group closure by finite-dimensional closedness of the common row space. There is no need to identify a choice of unitary phase in the different blocks.
\end{proof}
\section{A classification problem for matrix orbits}\label{sec:algebra}

For use in the proof we state an algebraic result separately. Take two nonscalar simple special Euclidean Jordan algebras. Here special means embeddable in Hermitian matrices with $x\circ y=(xy+yx)/2$. Fix a nonempty finite family of blocks. In each block $s$ take the tensor $J_s$ of two unital irreducible Jordan representations into complex Hermitian matrices. Irreducible means the complex associative envelope on each factor acts irreducibly. To represent states divide each local image by the matrix trace of the image of a primitive idempotent. Use unscaled images for tests, identifying Jordan duals by the trace pairing.

\begin{theorem}[Classification of a common sender orbit]\label{thm:matrix}
Let a compact connected group act continuously by simultaneous unitary conjugations, with representatives $g_s$ in each block. Suppose for each group element $g$ and each $x\in A$ there exists a single $r_g(x)\in T$ such that
\begin{equation}\label{eq:common}
 g_sJ_s(x\otimes I)g_s^*=J_s(r_g(x)) \quad\text{in every block}.
\end{equation}
Suppose contractions of these rows against sender states separate traceless receiver differences. Conversely, for each nonzero traceless sender difference some transported receiver test in some block detects it against some receiver preparation. Then both sites are complex Hermitian matrix systems and all blocks have the same relative orientation.
\end{theorem}

In a complex matrix system an irreducible representation is ordinary or transposed up to unitary basis change. Relative orientation records whether those choices agree. Transposing a whole block changes both choices together. For real and quaternionic orders at least three there is one standard irreducible representation. For spin factors use the irreducible Clifford representations, including both possibilities in odd vector dimension \cite[Table 1 and Appendix C]{BGW}. The inverse group permits either state or test conventions. A fixed weighted average detecting a difference ensures detection in some block. Equation~\eqref{eq:common} is required even for blocks of weight zero.

\paragraph{How the classification is proved.}
Section~\ref{sec:spin} treats the remaining spin cases. For the matrix systems, suppose a field is noncomplex or two blocks have incompatible orientations. Proposition~\ref{prop:controlled} then forces each gate separately into controlled form, with bases that may vary from gate to gate. Proposition~\ref{prop:mult} puts a single multiplication law on the partial adjoint. This makes it possible to split the infinitesimal action into receiver rotations and odd directions. The key remaining task is to prove that the \emph{sender} coefficients of the latter commute. The commutation of the receiver coefficients of an individual direction does not suffice. Sections~\ref{sec:symmetric}--\ref{sec:currents} and Appendix~\ref{sec:alternative} give two routes through this step.

\paragraph{Equal copies.}
In any one block the conjugates of the sender generate the full complex matrix algebra. At identity they give the entire sender envelope by irreducibility. Using sender matrix units on both sides of an orbit row and summing equal diagonal copies extracts each receiver coefficient, since Hermitian sender basis elements remain independent over $\C$. These coefficients span $B$ by separation and the constant test and generate the receiver envelope. Thus in identical representations two actions on the same orbit agree on a generating set by~\eqref{eq:common} applied to all products of group elements. Their conjugations coincide. No alignment of unitary phases is required.
\section{Eliminating the other spin factors}\label{sec:spin}

We prove Theorem~\ref{thm:matrix} in stages. Throughout, tests are transported by conjugation and $\mathcal O$ denotes the real span of transported sender tests. Work in one block unless indicated. A spin factor of vector dimension $n$ has represented space
$\R I+\Gamma(\R^n)$ with
$\{\Gamma(x),\Gamma(y)\}=2\langle x,y\rangle I$, where braces denote anticommutator. Dimension three gives the complex qubit, retained for the matrix proof. This section includes quaternionic order two ($n=5$). We do not identify distinct Clifford representations on fixed tests.

Use skew-Hermitian implementers $L$ for velocities, with action $[L,\cdot]$, by taking the identity component of the compact inverse image under unitary implementation. It still maps onto the given connected group since its image is closed and of finite index. Expand in a Hermitian receiver basis adapted to $B$. By~\eqref{eq:common} coefficients outside $B$ commute with $A$ and hence are scalar. The remaining commutators preserve $A$ and are derivations of its Jordan product. Representatives modulo imaginary scalars are skew matrices over the given field in the matrix cases and bivectors for a spin factor, by the usual Jordan automorphisms \cite{LocalFK,BGW}. For balls this follows directly from rotations. Use $\Gamma(v)\Gamma(u)/2$ for the rotation sending $u$ to $v$ and $v$ to $-u$ on an orthonormal pair. Thus
\begin{equation}\label{eq:spinL}
 L=I\otimes K_L+\sum_\alpha C_\alpha\otimes M_\alpha(L),\qquad M_\alpha(L)\in B ,
\end{equation}
in a fixed real basis of sender derivations with these representatives. The abstract derivation coefficients agree in all blocks by~\eqref{eq:common}. If a nonzero sender derivation commutes with all these coefficients, its implementing rotations commute with the velocities (a scalar commutator vanishes by trace). Differentiating invariance of receiver readings contradicts forward readout in all blocks at once. This excludes the disk sender since its rotation algebra is one-dimensional.

\subsection{A spin sender of vector dimension at least four}
We prove that the receiver reads no sender difference. Products of distinct Clifford generators have trace zero except for the empty product and possibly the full odd product, by conjugation by generators. Trivectors are therefore independent and orthogonal to scalars and vectors. Bivectors are orthogonal to vectors. Identify bivectors with real skew matrices acting on vectors. The vector part of the commutator of~\eqref{eq:spinL} with a vector row uses $[C,\Gamma(x)]=\Gamma(Cx)$ and the receiver Jordan product. The remaining part uses $\{C,\Gamma(x)\}$, a fixed nonzero multiple of the image of $C\wedge x$. Consequently the orbit of the traceless sender consists only of vector rows, by iteration and exponentiation. The orbit span is invariant under differentiation by finite dimensionality. For each vector row in this span, written as $\sum_j\Gamma(x_j)\otimes B_j$,
\begin{equation}\label{eq:triv}
 \sum_{\alpha,j}(C_\alpha\wedge x_j)\otimes[M_\alpha(L),B_j]=0 .
\end{equation}
Inserting the first derivative of $\Gamma(x)\otimes I$ shows that the $M_\alpha(L)$ commute. In detail the map on the exterior square of bivectors
\[
 c\wedge_{\rm ext} f\longmapsto
   \big(x\mapsto c\wedge(fx)-f\wedge(cx)\big)
\]
is injective. A kernel tensor $U_{ab,cd}$, skew within each pair and under pair interchange, satisfies
$U_{ab,dc}+U_{bc,da}+U_{ca,db}=0$.
Interchanging $c,d$ reverses the first term and preserves the sum of the other two. Thus every entry vanishes.

\paragraph{Common coefficient space.}
Diagonalize all $M_\alpha(L)$ in the complex receiver representation. In receiver indices write
\[
 L_{ij}=\delta_{ij}C_i+K_{ij}I,\quad
 M_{ij}=D_{ij}+N_{ij}I,\qquad
 \Delta=C_i-C_j,\quad F=(C_i+C_j)/2 ,
\]
where $M$ is any other velocity and $D_{ij}$ is a complex combination of real bivectors. Indices include multiplicities. By~\eqref{eq:triv} each vector row at $ij$ lies in the kernel of $\Delta\wedge\cdot$. Between any two distinct joint labels some such block is nonzero. Indeed the projections belong to $B$ by polynomial calculus in a separating combination. In a common Jordan frame a Peirce direction connects any two different primitive idempotents by the matrix entries or a perpendicular spin vector. Reverse readout spans $B$ by receiver coefficients. Thus each nonzero $\Delta$ is simple, since a two-form wedging to zero with a nonzero vector is divisible by that vector (take a nonzero real or imaginary part). When $\Delta\ne0$, the first $M$ derivative gives $\Delta\wedge D_{ij}x=0$ for all $x$, so $D_{ij}\in\C\Delta$ by skewness.

Choose $L$ generic, maximizing both the number of joint labels and the dimension of $E_L=\Span_\R\{C_i-C_j\}$. The latter is the rank of the coefficient array after subtracting normalized receiver traces. For the former use the rank of the powers of a fixed real combination separating a maximal list somewhere. These are open dense conditions by minors. Within a repeated label all compressed coefficient matrices of $M$ are scalar. Indeed for any separating combination the first-order shifts under $L+tM$ are eigenvalues of the compressed perturbation and cannot split the cluster. This perturbation rule follows by projecting the eigenvector equation onto the cluster, dividing by $t$ and passing along a convergent subsequence of orthonormal bases (the eigenvalue shifts are Lipschitz by min--max). Vary the combination in an open set.

Join distinct labels when some $K_{ij}$ or some $D_{ij}$ for some $M$ between them is nonzero. The graph is connected. Across any split the bivector part of $[L,M]_{ij}$ would be $N_{ij}\Delta$, which must vanish by the graph definition applied to the bracket. All velocities would preserve the split, contrary to the Peirce test.

For a $K$ edge, $[C_i,C_j]\in E_L$. To verify this, the second derivative on vectors has diagonal blocks $C_i^2$ and off-diagonal blocks $-K_{ij}\Delta$. In the third derivative the contribution at $ij$ from the average rotation is $-K_{ij}F\Delta$, and commuting $K$ with the diagonal adds $-K_{ij}(F\Delta+\Delta F)$. Terms beginning with $\Delta$ have image in its plane. The remaining expression must have image in the plane too by~\eqref{eq:triv}, so by skewness
\begin{equation}\label{eq:triangle}
 -2K_{ij}[F,\Delta]+\sum_k K_{ik}K_{kj}(C_i-2C_k+C_j)\in\C\Delta .
\end{equation}
The sum belongs to $E_{L,\C}$, proving the claim. The bivector coefficient of $[L,M]_{ij}$ is
\begin{equation}\label{eq:biv}
 [F,D_{ij}]+\sum_k(K_{ik}D_{kj}-D_{ik}K_{kj})+N_{ij}\Delta .
\end{equation}
Indeed the anticommutator of bivectors has grades zero and four, orthogonal to grade two even for $n=4,5$. The coefficient belongs to $\C\Delta$. For a $K$ edge this gives $D_{jj}-D_{ii}\in E_L$, since all other terms are already in its complexification. For a $D$ edge the same follows from $\sum_k D_{ik}\wedge_{\rm ext} D_{kj}=0$ by commutation of the receiver coefficients of $M$. Terms outside $i,j$ lie in $\bigwedge^2 E_{L,\C}$, and $D_{ij}\ne0$ holds on a dense set of $M$. Equation~\eqref{eq:biv} now gives $[C_i,C_j]\in E_L$ on these edges too.

By connectivity $E_L$ equals the fixed space $E$ spanned by all centered coefficients of all velocities. For their mean labels $R_L$ (counting multiplicities) we have
$[R_L,E]\subset E+[E,E]$, since edge differences span $E$. This extends to every $L$ by density. Reverse readout precludes $E=0$.

\paragraph{Geometry and paths.}
Polarizing the simple differences from one fixed label using their pairwise differences gives $c\wedge f=0$ for all $c,f\in E$. Thus the planes lie in a three-space or share a line. Two distinct planes meet on a line and span a three-space. A plane outside it meeting both must contain the line and cannot meet an interior plane missing the line. Let $D$ be the sum of the planes. All $R_L$ preserve $D$, since $[R_L,c]$ is supported there and the images of $c$ span $D$. Factor out the complementary rotation, which commutes with the mixed terms. If $\dim D\le3$, the remaining sender coefficients of exponentials and their adjoint products are even Clifford elements of $D$, sums of scalars and bivectors. They pair to zero with sender vectors by the trace test.

Otherwise $E=e_0\wedge W$, $D=\R e_0\oplus W$ orthogonal. Write $T(q)$ for the corresponding rotation, so $T(q)e_0=q$, $T(q)x=-\langle q,x\rangle e_0$ on $W$. For generic $L$ write $C_i|_D=R+T(q_i)$ with $R\in\mathfrak{so}(W)$. Since edge commutators belong to $E$, their $W$-rotation parts vanish, giving $q_i\wedge q_j=0$. On a triangle all three labels therefore lie on one line through zero, including when one is zero. Intermediate terms on a $K$ edge in~\eqref{eq:triangle} are multiples of $\Delta$, also for repeated labels. Hence $[C_i,C_j]$ is proportional to $\Delta$ and vanishes by trace orthogonality. On a remaining edge take $D_{ij}\ne0$ in~\eqref{eq:biv}. Since $K_{ij}=0$, only triangles or repeated labels contribute in the sum, giving the same conclusion. Consequently $R$ kills every edge difference and is zero. This holds by density for the mean rotation's $W$-part for every $L$.

For any fixed $L$ let $P_i$ now denote the projections onto whole joint eigenspaces. Suppose $k$ is least with $P_iK^kP_j\ne0$ for some linearly independent labels $q_i,q_j$. In the vector derivative a receiver move is $[K,\cdot]$, and the mixed action in a block is the average of its two endpoint rotations $U_i=T(q_i)$ and $U_j=T(q_j)$. Write a vector row as a tensor $x\otimes B'$ with the Clifford map on $x$ understood, and extend linearly. The two terms of the derivative on such rows are
\[
 \mathcal K(x\otimes B')=x\otimes[K,B'],\qquad
 \mathcal M(x\otimes B')=\tfrac12\sum_a U_a x\otimes(P_aB'+B'P_a).
\]
Here we have already projected to vectors. This projection gives the correct iterates because the full derivative preserves the span of the vector orbit rows by~\eqref{eq:triv}. In particular the $r$th derivative is obtained by applying $(\mathcal K+\mathcal M)^r$ to $x\otimes I$. Each ordered sequence of the two maps occurs once. A left move contributes $K$ and a right move contributes $-K$ on the respective side of the receiver matrix.

Expand commutators into left and right multiplications. Each mixed action inserts on one side a projection with nonzero label, because the zero rotation vanishes. Between insertions collect the successive powers of $K$. The resulting receiver products have the form
\[
 P_iK^{r_0}P_{a_1}K^{r_1}\cdots P_{a_s}K^{r_s}P_j,
 \qquad \sum_\ell r_\ell=\text{number of moves}.
\]
Only mixed actions insert the projections, so cancellation of individual walks inside a matrix power is respected. Fewer than $k$ moves cannot connect the chosen endpoints since all consecutive nonzero labels would be collinear by minimality. With $k$ moves any insertion strictly inside the path would have to be collinear with both endpoints, also impossible.

For instance, with just one mixed action followed by $k$ moves the receiver block from label $a$ contains
\[
 P_i(\ad K)^k(P_a)P_j
   =\sum_{r=0}^k(-1)^r\binom{k}{r}P_iK^{k-r}P_a K^rP_j .
\]
For a nonzero label only $r=0$ and $r=k$ can survive, and these require $a=j$ and $a=i$ respectively. The $(k+1)$st derivative on $e_0$ at $ij$ is therefore
$(q_j+(-1)^kq_i)P_iK^kP_j$. The single mixed action must be first since the starting receiver coefficient is $I$. For even $k$ this violates~\eqref{eq:triv}, which requires the plane of $e_0,q_i-q_j$. For odd $k$, project the $(k+2)$nd derivative on $x\in W$ to $W$. Only two mixed actions and $k$ moves contribute. Indeed a single mixed action sends $W$ into $\R e_0$, and three or more leave fewer than $k$ moves. The complementary rotation removed above has no action on these vectors. Omitting the common receiver factor, consecutive mixed actions at the start give $(U_j^2-U_i^2)x$. First and last give $(U_i+U_j)(U_j-U_i)x/2$. For an intermediate position write the word as $\mathcal K^{k-r}\mathcal M\mathcal K^r\mathcal M$, $0<r<k$. The first insertion forces all $k$ moves to one side, since otherwise that insertion would have moves on both sides. If all moves are on the left, the left half of the second insertion has $r$ moves to its right and $k-r$ to its left, so vanishes. The right half meets the first projection and gives $U_j^2x/2$. With all moves on the right the surviving half gives $-U_i^2x/2$, since $k$ is odd. There is exactly one choice of move sides in each case. Each of the $k-1$ intermediate positions thus contributes $(U_j^2-U_i^2)x/2$. The sum is therefore
\[
 \tfrac{k+1}{2}(U_j^2-U_i^2)x+
 \tfrac12(U_i+U_j)(U_j-U_i)x .
\]
Using $U_aU_bx=-q_a\langle q_b,x\rangle$ on $W$, the difference $(U_j^2-U_i^2)x$ reduces modulo $\R(q_i-q_j)$ to $\tfrac12(q_i+q_j)\langle q_i-q_j,x\rangle$. The other product $(U_i+U_j)(U_j-U_i)x$ equals $(q_i+q_j)\langle q_i-q_j,x\rangle$ exactly. Thus the displayed sum reduces to
\[
 \tfrac{k+3}{4}(q_i+q_j)\langle q_i-q_j,x\rangle .
\]
Taking $x=q_i-q_j$ again contradicts~\eqref{eq:triv}.

Thus powers of $K$ never connect independent labels. Expanding $e^L$ between its mixed factors now uses only one line of nonzero labels per surviving product. The implementing bivector on that line squares to a scalar. The resulting sender coefficients, after removing the complementary rotation, lie in the complex span of identity and the $T(q)$ in the Clifford representation. Their adjoint products have only scalar and bivector terms since all these planes share $e_0$. The factored rotation cancels in receiver tests. Every element of a compact connected group is an exponential by maximal tori. Thus no receiver reading detects a traceless sender input.

\subsection{A noncomplex spin receiver}
The sender is now a matrix system. Use receiver generators $\Gamma_i$ in an orthonormal vector basis, $n=2$ or $n\ge4$. Write
\[
 L=R_L\otimes I+\sum_i C_{Li}\otimes\Gamma_i+I\otimes D_L .
\]
For a complex sender absorb the projection of $D_L$ onto the $i\Gamma_j$ (here $i=\sqrt{-1}$) into imaginary scalars in $C_{Lj}$. For an orbit row $S=S_0\otimes I+\sum_j S_j\otimes\Gamma_j$ we have
\begin{equation}\label{eq:spinforbid}
 \{C_{Li},S_j\}=\{C_{Lj},S_i\}\qquad (i\ne j).
\end{equation}
Indeed the receiver bivectors are independent and orthogonal to the receiver rows by the Clifford trace calculation. For a complex sender the term $[D_L,\Gamma_j]$ has zero projection on bivectors since their commutators with $\Gamma_j$ are vectors. For the other senders first project on the skew sender space orthogonal to $iA$ in the real trace metric. Anticommutators here are native skew matrices, orthogonal to $iA$ since the complex trace of a product of native matrices is real. These projections can equivalently be taken on Hermitian spaces by moving an imaginary unit between the two skew factors.

After this cancellation the receiver action of $D_L$ preserves $B$, since the receiver coefficients of the rows span $B$ and all remaining terms are in $A\otimes B$. It is a rotation $K_L$ on vectors. On $\mathcal O$ the action is consequently
\[
 r_L\otimes I+I\otimes K_L+\sum_j c_{Lj}\otimes J_{\Gamma_j},
\]
where lower-case letters denote commutator derivations and $J$ Jordan multiplication.

For skew sender representatives $C,F$, the identity
$\{C,[F,T]\}=\{F,[C,T]\}$ for all $T\in A$ forces proportional derivations, as does $\{C,[F,T]\}=0$. Compress at $T=ww^*$, $w$ a unit vector, to $w^\perp$. The first expression becomes $ab^*-ba^*$ for the projections $a,b$ of $Cw,Fw$, the other order its negative. Vanishing forces real collinearity even over $\HH$, since $ab^*=ba^*$ first puts the two nonzero vectors on a common right line and then makes the ratio real. The two induced Killing fields on the connected projective space of rank-one projectors are pointwise dependent. On an open patch where one is nonzero the other is $f$ times it. The Killing equation gives $df\otimes Z^\flat+Z^\flat\otimes df=0$ for the nonzero field $Z$, so $f$ is constant there and real analyticity extends the dependence.

Apply~\eqref{eq:spinforbid} to the first derivative of a sender test. The mixed tensor of derivations has rank at most one, for every $L$. A linear subspace of such tensors has a common factor on one side, since two independent factors on both sides would give rank two on addition. It is nonzero by reverse readout.

If there are independent receiver axes, write the tensors $c\otimes p_L$ with fixed nonzero $c$. The mixed part of a bracket modulo $\R c$ is
$[r_L,c]\otimes p_M-[r_M,c]\otimes p_L$ by applying both orders to sender tests (the two Jordan products agree). It must vanish. Taking independent axes and then using linearity gives $[r_L,c]\in\R c$ and hence zero by compactness. This contradicts the centralizer test above.

For a common unit axis $p$, write the tensors $c_L\otimes p$. Some $K_Lp$ is nonzero or all receiver coefficients would stay in the span of $I,\Gamma(p)$. The perpendicular part of the bracket on sender tests gives
$c_M\otimes K_Lp=c_L\otimes K_Mp$.
Hence $c_L=a_L c$ for a fixed nonzero $c$ and real $a_L$. Any perpendicular imaginary scalar coefficient vanishes by~\eqref{eq:spinforbid} on a nonzero first derivative. Choose any $L$ with $a_L\ne0$, so $K_Lp\ne0$. The perpendicular vector part on the second derivative is $a_L cT\otimes K_Lp$. On the third it is
\[
 a_L(2r_LcT+c r_LT)\otimes K_Lp+
 a_LcT\otimes(K_L^2p)_{p^\perp}.
\]
This follows from $J_{\Gamma(p)}^{} \Gamma(p)=I$ and its vanishing on perpendicular vectors. By~\eqref{eq:spinforbid} the axial coefficient of $L$ anticommutes with $cT$ for all $T$, and then with $[r_L,c]T$. The second proportionality test gives $[r_L,c]=0$ as before, for all $L$ by density. The centralizer contradiction finishes the spin cases.
\section{From a common sender orbit to controlled gates}\label{sec:gates}
It remains to prove Theorem~\ref{thm:matrix} for matrix systems
$A=\Herm_d(\mathbb F)$ and $B=\Herm_m(\mathbb D)$, where
$\mathbb F,\mathbb D\in\{\R,\C,\HH\}$. We argue by contradiction throughout the matrix proof.
Either a field is noncomplex or both relative orientations occur.
All noncomplex matrix orders under consideration are at least three.
The aim of this section is to show that \emph{each} gate admits a pair of receiver bases in which it has only diagonal blocks.
The bases can depend on the gate. Subsequent sections address compatibility under multiplication.

\subsection{The real algebra of implementers}
Call a matrix over the indicated field native. Write $*$ for its adjoint and use the real part of its native trace for real inner products.
Real and quaternionic matrices are represented in complex matrices of the same and twice the order, respectively. In these two cases the native algebra is fixed by conjugation by the standard antiunitary (complex conjugation or the quaternionic structure).
Use the real star algebra
\[
 \mathcal N=M_d(\mathbb F)\otimes_{\R} M_m(\mathbb D).
\]
With at most one complex field use one represented block, choosing the ordinary orientation for the complex site by transposing the whole block if necessary. The indicated representation of $\mathcal N$ is faithful, as each noncomplex algebra is a real form of its full matrix envelope. If one field is complex the representation is onto all complex matrices as a real algebra.
For two complex fields use both blocks, with the sender aligned. Now
$X\otimes Y\mapsto(X\otimes Y,X\otimes\overline Y)$
identifies $\mathcal N$ with the real algebra of pairs of complex matrices, by $\C\otimes_\R\C\simeq\C\oplus\C$.
Complex conjugation here agrees with transpose on Hermitian receiver tests.
The other copies have the same conjugations by the generating property of the sender orbit.

When neither field is complex, let $\Theta$ be the tensor of the two antiunitaries. Conjugation by $\Theta$ fixes $\mathcal N$ pointwise, and this is exactly its fixed algebra by complexification.
Every transported sender test belongs to $A\otimes B$ by~\eqref{eq:common}, hence is fixed.
A unitary implementer $g$ acts by conjugation on this orbit. Thus $g$ and $\Theta g\Theta^{-1}$ act identically on it and differ only by a scalar phase, since the orbit generates the complex envelope. A phase change of $g$ makes it fixed as well.

We can therefore work with a connected compact group $G$ of unitary implementers in $\mathcal N$. Indeed, take the identity component of the full inverse image of the given conjugation group. It still surjects, since a compact Lie group has finitely many components and a connected Lie group has no proper closed subgroup of finite index. We reuse $G$ for this lift. All readout tests are retained. In particular the receiver coefficients of the transported sender tests, extracted with arbitrary real sender functionals, span $B$. They contain $I$ and separate every trace-zero difference.

\begin{proposition}[Controlled form]\label{prop:controlled}
For every $g\in G$ there are native unitary sender matrices $A_j$ and native orthonormal receiver bases $(u_j),(v_j)$ such that
\begin{equation}\label{eq:gateform}
 g=\sum_{j=1}^m A_j\otimes u_jv_j^* .
\end{equation}
\end{proposition}

The connection between a controlled form and common singular bases is classical in the complex case \cite[Lemma 2]{CYgate}, \cite[Propositions 6.2--6.4]{DNPgate}. We derive the needed identities and their field constraints. Two parts of the proof will also apply to an analytic family indexed by a connected real analytic manifold containing a parameter with value $I$, without assuming a group law. In such a family we require the sender row condition on each member and its inverse.

\subsection{An alternating tensor for a noncomplex sender}
Write $\mathfrak u_{\mathbb F}(d)$ for the real space of native skew-adjoint matrices, $A_0$ for the trace-zero part of $A$, and $\{C,T\}=CT+TC$.
\begin{lemma}\label{lem:wedge}
For $\mathbb F=\R,\HH$ define
\[
 F(C,D)T=\{C,[D,T]\}-\{D,[C,T]\}.
\]
The map $(Z,\sum C\wedge D)\mapsto (T\mapsto [Z,T]+\sum F(C,D)T)$
from $A_0\oplus\bigwedge^2\mathfrak u_{\mathbb F}(d)$ to real-linear maps on $A$ with values in native matrices is injective.
\end{lemma}
\begin{proof}
Let $K=\sum [C,D]$. Then
$\sum F(C,D)T=KT+TK+2\sum(DTC-CTD)$.
Take an orthonormal basis $(T_a)$ in the real trace metric on $A$ consisting of diagonal units and
$(E_{ij}q+E_{ji}\bar q)/\sqrt2$ for $i<j$ and the standard real field units $q$.
With $\beta=\dim_\R\mathbb F$,
\[
 \sum T_a^2=N I,\qquad \sum T_a C T_a=bC,\qquad
 N=1+\beta(d-1)/2,\quad b=\beta/2-1 .
\]
For the second formula a diagonal entry of $C$ is retained and the other diagonal contributions vanish by taking real parts. In the real case diagonal entries vanish. An off-diagonal entry gives $\sum_q q C_{ji} q/2$, using $\sum_q qxq=-2\bar x$ for $\HH$.

For a vanishing map evaluate at each $T_a$, multiply on the right by $T_a$ and sum. The alternating term gives $(N-b)K$, skew-adjoint. The other term gives the Hermitian matrix $\tfrac12\sum [T_a,[T_a,Z]]$. Hence $K=0$, and pairing the latter term with $Z$ gives $[T_a,Z]=0$ for all $a$. Diagonal units and elementary off-diagonal tests force $Z$ scalar, so $Z=0$.

For the residual tensor identity complexify. Put $J=I$ in the real case and use the standard symplectic form in the quaternionic case. The complexifications of skew and Hermitian matrices are the negative and positive eigenspaces of $C\mapsto J^{-1} C^{\mathsf T}J$, respectively. With $c=JC$, $h=JD$, put
$W=\sum(c\otimes h-h\otimes c)$ in four indices. The remaining identity says that contraction of its middle two indices with every $TJ^{-1}$ is zero, by left multiplication by $J$.
For real matrices $c,h$ are skew-symmetric and $TJ^{-1}$ ranges over the symmetric matrices. For quaternionic matrices these symmetries are reversed. Consequently all three adjacent transpositions act on $W$ by the same sign. The even permutation interchanging the pairs must fix $W$, yet negates it by construction. Thus $W=0$.
\end{proof}

\subsection{A relative remainder bound for a noncomplex sender}
\begin{proof}[Proof of Proposition~\ref{prop:controlled} for $\mathbb F\ne\C$]
Choose a real basis $(C_a)$ of native skew sender matrices.
Local coordinates in the unitary group of $\mathcal N$ at $I$ are
\[
 g=e^{Y+Z}(I\otimes V),\qquad
 Y=\sum_a C_a\otimes p_a,\quad p_a\in B,\qquad
 Z\in A_0\otimes\mathfrak u_{\mathbb D}(m)
\]
with $V$ a native receiver unitary. The derivative is invertible by decomposing each native algebra into its two adjoint eigenspaces.
Write $t=\|Y\|+\|Z\|$ and $c=\sum_{a<b}\|[p_a,p_b]\|$ in fixed matrix norms.
Project the conjugation of $T\otimes I$ onto skew times skew. The projection is zero since the transported row is in $A\otimes B$. The commutator expansion gives, uniformly for $\|T\|\le1$,
\begin{equation}\label{eq:relative}
 0=[Z,T\otimes I]+\tfrac14\sum_{a<b} F(C_a,C_b)T\otimes[p_a,p_b]
       +O\big(t(\|Z\|+c)\big).
\end{equation}
Indeed the order-one $Y$ term has zero projection. The pure quadratic $Y$ term follows from the skew receiver part of $p_a p_b$, which is $[p_a,p_b]/2$. Terms of order at least two containing $Z$ cost $O(t\|Z\|)$ by absolute convergence.
For a pure term of degree $k\ge3$, replace the receiver word by its average with its reversal. This average is Hermitian, so projects to zero. Reversal costs at most $k^2$ adjacent swaps. Each error contains one commutator and $k-2$ remaining letters, giving a bound $k^2 M^k c\|Y\|^{k-2}/k!$ after summing all degree-$k$ terms, for fixed $M$. Summation proves the asserted relative bound, even for arbitrarily small $c$.

Lemma~\ref{lem:wedge} tensored with the receiver skew space gives a lower bound by a positive constant times $\|Z\|+c$ for the norm of the displayed leading map, treating commutators as independent unknowns. For small $t$ this forces $Z=0$ and $c=0$. Joint diagonalization of commuting Hermitian native matrices therefore proves~\eqref{eq:gateform} locally. Over $\HH$ one can diagonalize successively on eigenspaces, or use \cite[Theorem 2.4]{Loringgate}.

In any fixed real basis of the native sender algebra write $B_p$ for the receiver slices of $g$. Locally both $B_pB_q^*$ and $B_p^*B_q$ are Hermitian for every $p,q$. These polynomial identities extend by real analyticity throughout the connected parameter space. Thus the Hermitian block matrices
$\left(\begin{smallmatrix}0&B_p\\ B_p^*&0\end{smallmatrix}\right)$ commute. They have no common kernel, since $g$ and $g^*$ are invertible. Changing the sign on the lower half interchanges opposite lists of joint eigenvalues. Choose an orthonormal basis on one side of each pair. Orthogonality to all sign-changed vectors shows that the upper and lower halves separately give orthonormal bases after multiplication by $\sqrt2$. This gives common left and right bases for the slices with real diagonal entries. Reassembly gives~\eqref{eq:gateform} with unitary labels by $g^*g=I$.
\end{proof}

\subsection{Complex sender and the receiver corners}
For an antecedent of the commutation argument using partial transpose in the complex case, see \cite[Theorem~78.7]{Li137}. Here the common expression is imposed only on the sender orbit. We need controlled form for each member of a group, including the cases with a real or quaternionic receiver.
\begin{proof}[Proof of Proposition~\ref{prop:controlled} for $\mathbb F=\C$]
Use ordinary complex receiver slices $V_{ia}$ of the first implemented gate, where $i,a$ are output and input sender indices. Write $p=(i,a)$, $q=(j,b)$. Testing the complex linear extension of the row on the matrix unit $E_{ab}$ extracts $V_p V_q^*$ at $ij$.
For two opposite orientations the second gate has slices $W_p$ satisfying
\begin{equation}\label{eq:gram}
 W_pW_q^*=(V_pV_q^*)^{\mathsf T}.
\end{equation}
For a real or quaternionic receiver the same equation holds with $W_p=J V_p$, since $V_pV_q^*$ is fixed by the receiver transpose or symplectic transpose. Here $J$ is the corresponding unitary form.

We spell out the invertible-block argument, related to the low-rank positive partial transpose calculation in \cite[Lemmas 3--5]{HLVCgate}.
Near $I$, $L=V_{11}$ is invertible. Write $V_p=LH_p$, $W_p=\bar L K_p$. Equation~\eqref{eq:gram} implies $K_{11}$ is unitary and $K_p=H_p^{\mathsf T}K_{11}$. Substitution gives $[H_p,H_q^*]=0$. Thus the $H_p$ are commuting normal matrices. Since $\sum_p V_p V_p^*=dI$, also $L^*L=d(\sum H_p H_p^*)^{-1}$ is diagonal in their joint basis. Hence all $V_pV_q^*$ commute by polar decomposition of $L$.

Commutation extends by analyticity to every parameter. In a basis diagonalizing this adjoint-closed family, the spaces spanned by the $i$th rows of all slices are orthogonal for distinct $i$. All are nonzero by unitarity, hence one-dimensional. This gives common right vectors and an ordinary complex controlled form with unitary sender labels. In the two-block case the conjugate output basis works for the other block by~\eqref{eq:gram}.

Group labels with equal sender conjugation, absorbing phases into the receiver factors. Write $Q_l,P_l$ for the output and input projections of the groups. The receiver coefficients of the transported Hermitian sender tests are real diagonal in the output basis and distinguish the groups by definition. A generic real linear combination separates them all, so interpolation gives $Q_l\in B$. Apply the argument to the inverse for $P_l$. The matching of output and input groups is unique because the corresponding conjugations are inverses. In a second block both systems of projections are conjugated and the same labels can be chosen.
We have proved for the entire analytic family that each corner from $P_l$ to $Q_l$ has the form $A_l\otimes V_l$ with $V_l$ a complex unitary isomorphism. At this point the isomorphism need not be native.

Now use the group law and reverse separation. Compress the receiver coefficients of all transported sender rows to $P_l$. They span $P_lBP_l$ by separation. After conjugation by $g$ their images belong to $Q_l BQ_l$, since on this corner the sender map is the invertible conjugation by $A_l$. For a noncomplex receiver this means that in native bases $V_l$ carries the native Hermitian space onto itself. Except for a quaternionic line its complex commutant is scalar by the diagonal units and off-diagonal tests. Comparing the conjugated antiunitary with the original one thus shows $V_l$ is native up to phase. On a quaternionic line use $U(2)=U(1)\mathrm{Sp}(1)$.
For two orientations, the second isomorphism induces the conjugate action on the entire Hermitian corner, so is $e^{i\theta}\bar V_l$. Multiply $A_l$ by $e^{i\theta/2}$ and both isomorphisms by $e^{-i\theta/2}$ to make them conjugates. Resolving each native corner into orthonormal columns gives~\eqref{eq:gateform}.
\end{proof}

\begin{lemma}[Velocity pencil]\label{lem:pencil}
For a Lie group of gates of form~\eqref{eq:gateform}, each Lie velocity has the form
\begin{equation}\label{eq:vel}
 X=I\otimes K_X+S_X,\qquad S_X=\sum_a C_a\otimes p_a(X),
 \qquad [p_a(X),p_b(X)]=0,
\end{equation}
where $K_X$ is native skew, $p_a(X)\in B$ and $(C_a)$ is a real basis of the native skew sender matrices, including the scalar skew direction when present.
If $S_X$ has diagonal labels $C_i'$ in a joint receiver basis, the $ij$ entry of $S_Y$ for another velocity is, in each real receiver coordinate, a multiple of $C_i'-C_j'$ whenever the latter is nonzero.
\end{lemma}
\begin{proof}
Use a real sender basis containing $I$ and otherwise consisting of Hermitian or skew matrices. Write $B_0(t)$ for the slice of $I$ and $B_a(t)$ for any other slice of $\exp(tX)$. The products $B_a(t) B_b(t)^*$ are Hermitian for all $a,b$ by~\eqref{eq:gateform}, since the coordinates of all labels are real. As $B_0(0)=I$ and $B_a(0)=0$ for $a\ne0$, each $B_a'(0)$ for $a\ne0$ is Hermitian. Skew-adjointness of $X$ gives the decomposition. For two nonidentity slices the second-order coefficient gives Hermiticity of $B_a'(0)B_b'(0)$, proving commutation.
Differentiate $[p_a(X+tY),p_b(X+tY)]=0$ at zero in the diagonal frame. If $\delta_a$ is the difference of diagonal entries of $p_a(X)$, then $\delta_a p_b(Y)_{ij}=\delta_b p_a(Y)_{ij}$. This proves the entry assertion in each real coordinate of $\mathbb D$.
\end{proof}

\section{The partial adjoint on the generated group}\label{sec:delta}
Let $\Gamma(X\otimes Y)=X^*\otimes Y$ on the real algebra $\mathcal N$.
By~\eqref{eq:gateform}, $\Gamma$ takes every element of $G$ to a unitary.
To obtain a symmetric pair we need a product law. There are two obstructions. A map taking values in unitaries need not have a group as image, and even a triple map can reverse multiplication. We address them in turn.

\begin{lemma}[Isometry on a subgroup]\label{lem:istriple}
Let $F$ be a complex-linear unital star-preserving isometry for the Hilbert--Schmidt metric of a faithful positive trace $\tau$ on a finite direct sum of complex matrix algebras. Suppose $F$ takes a connected compact subgroup $G$ of the unitaries into the unitaries. Then for $g\in G$ and $X,Y,Z$ in its Lie algebra,
\begin{align*}
 F(e^X)&=e^{F(X)},&
 F(e^X g e^X)&= e^{F(X)}F(g)e^{F(X)},\\
 F([[X,Y],Z])&=[[F(X),F(Y)],F(Z)] .
\end{align*}
\end{lemma}

The domain on which unitarity is assumed can be a proper subgroup. For results on the full unitary group see \cite{Molnargate}.
\begin{proof}
For any word $w$ of exponentials of Lie elements with real parameters,
$F(w)F(w^{-1})=I$. Analytic continuation one parameter at a time gives the same equation for complex parameters, inverting the word in reverse order.
For $H=iX$ and real $t$ let
\[
 D(t)=F(e^{tH}),\qquad E(t)=D(t)^{-1}=D(-t),\qquad R(t)=E(t)D'(t).
\]
The Hermitian matrix $D(t)$ remains invertible along the line from $I$, so is positive definite. Both $R$ and $R'$ are similar by $D^{1/2}$ to Hermitian matrices, since
$R'=ED''-R^2$. We have $E'=-RE$, $E''=(R^2-R')E$, $D''=D(R^2+R')$. The isometry on the Hermitian derivatives and cyclicity give
\[
 \tau(R^2)=-\tau(E'D')=\tau(H^2),\qquad
 \tau(R^4)-\tau((R')^2)=\tau(E''D'')=\tau(H^4).
\]
Faithfulness and reality of the eigenvalues bound $\tau(R^4)$ uniformly by the first identity. But $E$ and $D'$ have entries that are finite sums of exponentials with real exponents by the spectral theorem. Thus $\tau(R^4)$ is constant, by considering both ends of the real line. At $t=0$ the equality $E''(0)=D''(0)$ gives $R'(0)=0$. The second identity now gives $R'=0$ everywhere. Solving $D'=D F(H)$ and continuing analytically proves the first claim.

Put $J=iY$. The matrix
\[
 e^{-tF(H)} F(e^{tH}e^{sJ}e^{tH})e^{-tF(H)}
\]
is positive for real $s,t$ by the same invertibility and continuity argument. Its trace is $\tau(e^{sJ})$ by pairing the middle term with $F(e^{-2tH})$ and using cyclicity. Thus its entries, again finite real-exponent sums in $t$, are bounded and constant. Set $t=0$ and continue both parameters back to the unitary group. Every element of a compact connected Lie group is an exponential. This proves the second identity.
Differentiation intertwines $T\mapsto XT+TX$ with its counterpart for $F(X)$ on the complex span of $G$, which is invariant under these domain maps by differentiation and contains the Lie algebra. Commuting two such maps and evaluating at $Z$ gives the last claim.
\end{proof}

For $\Gamma$ complexify $\mathcal N$ with the complex-linear extension of the product of the two real native traces. Each native algebra complexifies to one full complex matrix algebra or a pair of conjugate copies, in the latter case with equal trace weights. Thus this is a faithful positive trace. The complexification of $\Gamma$ preserves the star and is isometric by the tensor product inner product. The native $iI$ in a complex factor and the external imaginary scalar in the complexification are distinct. In particular this application of Lemma~\ref{lem:istriple} keeps all complex copies.

\begin{proposition}[Order of multiplication]\label{prop:mult}
Under the two separation hypotheses,
\begin{equation}\label{eq:mult}
 \Gamma(gh)=\Gamma(g)\Gamma(h)\qquad(g,h\in G).
\end{equation}
\end{proposition}
\begin{proof}
Write $\mathfrak g=\operatorname{Lie}(G)$ and $\mathfrak d=[\mathfrak g,\mathfrak g]$.
We use the splitting of Lie triple maps \cite[Theorem 3.2]{JMTgate}. Both $\mathfrak g$ and the Lie algebra generated by its image are compact, hence sums of a perfect and a central abelian algebra. We give the calculation to identify the two factors explicitly.
On $\mathfrak d$ put $\psi([X,Y])=[\Gamma X,\Gamma Y]$ and extend linearly. This is well defined and isometric since invariance of the real trace inner product and the triple identity give
\[
 \langle[\Gamma X,\Gamma Y],[\Gamma Z,\Gamma W]\rangle
  =\langle\Gamma[[X,Y],Z],\Gamma W\rangle
  =\langle[X,Y],[Z,W]\rangle .
\]
Moreover $[\psi(Z),\Gamma X]=\Gamma[Z,X]$ for $Z\in\mathfrak d$. Applying this to both entries of $[\Gamma X,\Gamma Y]$ gives the homomorphism law for $\psi$ by Jacobi. Put $T=(\psi-\Gamma)/2$ on $\mathfrak d$ and zero on the center. Expanding, and using the norm identity for central arguments, gives
\[
 [T(Z),\Gamma X]=-T([Z,X]),\qquad
 [T(Z),T(X)]=T([Z,X]).
\]
Thus $D=\Gamma+T$ commutes with $T$ in the sense $[D(X),T(Z)]=0$. The obstruction to a homomorphism can now be read directly on pairs of velocities. Since images of central elements commute with the whole image by the norm identity, we have
\[
 2T([X,Y])=[\Gamma X,\Gamma Y]-\Gamma[X,Y]
 \qquad(X,Y\in\mathfrak g).
\]
In particular $D$ is a homomorphism, as one sees by substituting $\Gamma=D-T$ and using the commutation and the homomorphism law for $T$. We show $T=0$.

Fix a velocity $X$ and use~\eqref{eq:vel}. In a joint receiver basis let $C_i$ be the diagonal labels of $S_X$, $K=K_X$, and $D_{ij}$ the entries of $S_Y$ for a second velocity $Y$, with sender factors and receiver scalars read in a real tensor product.
By Lemma~\ref{lem:istriple}, $\Gamma(X^3)=(\Gamma X)^3$. All terms except $S_X(I\otimes K)S_X$ agree separately because adjacent $S_X$ letters multiply on the same diagonal block. In the exceptional term the $ij$ entry is $C_iC_j\otimes K_{ij}$. Applying $\Gamma$ gives $C_jC_i\otimes K_{ij}$, whereas cubing after the sign change of $S_X$ retains the order $C_iC_j$. Thus
\begin{equation}\label{eq:cubic}
 [C_i,C_j]\otimes K_{ij}=0 .
\end{equation}
We claim that $[C_i,C_j]\ne0$ implies $D_{ij}=0$. Write $\Delta=C_i-C_j$, $A_{ij}=(C_i+C_j)/2$. Lemma~\ref{lem:pencil} gives $D_{ij}=\Delta\otimes q$ for some $q\in\mathbb D$.
Project $[X,Y]_{ij}$ onto skew sender matrices. Its projection is
\[
 [A_{ij},D_{ij}]
   +\sum_k (K_{ik}D_{kj}-D_{ik}K_{kj})
   +\Delta\otimes(K_Y)_{ij}.
\]
Here brackets with $A_{ij}$ act on the sender alone. The omitted anticommutator $\{\Delta,D_{ij}\}/2$ has Hermitian sender part. By the pencil lemma the projection is proportional to $\Delta$ in every receiver coordinate. Pair it with $[C_i,C_j]$ in the real sender metric. The pairing must vanish. Each intermediate term with $K_{ik}\ne0$ has $C_k$ commuting with $C_i$ by~\eqref{eq:cubic}, hence $C_k\ne C_j$ and $D_{kj}$ is proportional to $C_k-C_j$. Its pairing vanishes by trace invariance. The terms with $K_{kj}\ne0$ vanish the same way. The first term therefore gives $-\|[C_i,C_j]\|^2 q=0$, proving the claim. All receiver products here retain their displayed order.

To evaluate $2T([X,Y])$, terms involving a receiver-local letter cancel because $\Gamma$ commutes with its adjoint action. For the mixed terms use
\[
 [B_a\otimes p,B_b\otimes q]
 =\tfrac12[B_a,B_b]\otimes\{p,q\}
  +\tfrac12\{B_a,B_b\}\otimes[p,q].
\]
The simultaneous sign changes of $B_a,B_b$ preserve both terms, while the partial adjoint of the bracket negates just the first. Hence in a fixed skew basis $(B_a)$ we get
\[
 T([X,Y])=\tfrac12\sum_{a,b}[B_a,B_b]\otimes
                        \{p_a(X),p_b(Y)\}.
\]
Its $ij$ entry is $[A_{ij},D_{ij}]$. For unequal labels it vanishes by the claim and the pencil lemma.
Take $X$ generic, maximizing the number of distinct labels. On each repeated block all compressions of $p_a(Y)$ are scalar. Indeed choose a generic real linear combination of the $p_a(X)$ separating the labels. Along the pencil $X+tY$ none of its spectral clusters can split for sufficiently small $t$ by maximality. Differentiating the restriction to that cluster gives a scalar compression of the perturbation. Explicitly, the spectral projection is analytic by a fixed resolvent contour and the common eigenvalue is the trace on that cluster divided by its multiplicity. Differentiate the eigenprojection equation and compress at zero. Varying the combination on an open set proves the assertion for every coefficient. The maximizing set is open dense because one combination attaining the maximum has that many independent successive powers starting with $I$, a nonvanishing minor condition.

Consequently $T([X,\mathfrak g])$ is diagonal on the receiver with real diagonal coefficients. Take $X$ also nonzero in projection on each simple ideal of $\mathfrak d$. The Lie algebra generated by $[X,\mathfrak g]$ is $\mathfrak d$. It contains the orthogonal complement of the centralizer and is normalized by the centralizer, hence is an ideal meeting every simple summand. Since $T$ is a homomorphism, all of $T(\mathfrak d)$ is diagonal in this same frame. Its receiver coefficients therefore commute mutually and also commute with $p_a(X)$, the latter for every $X$ by density. More precisely, for any fixed $Z\in\mathfrak d$ and sender coordinate $\ell$, the matrix $(\ell\otimes\id)T(Z)$ is diagonal in each of the frames obtained from generic $X$. Its commutator with $p_a(X)$ therefore vanishes on a dense set. This argument takes the limit of a commutator with a fixed matrix and requires no continuous choice of diagonalizing frames.

In a common receiver diagonalization group indices by equality of the maps $T_i$ giving the diagonal sender entries of $T$. Between distinct groups all $S_X$ vanish. The off-block part of $[T(Z),\Gamma X]=-T([Z,X])$ gives
$(T_i(Z)-T_j(Z))\otimes(K_X)_{ij}=0$ for all $Z$, so $K_X$ vanishes there too. A nontrivial split would make every orbit row block diagonal on the receiver, contradicting reverse separation. Thus $T$ acts on the sender alone.

For local skew sender matrices $\Gamma$ negates the matrix and intertwines its commutator action. Hence
$X=\Gamma D(X)+T(X)$ with $\Gamma D(X)$ centralizing the entire image of $T$. Each exponential factors into a local sender rotation in the connected group generated by $T$ and a motion centralizing that group. Indeed if $g=e^X$ and $u$ is such a local sender rotation, then
\[
 g u g^{-1}=e^{T(X)}u e^{-T(X)}
\]
is again sender-local. Every $g$ has this form by compactness and connectedness. Rotating a sender input by $u$ can therefore only rotate the sender output, leaving every receiver reading unchanged, in every represented block. Forward separation forces the action to be trivial. The skew commutant of the sender tests is at most scalar, so perfectness of $\mathfrak d$ gives $T=0$.
Now $\Gamma$ is a Lie homomorphism on $\mathfrak g$. Its exponential identity and the local Baker--Campbell--Hausdorff formula give~\eqref{eq:mult} near the identity, hence everywhere by analyticity on $G\times G$.
\end{proof}

\subsection{Changing signs without adding physical controls}
\begin{proposition}[Symmetric enlargement]\label{prop:signed}
Set $\widehat G=\overline{\langle G,\Gamma(G)\rangle}$. It is compact, connected and obeys~\eqref{eq:gateform} and~\eqref{eq:mult}, with both readouts retained.
Its Lie algebra splits under the involution $\Gamma$ into even receiver-local velocities $I\otimes K$ and odd velocities $S$ of the form~\eqref{eq:vel} with commuting receiver coefficients.
\end{proposition}
\begin{proof}
A word has letters $g$ or $\Gamma(g)$ with $g\in G$. Changing a sign in~\eqref{eq:gateform} replaces each label by its adjoint while leaving both receiver frames unchanged.

\paragraph{First induction.}
We show that applying $\Gamma$ to a word changes all signs in their written order. This holds for a letter. Take outer labels $A,C$ of a longer word and middle word $b$, possibly $I$. Read the entry of $b$ between the first letter's input vector and the last letter's output vector in any real coordinate of $\mathbb D$, obtaining a sender matrix $Z$. The shorter identities with either outer letter omitted give $[A,Z]=[C,Z]=0$. Indeed, left multiplication by a controlled gate multiplies the relevant entry by $A$, whereas taking the partial adjoint reverses that sender product. Right multiplication gives the other equality.
The required identity at the two outermost vectors is
$C^*Z^*A^*=A^*Z^*C^*$.
Its truth is independent of the two signs because $Z^*$ commutes with both unitaries and $[A^{-1},C]=-A^{-1}[A,C]A^{-1}$, and likewise for $C$. For length two the middle word is $I$, so one chooses the matching sign on the other outer letter. At greater lengths only the first outer letter needs to be changed, keeping the middle word and its entries fixed. Choose the first sign equal to the second. These adjacent letters combine by~\eqref{eq:mult} on $G$, also after simultaneous sign change. The shorter identity now proves the assertion and completes the induction. Thus~\eqref{eq:mult} holds for all words.

\paragraph{Second induction.}
We show that every word $w$ satisfies
\begin{equation}\label{eq:allrows}
 w(T\otimes I)w^*\in M_d(\mathbb F)\otimes_\R B
       \qquad(T\in M_d(\mathbb F)).
\end{equation}
In particular this includes skew tests. It holds for a letter by~\eqref{eq:gateform}. The first induction alone gives a product identity. It supplies no assertion that arbitrary signed words belonged to the original control group, so row inclusion for the new words must be proved separately. At each length retain the controlled form for noncomplex senders and the complex corner form obtained before the final normalization for complex senders.

Take the shorter tail $h$ with sender labels $D_l$ and output projections $Q_l$. The first letter has the full form~\eqref{eq:gateform} with labels $A_i$. First choose its sign equal to the second, so the desired inclusion holds by coalescence. In each real coordinate of an off-diagonal receiver entry $ij$ in its input basis, the conjugated row from $h$ has sender coefficient
\[
 \Phi(T)=\sum_l w_l D_l T D_l^* ,
\]
where $w_l$ is that coordinate of $(Q_l)_{ij}$. The formula also holds for the complex corner form since the corner isomorphisms cancel in conjugation.

Each contributing $D_l$ commutes with both $A_i$ and $A_j$. Indeed both input vectors have nonzero overlap with $Q_l$. In the native controlled form apply~\eqref{eq:mult} to the first letter and tail, taking the corresponding outer entries and cancelling a nonzero real coordinate of the overlap. For a complex sender restrict the tail input to the native support $P_l$. In $\mathcal N$ the corner is
$D_l\otimes Y+iD_l\otimes Z$ with native receiver matrices $Y,Z$. For a noncomplex receiver this is decomposition in the complexification of a real form. For paired blocks extend the corner isomorphisms $V_+,V_-$ by zero on the orthogonal complements and solve
$Y+iZ=V_+$ and $\bar Y+i\bar Z=V_-$.
Projecting on the native supports on both sides preserves the equations, so uniqueness gives those supports for $Y,Z$. The nonzero overlap gives a native input vector and a real coordinate in which the pair of entries $(y,z)$ is nonzero. The same product identity gives commutation with $(y+iz)D_l$, which suffices.

It follows that $\Phi$ intertwines left and right multiplication by the real algebra generated by $A_i,A_j$ and their adjoints.
In opposite entries of a Hermitian receiver coefficient the receiver scalars are conjugates. Thus~\eqref{eq:allrows} for the chosen sign requires
$A_i\Phi(T)A_j^*=A_j\Phi(T)A_i^*$,
equivalently, with $R=A_j^*A_i$,
\[
 R\Phi(T)=\Phi(T)R^*,\qquad R^*\Phi(T)=\Phi(T)R,
\]
where the second equation follows by inversion of the unitary factors. Changing the first sign replaces $R$ by $A_j A_i^*=A_j R^* A_j^*$. Apply the second identity to $A_j^*TA_j$ and conjugate by $A_j$ to obtain the required first identity for this new relative unitary. Diagonal receiver entries already have real coefficients. This proves the row inclusion at the current length for all sign choices, hence also for inverse words.

For Hermitian $T$ the inclusion gives the original row condition by self-adjointness. For each sign pattern of length $n$ the parameter manifold $G^n$ is connected and analytic, with the identity tuple mapping to $I$. Apply the analytic-family portions of Proposition~\ref{prop:controlled} to get the forms required at the next length. This finishes the second induction.

The row inclusion passes to the closure. The generated group is connected since both generating subgroups are connected and contain $I$, and compactness follows after closure. It contains $G$, so both readouts persist. Apply the full Proposition~\ref{prop:controlled} to the closure, now including normalization of the corners. The product law passes by continuity and $\Gamma$ interchanges the two generating groups. Lemma~\ref{lem:pencil} and $\Gamma(I\otimes K+S)=I\otimes K-S$ give the asserted splitting.
\end{proof}
\section{The symmetric pair and the receiver projections}\label{sec:symmetric}
We now show that the auxiliary group in Proposition~\ref{prop:signed} would leave some sender difference invisible. The proof uses both the Lie bracket and the linear span of the projections measured by the receiver. Neither a classification of symmetric pairs nor restrictions on the multiplicities of a receiver representation will be needed.

Let $\mathfrak k,\mathfrak p$ be the $+1,-1$ eigenspaces of the differential of $\Gamma$ on the Lie algebra of $\widehat G$. By~\eqref{eq:vel} the even part is receiver-local, and for $X\in\mathfrak p$ the odd part has the form
\begin{equation}\label{eq:oddcoeff}
 X=\sum_a C_a\otimes T_a(X),\qquad T_a(X)\in B,\qquad
 [T_a(X),T_b(X)]=0 .
\end{equation}
Here $T_a$ is the restriction of $p_a$ in~\eqref{eq:vel}. We identify $K\in\mathfrak k$ with its receiver matrix. Thus $T_a([K,X])=[K,T_a(X)]$. Write $D$ for the identity component of the fixed group. It is compact with Lie algebra $\mathfrak k$. We use a positive invariant inner product, averaged also over the involution, so that the grading is orthogonal.

\subsection{Projection span}
For a maximal abelian subspace $\mathfrak a\subset\mathfrak p$, the matrices $T_a(S)$, for all $a$ and $S\in\mathfrak a$, admit joint native spectral projections $P_i$. In fact for commuting $S,Y\in\mathfrak p$ diagonalize the coefficients of $S$, writing its sender labels as $D_i$. Between distinct labels each real receiver coordinate of $Y$ is a multiple of $D_i-D_j$ by Lemma~\ref{lem:pencil}. The same coordinate of $[S,Y]$ is then that multiple of $(D_i-D_j)^2$. A nonzero skew matrix has nonzero square. Thus $Y$ preserves the blocks of $S$, and the assertion follows by successive diagonalization.

Choose $S\in\mathfrak a$ with centralizer in $\mathfrak p$ equal to $\mathfrak a$. Such an $S$ exists since the commuting skew maps $\ad_A$, $A\in\mathfrak a$, have a joint complex eigenbasis, so a generic member has the common kernel. Every $X\in\mathfrak p$ is $D$-conjugate into $\mathfrak a$. Indeed, maximize its inner product with $S$ on the orbit. At a maximum the bracket with $S$ is perpendicular to $\mathfrak k$ and belongs to $\mathfrak k$. A shortest geodesic from $D$ to a given gate in the bi-invariant metric starts normal to $D$, and translates to an exponential in $\mathfrak p$. Thus every gate lies in $D\exp(\mathfrak a)D$.

Conjugating sender tests by such gates gives receiver coefficients in the span of the translates of the $P_i$. Reverse separation gives
\begin{equation}\label{eq:projspan}
 \Span_{\R}\{uP_i u^*:u\in D,\ i\}=B .
\end{equation}
In particular the $T_a(X)$ for $X\in\mathfrak p$ generate the full complex receiver matrix algebra. Indeed the $P_i$ are polynomials in coefficients, their translates are obtained by equivariance, and $B$ generates this algebra. Throughout, generation means generation as a unital complex star algebra in the defining complex representation.

\subsection{Extending the coefficient maps}
The domain in the following lemma consists initially of odd elements only. For commuting linear maps on a whole Lie algebra compare \cite[Section 3]{LieBZ}.
\begin{lemma}\label{lem:oddext}
Put $\mathfrak k_0=[\mathfrak p,\mathfrak p]$ and
$\mathfrak s=\mathfrak k_0\oplus\mathfrak p$, where brackets of spaces denote spans. Each $f_a(X)=I\otimes T_a(X)$ extends to an adjoint-module map from $\mathfrak s$ to the Hermitian part of $\mathcal N$ under commutators. In particular there are linear maps $R_{ab}$ on $\mathfrak k_0$ such that
\begin{equation}\label{eq:bracketfactor}
 [T_a(X),T_b(Y)]=R_{ab}([X,Y])\qquad (X,Y\in\mathfrak p).
\end{equation}
\end{lemma}
\begin{proof}
Write $Z\cdot M=[Z,M]$ and $f=f_a$. The identity $X\cdot f(X)=0$ polarizes to $X\cdot f(Y)=-Y\cdot f(X)$. For odd $X,Y,Z$ set
\[
 L=Z\cdot X\cdot f(Y),\quad M=X\cdot Y\cdot f(Z),\quad
 N=Y\cdot Z\cdot f(X).
\]
By even equivariance $L+M=f([[Z,X],Y])$, and cyclically. Jacobi implies $L+M+N=0$, hence $L=f([Z,[X,Y]])$. Define $f([X,Y])=X\cdot f(Y)$ linearly. A relation among brackets has proposed image killed by every odd element by the identity for $L$. Yet it is orthogonal to this common kernel, since the odd actions are skew-adjoint in the real trace metric on a faithful matrix realization. This proves well-definedness. The same identity gives odd equivariance on even arguments, and even equivariance follows by Jacobi. Comparing coefficients of $C_a$ in $f_b([X,Y])$ proves~\eqref{eq:bracketfactor}.
\end{proof}

\subsection{Reduction to individual odd modules}
The orthogonal complement of $\mathfrak k_0$ in $\mathfrak k$ centralizes $\mathfrak p$ by invariance. Split $\mathfrak p$ orthogonally into real irreducible $\mathfrak k_0$-modules $P$. Distinct summands commute, since their bracket pairs to zero with every element of $\mathfrak k_0$. Consequently $[P,P]$ acts trivially on the others. By~\eqref{eq:bracketfactor} their receiver coefficient algebras commute as well. Each of these algebras has scalar center since together they generate all receiver matrices. Thus each is a full matrix algebra with possible multiplicity. This follows directly by representing its matrix units, or by the structure theorem for finite-dimensional star algebras. Whenever commuting algebras generate all matrices we may therefore put them on distinct tensor factors, successively taking multiplicity spaces. This argument is made on the complex receiver space, with no assumption that the native real form factors.

A trivial summand is central, and its receiver coefficients commute with all coefficients by~\eqref{eq:bracketfactor}. They are scalar. For a nontrivial $P$, put $\mathfrak l=[P,P]\oplus P$. The even action on $P$ is faithful by invariance of the metric, and $[[P,P],P]=P$ by irreducibility. The center of $\mathfrak l$ splits by the involution and vanishes in both parts. This compact algebra is semisimple. Its simple ideals form just one orbit under the involution, since each orbit contributes an odd submodule and no purely even ideal can act faithfully on $P$. Thus $\mathfrak l$ is simple or consists of two simple ideals interchanged by the involution.

We shall prove that the sender coefficients of each such $P$ commute. A sender coefficient of $P$ means any $(\id\otimes\ell)X$ with $X\in P$ and $\ell$ a real functional on $B$.

\subsection{One-dimensional maximal abelian subspaces}\label{sec:axial}
\begin{lemma}[Alternating product test]\label{lem:axial}
Suppose the nontrivial irreducible summand $P$ has a one-dimensional maximal abelian subspace. Then the restrictions $T_a|_P$ span at most one real dimension.
\end{lemma}
\begin{proof}
Choose its generator $S$ and use in~\eqref{eq:projspan} the sum of this line and maximal abelian subspaces of the other summands. We have
$P=\R S+[\mathfrak k,S]$, since the orthogonal complement of the second term in $P$ consists of elements commuting with $S$. For real linear combinations $T,U$ of the restricted maps put
\[
 \Omega(X,Y)=T(X)U(Y)-U(X)T(Y).
\]
Pointwise commutation and polarization make this alternating and native Hermitian. Write $t_i,u_i$ for the real values of $T(S),U(S)$ on $P_i$. If $X=[K,S]$, then
\[
 P_i T(X)P_j=(t_j-t_i)P_iKP_j,\qquad
 P_i U(X)P_j=(u_j-u_i)P_iKP_j .
\]
Consequently $P_i\Omega(X,Y)P_i=0$ for two tangent directions. For each intermediate $j$ the two scalar products coincide and the same ordered matrix product occurs. The compression also vanishes when one argument is $S$ and the other tangent. This proves it for all $X,Y\in P$. As $P$ is $D$-invariant and $\Omega$ equivariant, the same holds for all translated projections. Equation~\eqref{eq:projspan} gives $\Omega=0$.

Choose $T$ so that $T(S)$ separates the distinct joint labels of all $T_a(S)$, avoiding finitely many hyperplanes. Then the matrices $T(X)$ generate the coefficient algebra of $P$. Indeed every $T_a(S)$ is a polynomial in $T(S)$, and the orbit of $S$ spans $P$. This algebra is non-scalar since an equivariant map from $P$ to scalars vanishes. For a real basis $(X_i)$ of $P$, the matrix $Q=\sum_i T(X_i)^2$ is invertible. Its kernel is the common nullspace, which would give a scalar subrepresentation of a non-scalar full matrix algebra.
From $\Omega=0$ we get
\[
 U(Y)=L T(Y),\qquad L=Q^{-1}\sum_i T(X_i)U(X_i).
\]
Substitution gives $[T(X),L]T(Y)=0$ for all $X,Y$, hence $[T(X),L]Q=0$. Thus $L$ is central in the coefficient algebra and scalar. Hermiticity makes the scalar real.
\end{proof}
This includes every full orthogonal action on $P$, including the circle, with no branching assumption on its receiver representation. If $\bigwedge^2 P\to[P,P]$ is injective, the even action is the full orthogonal Lie algebra by dimension and faithfulness, so the lemma applies. More generally it applies whenever $P$ has no independent commuting elements.

\section{Commuting odd directions and the end of the classification}\label{sec:currents}
Assume now that $P$ contains independent commuting elements $X,Y$. We use a polynomial Lie algebra to replace the many sender coordinates in~\eqref{eq:oddcoeff} by a single generic one. Everything is finite-dimensional except for the auxiliary polynomial algebra itself. The argument has two steps. First, the commuting pair forces each pencil member to split into finitely many evaluation representations. The splitting could a priori vary with the member. We then use finiteness of the weight lists in the given dimension to recover every member from a single splitting. This second step is essential for comparing two different sender coordinates.

\subsection{A current representation from one commuting pair}
The point of the extension below is to deduce the current relations from a single commuting pair in an odd summand. For a related real evaluation decomposition in the $\mathfrak{so}(n)$ case see \cite[Lemma~T22 and p.~2147]{Li137}. The proof in Appendix~\ref{sec:alternative} avoids this extension.
Use one ordinary complex product representation $\rho$ of $\mathfrak l$ on a space of dimension $N$. We keep the identities in $\mathcal N$ when comparing native coefficients. For a real vector $b$ indexed by the skew basis define
\[
 T_b^{\prime}=\sum_a b_a T_a,\qquad
 F_b=\mathrm i\sum_a b_a\rho(f_a).
\]
Here $\rho(f_a)$ denotes the represented matrix-valued map of Lemma~\ref{lem:oddext}. Multiplication by the external complex scalar $\mathrm i$ gives skew-Hermitian values. The map $F=F_b$ is equivariant for $\rho$, with
$F(Z)=\mathrm i I\otimes T_b^{\prime}(Z)$ on $P$. In particular $[F(X),F(Y)]=0$ by~\eqref{eq:bracketfactor}.

\begin{lemma}\label{lem:currentrep}
There is a Lie algebra homomorphism $\mathfrak l[t]\to\mathfrak u(N)$ sending $Z$ to $\rho(Z)$ and $Zt$ to $F(Z)$. Here $[Zt^r,Wt^s]=[Z,W]t^{r+s}$.
\end{lemma}
\begin{proof}
First let $\mathfrak l$ be compact simple. The commuting pair lies in a common Cartan subalgebra $\mathfrak h$, of dimension at least two. The kernel of the alternating map
\[
 \bigwedge\nolimits^2\mathfrak h\longrightarrow\mathfrak u(N),
 \qquad Z\wedge W\longmapsto [F(Z),F(W)]
\]
is Weyl invariant by equivariance under inner automorphisms. It contains $X\wedge Y\ne0$. In detail, if a Weyl element $w$ is represented on $\mathfrak h$ by a product of inner automorphisms $\prod_j e^{\ad V_j}$, equivariance gives
\[
 [F(wZ),F(wW)]=U[F(Z),F(W)]U^{-1},
 \qquad U=\prod_j e^{\rho(V_j)} .
\]
Only preservation of the kernel is needed, so no choice of compatible lifts for the whole Weyl group is involved.

For clarity, the exterior square of this reflection representation is irreducible \cite{LieHu}. Indeed the orthogonal projection onto any invariant subspace commutes with each simple reflection. The minus-one space on the exterior square of the reflection with normal $\alpha_i$ is $\alpha_i\wedge\mathfrak h$, identifying roots with vectors via an invariant metric. Intersecting two such spaces shows that every $\alpha_i\wedge\alpha_j$ is an eigenvector of the projection. Reflecting in a third simple root adjacent to $i$ shows that the eigenvalue is unchanged upon moving $i$ to that vertex, by comparing the coefficient with $j$ fixed. Unordered pairs are connected by such moves on a connected diagram. Indeed on a spanning tree, pairs avoiding a leaf are connected by induction, and a pair at a leaf can move off it after vacating its neighbor if necessary. The two-vertex case is immediate. The projection is therefore scalar.

Thus $F$ has commuting images on the whole Cartan. Apply the minimal presentation of Gautam, Wendlandt and Xu \cite[Section 2.4]{LieGWX} to the complexification. For a complex simple algebra of rank greater than one the defining data for the polynomial current algebra are a homomorphism in degree zero, a linear adjoint intertwiner in degree one, and pairwise commutation of the degree-one images of the Cartan generators. We have verified all three, the last on the complexification of $\mathfrak h$. Restricting to the real polynomial algebra gives skew-Hermitian values because degrees zero and one generate it over $\R$ by perfectness.

For an exchanged pair identify $\mathfrak l=\mathfrak d\oplus\mathfrak d$ with odd space $(x,-x)$. Then $X,Y$ come from commuting independent $x,y$ in the compact simple $\mathfrak d$. Write $F_+,F_-$ for the two restrictions. Average $[F(X),F(Y)]=0$ over the second compact adjoint group acting on the arguments. The relation holds throughout the orbit by equivariance. The second adjoint module has no invariant vector or alternating two-form, the latter by absolute irreducibility and the invariant metric. Thus only $[F_+(x),F_+(y)]=0$ remains. Reversing the roles gives the other relation. Subtraction now shows that the equivariant map
$x'\otimes y'\mapsto[F_+(x'),F_-(y')]$
kills $x\otimes y-y\otimes x$. Its domain is irreducible under the product since the complexified adjoint representations are irreducible. The two images commute. Apply the simple case to each copy. The resulting representations commute also in mixed degrees by equivariance and generation.
\end{proof}

\subsection{Real evaluations and simultaneous localization}
On each simple ideal $\mathfrak d$ the homomorphism has the form
\begin{equation}\label{eq:evaluation}
 Zt^r\longmapsto\sum_j\lambda_j^r\rho_j(Z),\qquad \lambda_j\in\R ,
\end{equation}
where the $\rho_j$ are nonzero commuting representations of $\mathfrak d$, with distinct evaluation points on that ideal and $0^0=1$. To see this compact form of the evaluation theorem (compare \cite[Theorem 5.5 and Corollary 5.8]{LieNSS}), the kernel is $\mathfrak d\otimes J$ by absolute irreducibility for the constant algebra, applied first in each finite degree bound. Bracketing makes $J$ an ideal of finite codimension in $\R[t]$. The image is compact and perfect, hence semisimple. To see why repeated polynomial factors are excluded, put $A'=\R[t]/J$. For a nonzero nilpotent $a\in A'$ the ideal $\mathfrak d\otimes aA'$ in the image would be nonzero and nilpotent, since a bracket of length $r$ takes values in $\mathfrak d\otimes a^r A'$. This contradicts semisimplicity. Real polynomial factorization therefore leaves only copies of $\R$ and $\C$. A complex factor would give $\mathfrak d_{\C}$ as a real Lie algebra, which has indefinite Killing form and cannot occur. This proves~\eqref{eq:evaluation}, including the possibility of an empty sum.

Regard each $\rho_j$ as zero on the other ideal in the exchanged case. For each distinct nonzero magnitude $u$ across all the points define on $P$
\[
 L_u(Z)=\sum_{|\lambda_j|=u}\operatorname{sgn}(\lambda_j)\rho_j(Z).
\]
The different simple images are orthogonal in the real trace metric by perfectness and commutation. Every nonzero $Z\in P$ has nonzero projection on every simple ideal of $\mathfrak l$. Thus each $L_u$ is injective, with traceless values. Moreover
\begin{equation}\label{eq:localize}
 L_u(Z)=\mathrm i I\otimes D_u(Z),\qquad D_u(Z)\in B .
\end{equation}
Indeed $P=[[P,P],P]$ implies that every element in $P$ is a sum of nested brackets of $2r+1$ elements of $P$ for any fixed $r\ge0$. The images of $Zt^{2r+1}$ are therefore odd brackets of $F_b(P)$, hence $\mathrm i$ times native receiver-local Hermitian matrices. After division by $\mathrm i$ the scalar from each such bracket is a real sign. In fact, the receiver commutator of two native Hermitian matrices is native skew and a further bracket with a native Hermitian matrix is Hermitian again. The scalar $\mathrm i^{2r+1}$ contributes only $(-1)^r$ after division. If there are $s$ distinct positive magnitudes $u$, the first $s$ odd powers give the matrix $(u^{2r+1})_{0\le r<s,\,u}$. Factoring $u$ from each column leaves the Vandermonde matrix on the distinct numbers $u^2$. This explains the grouping by magnitude and the retained sign in $L_u$. These same images equal $\sum_u u^{2r+1}L_u(Z)$, so real Vandermonde inversion gives~\eqref{eq:localize}.

\begin{lemma}[Simultaneous coefficients]\label{lem:static}
One can choose $b$ such that for every real $c$ there are real numbers $v_u(c)$, linear in $c$, satisfying
\[
 F_c(Z)=\sum_u v_u(c)L_u(Z)\quad(Z\in P),\qquad v_u(b)=u ,
\]
with all $L_u$ taken from the single decomposition at $b$.
\end{lemma}
\begin{proof}
Fix a real basis $Z_1,\ldots,Z_h$ of $P$. For each $i$ separately choose a joint eigenbasis of the commuting Hermitian family $F_c(Z_i)/\mathrm i$ as $c$ varies, using~\eqref{eq:oddcoeff}. Stack the diagonal lists into a single linear map $d(c)\in\R^{hN}$.

At any parameter, jointly diagonalize the operators $L_u(Z_i)/\mathrm i$ for each $i$. Stack their lists as columns of a matrix $W$, one column per $u$ in a common order across all $i$, allowing row permutations within each list. Its columns are orthogonal and nonzero by the trace and injectivity observations above. Only finitely many such matrices can occur. There are at most $N^2$ mutually orthogonal simple images. For each fixed component of $Z_i$, conjugate into a fixed Cartan and write it in compact simple coroots (normalized to eigenvalues $\pm\mathrm i$ in the defining two-dimensional rank-one representation). In dimension $N$ the latter, divided by $\mathrm i$, have integral eigenvalues of absolute value at most $N-1$ by restriction to the corresponding $\mathfrak{su}(2)$ subalgebras. Their joint lists have finitely many possibilities, as do the signed sums. The coefficients in the coroot expansion of each chosen Cartan element are fixed real numbers. They are paired with one of finitely many integral weight lists. Only the signs and the grouping of the summands enter $W$ once those lists are chosen. The real evaluation parameters themselves need not belong to a finite set.

Choose $b$ avoiding all proper subspaces $d^{-1}(\operatorname{im} W)$ in this finite collection, and avoiding accidental equalities of entries of each diagonal list of $d$. Thus every $F_c(Z_i)$ is scalar on each full eigenspace of $F_b(Z_i)$. At the chosen parameter order the joint eigenvectors for the $L_u(Z_i)$ by the prescribed $F_b(Z_i)$ list. Then $d(b)=W(u)_u$, so $d(c)\in\operatorname{im}W$ for every $c$ by the choice of $b$. For this fixed $W$ of full column rank the unique solution
\[
 v(c)=(W^{\mathsf T}W)^{-1}W^{\mathsf T}d(c)
\]
is linear. To pass from the lists to matrices, fix $i$. Two equal entries at $b$ in the prescribed list must agree as linear functionals of the parameter, by the avoidance condition. Thus a change of orthonormal basis inside a repeated eigenspace of $F_b(Z_i)$ preserves \emph{every} $F_c(Z_i)$. In the ordered basis diagonalizing the $L_u(Z_i)$, the list identity is therefore a matrix identity for all $c$. Extend by linearity. An empty matrix would force all $T_a|_P$ to vanish, impossible by~\eqref{eq:oddcoeff}.
\end{proof}

\subsection{Compatibility and conclusion}
Write $e_a$ for the coordinate vectors. Reading Lemma~\ref{lem:static} in receiver coordinates and using~\eqref{eq:oddcoeff} gives an identity in the native real tensor algebra
\begin{equation}\label{eq:localizedsum}
 Z=\sum_u A_u\otimes D_u(Z),\qquad
 A_u=\sum_a v_u(e_a)C_a \quad (Z\in P).
\end{equation}
Indeed equality of the receiver matrices alone is faithful even when the single represented product is not. Each $A_u$ is nonzero since $v_u(b)=u$.

The coefficient algebras generated by the different $D_u(P)$ commute, and they commute with all other odd summands' receiver coefficients by the odd bracket construction and~\eqref{eq:bracketfactor}. Together with those other coefficients they generate the full complex receiver algebra by~\eqref{eq:localizedsum} and~\eqref{eq:projspan}. Thus they act on separate tensor factors as above. Each $D_u(Z)$ is traceless on its factor.

For $Z,W\in P$ the bracket $[Z,W]$ is receiver-local. In an ordinary complex representation take its traceless sender part, and its component traceless on exactly two distinct receiver factors $u,w$ and scalar elsewhere. Using~\eqref{eq:localizedsum} gives
\[
 [A_u,A_w]\otimes
 \big(D_u(Z)\otimes D_w(W)-D_u(W)\otimes D_w(Z)\big)=0 .
\]
For independent $Z,W$ the real independent Hermitian matrices $D_u(Z),D_u(W)$ are also complex independent. Contracting in factor $u$ with a functional taking values $1,0$ on them gives $D_w(W)\ne0$ by injectivity. Hence the second tensor is nonzero. Thus $[A_u,A_w]=0$. We have proved commutation of the sender coefficients on $P$.

\begin{proof}[Conclusion of Theorem~\ref{thm:matrix}]
For each nontrivial summand we now have commuting sender coefficients, either by Lemma~\ref{lem:axial} or by the preceding argument. For distinct summands their velocities commute and their receiver coefficients act on different tensor factors. Expanding the velocities in independent Hermitian receiver matrices on the respective factors shows that the sender coefficients commute across summands too. In this step real independence of Hermitian matrices implies complex independence, and a shared identity factor causes no ambiguity in the tensor product. The same reasoning applies to the central directions with scalar receiver coefficients.

Each such native skew sender coefficient $C$ therefore generates a sender rotation commuting with $\widehat G$ by connectedness. In every represented block all receiver readings are unchanged by conjugating the sender input by $\exp(tC)$. Differentiating and using forward separation gives $[C,x]=0$ for every $x\in A$, since this is a trace-zero native Hermitian difference. The sender observables generate the complex envelope, so each $C$ is scalar there. All gates would consequently fix every sender test, contrary to reverse separation. This excludes the assumed noncomplex field or incompatible orientations and completes the classification.
\end{proof}
\section{The table cone and the original insertion}\label{sec:insert}

\subsection{Aligning the blocks}

Apply Theorem~\ref{thm:matrix} to Proposition~\ref{prop:blocks}. Fix the relative orientation once by a possible transpose at the receiver. Both local systems now have complex matrix coordinates of orders $d,m$. Write $D=dm$. After unitary changes and possible full transposes in individual blocks, every product test is the ordinary tensor product. Each full transpose carries conjugation by $u$ to conjugation by $\overline u$. It preserves the positive cone. Thus the convex hull assertion gives
\[
              \mathcal T=\pi V_+=\Herm_D(\C)_+ .
\]
The equal-copy argument following \eqref{eq:common} gives a common conjugation $\U_g$ on these full tables, using the inverse word for the action on states when the orbit is written on tests. Since the minimum range was arbitrary, Lemma~\ref{lem:transfer} gives
\begin{equation}\label{eq:aligned}
              \pi g|_U=\U_g\pi|_U,\qquad \pi g\iota=\U_g .
\end{equation}
The second formula removes any dependence on the chosen range or expression. The first and its compressed form show $\U_{gh}=\U_g\U_h$ by concatenating compressed expressions. Continuity of the second formula extends this action to $G$. Each pulse is a one-parameter subgroup of unitary conjugations, hence has generator $-i[H_X,\,\cdot\,]$ for a Hermitian matrix unique up to addition of a scalar. This concerns the prescribed motions. The argument has made no claim that $g$ preserves $U$.

\subsection{Why every positive table has its specified lift}

For positive insertion and projected instruments under other contact assumptions see \cite[Theorems~69.65 and~97.1]{Li137}. Here we must identify the particular insertion already provided for possibly unequal sites.
A positive quotient alone need not make a particular linear right inverse positive. We use the extra structure of the joint generators. The compact-kernel method is closely related to Li's lifting arguments \cite{Li05347,Li05341,Li13258}. We include a proof for unequal orders using elementary shears.

\begin{theorem}[Positive insertion]\label{thm:insertion}
For every complex $D$-by-$D$ matrix $g$ the congruence $C_g(z)=gzg^*$ has a lift $S_g\in Q_U$ with
\[
                    \pi S_g=C_g\pi,\qquad S_g\iota=\iota C_g.
\]
If $g$ is invertible the simultaneous lift is unique. The map $\iota$ carries the entire positive matrix cone into $V_+$, and $\iota\pi$ is a positive mass-preserving projection.
\end{theorem}
\begin{proof}
First we obtain lifts intertwining only the table. In each native summand of Theorem~\ref{thm:quotient}, the map $J$ on table observables given by linear extension from $j_A(x)j_B(y)$ is a unital Jordan homomorphism on all $\Herm_D(\C)$. Indeed in each complex irreducible block it is a unitary conjugation of the ordinary or fully transposed matrix, possibly repeated, and the complex realization is faithful. Hence $J(H)$ has zero real trace whenever $H$ is traceless. For any such Hermitian $H$, take Jordan multiplication by $J(H)$ simultaneously in the native summands. This is an available Lie algebra element on the quotient by the independent traceless congruence actions. On the common table rows it induces multiplication by $H$ since $J$ preserves the product. Multiplication is symmetric for the trace pairing, so the dual action on states projects to the same multiplication. Lifting in $\mathfrak h$ and exponentiating gives congruence by $e^{tH/2}$ on tables. Traceless Hermitians and their commutators generate $\mathfrak{sl}_D(\C)$ as a real Lie algebra by the matrix units. Thus all special linear congruences lift with inverse in $Q_U$.

Consider the relatively closed Lie group of pairs $(g,S)$ with $g\in\mathrm{SL}_D(\C)$, $S,S^{-1}\in Q_U$ and $\pi S=C_g\pi$ on $U$. Its first projection is onto, hence onto on Lie algebras by constant rank and a countable chart cover. The kernel is compact by preservation of mass. The solvable radical maps to zero, so a Levi factor maps onto the real simple target and splitting off the kernel ideal gives a Lie section. Any such section centralizes the kernel algebra. Indeed conjugation preserves the form $-\operatorname{Tr}(XY)$ there, positive definite by compactness. A nonzero homomorphism from the noncompact simple algebra to a compact one would be injective and give a positive definite invariant metric, impossible since a split diagonal has nonzero real adjoint eigenvalues. Consequently the difference of two sections is itself a homomorphism to the compact kernel and vanishes. The same uniqueness holds on restriction to either noncompact simple local algebra.

The group $\mathrm{SL}_D(\C)$ is simply connected, by polar decomposition and simple connectivity of $\mathrm{SU}(D)$. The section integrates to a homomorphism $g\mapsto (g,S(g))$. By uniqueness on the local Lie algebras and connectedness, its local restrictions agree with the simultaneous lifts of Lemma~\ref{lem:minimum}. In particular these local restrictions preserve the inserted subspace with the prescribed action.

Let $e$ be the first product basis column, and $z=\iota(ee^*)\ge0$. If $ge=e$ then $S(g)z=z$. Indeed the vector stabilizer consists of upper block matrices with first column $e$, arbitrary remaining first row and lower block in $\mathrm{SL}_{D-1}(\C)$. It is generated by shears $I+tN$ for real $t$, $N=c E_{ij}$, $i\ne j$, $j\ne1$, $c\in\C$. In the differential the image of $N$ is similar to all its positive multiples by conjugation with a split diagonal, hence nilpotent. The lifted shear orbit of $z$ is a polynomial of constant mass one inside the positive cone, so bounded and constant.

For a nonzero column $w$ define $F(w)=S(g)z$ for any $ge=w$, and set $F(0)=0$. The stabilizer calculation proves independence of the choice. A determinant-one local diagonal can scale $e$ by any nonzero $c\in\C$, so $F(cw)=|c|^2F(w)$. For complex-independent $w,v$ choose $g$ with first two columns $w,v$, adjusting the determinant in a remaining column. Then
\[
              F(w+tv)=S(g) S(I+t E_{21})z .
\]
This is a polynomial on the real line with positive values and mass $\|w+tv\|^2$. A compact base bounds its degree by two. Dependent vectors give the same conclusion by homogeneity. Interpolating successively at $0,1,2$ in each real coordinate yields a polynomial in all coordinates, and real scaling leaves only homogeneous degree two. Phase invariance makes each component Hermitian quadratic, since its symmetric real polar form $B$ satisfies $B(iw,iv)=B(w,v)$. Thus $F(w)=J'(ww^*)$ for a real linear map $J'$ on $\Herm_D(\C)$.

Local covariance gives $F(w)=\iota(ww^*)$ on product vectors, since local special linear groups are transitive on nonzero columns. Their projectors span the table space, so $J'=\iota$. This proves positivity on all rank-one projectors and hence on their cone. The identity $F(gw)=S(g)F(w)$ proves the second intertwining equation. Positive scaling covers arbitrary invertibles, and composition with an inverse lift gives uniqueness by Lemma~\ref{lem:minimum}. Approximate a singular matrix by invertibles and use the prescribed mass on a positive basis to take a convergent subsequence of lifts in $Q_U$. The projection assertion follows from $\pi\iota=I$ and preservation of mass.
\end{proof}

This completes the static and reversible assertions of Theorem~\ref{thm:main}. In particular the projection is an ordered-space construction. No deterministic physical procedure for replacing an arbitrary pair by its inserted table has been inferred.

\subsection{Connected registers and compression of instruments}\label{sec:registers}
The following consequence uses explicit placement assumptions. It separates the probability law for a single use of an event from its behavior in a sequence.

\begin{corollary}\label{cor:register}
Suppose finite registers have associative independent preparations and product tests, positive conditioning, and the two identities~\eqref{eq:lifts} across a cut for events on either subregister, using the respective input and output maps when types change. Copies carry the same structures under wire relabeling. On a connected graph of at least two sites satisfying the experiment on each edge, there are consistent local coordinates in which the all-site table cone is the full complex positive cone and the all-site linear insertion is positive on it. For registers of arbitrary numbers of the two given types with all opposite-type pairs available, every event between registers, compressed by insertion at its input and product readout at its output, is completely positive. A physical instrument gives a quantum instrument under this compression.
\end{corollary}
\begin{proof}
Choose coordinates along a spanning tree. Two trace coordinates on one site differ by unitary conjugation or conjugation after transpose. Indeed the automorphism preserves the normalized extreme points, the rank-one projections, and their orthogonality (equivalently perfect binary distinguishability), hence preserves the unit and squares by spectral expansion. Use the Jordan automorphisms of the complex matrices \cite{BGW}. On each new tree edge a full transpose of both ends allows the prescribed old orientation.

By Theorem~\ref{thm:insertion} an arbitrary edge unitary conjugation has a simultaneous lift extended back to the physical edge by $P$ in the rescaled event cone. Approximate it by rescaled events and place these beside the other sites. Their masses on a positive basis are bounded by their actions on edge marginals, giving a subsequential positive limit. The cut identities give the prescribed action on the full insertion and full table, by first grouping the edge and remaining sites and then applying the edge identities. This works also for products and limits of the conjugations by the same mass bound.

These conjugations generate all register unitary conjugations in closure. Induct on a growing subtree. For its Hilbert dimension $p$ and new site dimension $q$ the Lie algebra already contains both local special unitary algebras. The connecting edge supplies a nonzero mixed tensor in $i\Herm_p^0\otimes\Herm_q^0$, where the superscript means traceless. This real module is irreducible since its complexification is the external product of two simple adjoint modules. Thus all mixed directions occur, giving $\mathfrak{su}(pq)$ by dimension.

Rotate a product rank-one preparation and a product rank-one effect. Transitivity on unit vectors gives positive insertion of every rank-one projector and nonnegative pairing of every physical table with all such projectors. These are the two desired cone inclusions. An extra edge of the opposite orientation is impossible since the partial transpose of a two-level maximally entangled projector has an eigenvalue $-1/2$, by the swap formula, whereas its inserted state with independent other sites must have a positive table.

For the two types fix the same coordinates on all copies and pad any disconnected register with a site of the other type. Obtain both inclusions by adjoining and discarding this pad. Take a reference register of Hilbert dimension at least the input dimension. The cut identities on the product of its insertion with the input insertion give the compressed event tensored with identity on the reference table, even on entangled tables by linearity. Positivity on this register yields complete positivity by applying it to a maximally entangled projector on the input and an isomorphic subspace of the reference \cite{Choi}. Trace normalization follows from mass.
\end{proof}

The projection of a product of events need not be the product of their projections. This difference persists even for instruments with one deterministic branch. Compare the projected instrument theorem of Li \cite[Theorem 1]{Li13249}, which also gives implementation results under its calibration and continuity assumptions.
\section{Interventions and positive sections}\label{sec:intervention}

In the remainder of the paper it suffices to start with the conclusions of Theorem~\ref{thm:main} on inserted inputs, sender protection, the readouts and the lift rules. Write $D=dm$, $T=\Herm_D(\C)$, $Q=I_V-\iota\pi$ and
\[
 \Obs=\Span_\R\{\U_h^*(x\otimes I):x\in\Herm_d(\C),\ h\text{ a contact word}\}.
\]
This is the sender observability space in the sense of linear systems \cite{DA}. It is invariant under every $\U_h^*$ in both directions, and contains identity. Its receiver coefficients span $\Herm_m(\C)$ by reverse readout. The space itself need not be all of $T$.

\begin{theorem}[Positive sections]\label{thm:section}
For every positive linear $s:T\to V$ with $\pi s=I$, and every selected word $g$, one has $\pi g s=\U_g$. Moreover the linear span of the images of all such sections carries the predicted dynamics under contacts and all local events whose table actions are order isomorphisms.
\end{theorem}
\begin{proof}
Put $\Phi=\pi g s\U_g^{-1}$. It is positive, and for every $h$,
\[
 a_0\U_h\Phi=ahg s\U_g^{-1}=a_0\U_h .
\]
Taking $h=1$ fixes the whole sender marginal. For fixed $y\ge0$ and receiver effect $e$, contracting $\Phi(x\otimes y)$ against $e$ gives a positive map in $x$ dominated by $\tr(y)\id$. It is scalar by the extreme-ray argument in Lemma~\ref{lem:return}. Thus $\Phi=\id\otimes\Lambda$ with $\Lambda$ positive and trace preserving (take the opposite marginal at any fixed sender state and use spanning). This is the positive-assignment argument of \cite{Pech}. The displayed identities and reverse readout force $\Lambda y-y=0$ for every $y$.

Now $g s\U_g^{-1}$ is another positive section. For a local lift with invertible positive table action $D_F$ and positive inverse, $\widetilde F sD_F^{-1}$ is also a section. This proves invariance and descent on the stated span.
\end{proof}

A sum or operator limit of lifts preserving this span still preserves it. Convergence of isolated actions alone gives no such implication. There is a further one-event asymmetry. If $F$ acts on $B$ and $s$ is a section as above, put $M=\U_g^{-1}\pi g\widetilde F s$. Then $a_0\U_hM=a_0\U_hD_F$ by applying protection to $hg^{-1}$ and $h$. Using $h=1$, the proof above gives $M=\id\otimes\Lambda$ with mass factor $\tr F(y)$ in place of $\tr y$. Reverse readout now gives $\Lambda=F$. A single receiver intervention is safe between two contact words. The argument cannot simply be iterated since the resulting map need not be a section.

\paragraph{A fixed physical realization.}
The following is the reachable-space criterion in \cite[\S69.26, Eq.~(69.64) and the following paragraph]{Li137}. We state it for possibly unequal sites and use the dimension of the reachable subspace in the length bound.
\begin{proposition}[Criterion in one realization]\label{prop:reach}
For an enlarged word $w$ of contacts and placed local events write $\bar w$ for the corresponding product of $\U_g,D_F$. Call $\pi w\iota=\bar w$ for all words \emph{intervention closure}. Define
\[
 R=\Span\{w\iota x:x\in T\},\qquad N=\bigcap_w\ker(\pi w).
\]
Closure holds exactly when $R\cap H\subset N$. For $r=\dim R$, if it fails there is a witness with at most $r-D^2+1$ letters.
\end{proposition}
\begin{proof}
The empty word gives $QR=R\cap H$. Closure at every cut implies $\pi vQw\iota=0$ for any two words $v,w$. Conversely even $\pi EQ|_R=0$ for each single letter $E$ suffices, since $\pi E\iota=\bar E$ gives induction on length. Start at $\iota T$ and add all one-letter images until the span stabilizes. Words through length $r-D^2$ suffice by dimension, proving the bound. By multilinearity one may use spanning sets of letters for the test. For a one-parameter group the span of its matrices equals the span of powers of its generator by differentiation, exponential series and finite dimensionality.
\end{proof}

To compare formulations, $R\cap H\subseteq N$ is equivalent to invariance of $R\cap H$ under every letter. In one direction use $N\subseteq H$ and invariance of $R$ and $N$. In the other direction apply any word and then $\pi$. The distinction from descent on the full state space \cite[Lemma 2]{Shadows} is essential. With $H\subset N$ arbitrary initial states work. The weaker inclusion concerns histories beginning with independent preparations and their linear span.

\subsection{A finite register construction}\label{sec:register}

We give a common construction for the counterexamples. It extends the matching construction of Li \cite[Proposition 13]{Li05347}. Its purpose here is to allow a contact starting at an independent input to leave a physical record, while the inverse contact can erase that record on the isolated pair.

Use two distinct site types even when their orders agree. On each finite register use all partial matchings of sender to receiver wires. Bare wires are ordinary complex systems. A matched edge has one of finitely many kinds, quantum input factors and a label $\lambda$ in a compact space. Choose a finite vector $v(\lambda)$ of continuous real functions including the constant one, and a quantum channel (a completely positive trace-preserving map) from those input factors to the two visible endpoints, called its decoder. The decoder depends linearly on the coordinates of $v(\lambda)$. One kind is ordinary, with both endpoint factors, identity decoding and a distinguished zero label.

Form the direct sum over matchings and kinds, using on each summand the real span of the generators
\[
 \bigotimes_e v_e(\lambda_e)\ \otimes\ x ,
\]
where $x$ is an arbitrary positive matrix on \emph{all} quantum factors, including bare wires. Take their conic hull. Identify an ordinary zero edge with its deletion, retaining both quantum legs, even in entangled matrices. These are linear relations on the generators. Indeed split each ordinary label space into its zero-label line and the kernel of its constant coordinate. Expand the tensor, delete each zero-label line, and collect identical remaining summands. This is a retraction onto a direct sum using the kernels for the remaining ordinary edges. Its kernel is exactly the deletion relations since expansion differs from the original by these relations. Independent preparation is multiplication on disjoint registers, injective on their tensor space in this decomposition and associative. Passive wire permutations transport incidences by relabeling. An active quantum swap device is an ordinary operation and follows the decoding rule below.

Mass is trace times the constant coordinates. In the quotient the normalized base is a convex hull of a finite union of compact images of products of label spaces and density matrices, hence compact. Mass one on generators gives pointedness, closedness and strict mass on nonzero positives. Decoding all edges gives the ordinary table. On the pair it is onto the positive matrix cone since all bare quantum matrices are present. The independent linear insertion is the bare inclusion.

\paragraph{Rules on a subregister.}
Idle wires preserve their edges. An ordinary active primitive decodes all edges crossing its boundary, retaining the outside ends as bare wires. Contacts retain internal edges and take two bare inputs as an ordinary zero edge. Other ordinary quantum instruments decode the inside before acting and return bare outputs. Allow arbitrary preparations, discard and destructive dual interval tests. For the last, after crossing edges have been decoded, at each fixed internal matching and labels the functional is an ordinary quantum effect by the definition of the cone. Contracting it leaves a positive matrix on the exterior, also in the presence of entanglement. Such effects separate physical states since small perturbations of half the mass by any fixed row remain effects. Product tests indeed evaluate the decoded table.

One designated type may also have a special local device. At its incident edge it performs the update specified below, possibly keeping the edge. On a bare input it implements its isolated operation with bare output. The update agrees at ordinary zero with this bare rule in the quotient. On every generator decoding after the update equals the prescribed local quantum operation on the decoded table, including external quantum factors. An internal random choice used to make the update is never a separately reported outcome. Its probabilities must be used only in the specified sum. All updates below are linear in the retained coordinates and completely positive at fixed labels, including their unnormalized branches. Thus they define positive maps on every register. No operation reads an arbitrary label function while retaining the label.

\paragraph{Consistency.}
Each rule respects deletion at ordinary zero. Disjoint ordinary primitives touching opposite ends of a crossing decode it once, then commute on the quantum factors. If the special device acts first, the first opposite active operation decodes its output edge and obtains exactly the same result as decoding first and applying the bare device. Two special operations cannot share an edge, since they have the same type. Thus disjoint operations interchange, also under extension and finite conditioning. Preparations and classical branches introduce no new crossing to an idle spectator.

In a circuit local to one endpoint the original crossing can pass untouched, be repeatedly updated by the special device, or be decoded on its first other active use. After decoding, no crossing to the idle endpoint can be recreated. The special rule, followed through decoding, has precisely its isolated action at each update. All subsequent ordinary private operations therefore give the same table as the isolated circuit tensored with identity, including on each postselected branch. More explicitly, after removing a crossing one can expand its decoded matrix in products of the exterior wire and the interior factors, and use linearity of the internal circuit on each term. If there is initially no crossing the whole circuit is independent of the spectator, giving the other identity in~\eqref{eq:lifts}. This proves the lift rules for circuits, including arbitrary private preparations and destructive tests. Identity as an isolated contact at time zero may have an active placement erasing crossings. This distinction will matter in Section~\ref{sec:continuity}.

\subsection{A three-letter experiment}\label{sec:clock}

Can a record created from independent inputs change the receiver's later reading while remaining invisible to the sender after \emph{every} sequence of contacts? The moving record in \cite[Proposition~69.151]{Li137} provides a useful comparison. A record that switches the speed of a visible interaction can also change the sender's marginal. Our construction confines the effect of the record to directions that remain invisible there, including on states reached after the reset.

Use two qubits, the usual Pauli matrices $X,Y,Z$ and the contact
\[
 U_t=\exp[-it(X\otimes X+Y\otimes Y)],\qquad
 \U_t=\Ad_{U_t},\qquad D_t=\Ad_{\exp(-itZ)} .
\]
It is identity on $00,11$ and $\cos(2t)I-i\sin(2t)X$ on $01,10$. On the ordinary edge use a circle label $r$ with coordinates $1,\cos r,\sin r$. The contact sends $(r,x)$ to $(r+t,\U_t x)$. A second edge, called a stage, carries just a receiver qubit $y$ and a circle label. Its decoder is
\[
 L_r(y)=\U_r(I/2\otimes D_r y).
\]
The contact advances $r$ by $t$ and retains $y$. Fourier coordinates through frequency six suffice, by the matrix entries of $U_r$ and $D_r$. Both shifts are linear, continuous and reversible on the isolated pair. The table law on inserted inputs holds for every word.

Direct multiplication gives
\[
 \tr_B\U_s(I/2\otimes y)=
 \tfrac12\big(\tr(y)I+\sin^2(2s)\tr(Zy)Z\big).
\]
Thus $\tr_B L_{r+t}(y)=\tr_B\U_t L_r(y)$ as the two traces on the right are unchanged by $D_r$. This proves protection on all generators, hence all of $V$. On products the receiver derivative for traceless sender $w$ is
$-i[\tr(Xw)X+\tr(Yw)Y,y]$. The remaining $Z$ direction is detected by the displayed formula using exchange symmetry. Interchanging the roles gives reverse readout. Differentiating a conserved score makes it commute with both $X,Y$, hence scalar. Yet $I\otimes X$ is orthogonal to $\Obs$ by the same formula.

The special sender device on an ordinary edge sets $y=\tr_A x$. With probability $p(r)=(1-\cos r)/2$ it outputs stage $(0,y)$, otherwise bare $I/2\otimes y$. On a stage it decodes and resets to bare. The split consumes the label. It respects deletion and decodes to the local replacement since $p(0)=0$ and $L_0(y)=I/2\otimes y$.

Start at $I/2\otimes(I+X)/2$ and compare no pulse with a pulse of duration $\pi$. Both tables agree since $U_\pi=I$. The same local device leaves both tables unchanged, one bare and the other at stage zero. After a further pulse of duration $\pi/2$ we have $U_{\pi/2}=Z\otimes Z$, with an additional $Z$ conjugation on the stage input. The two receiver probabilities for $X=+1$ are respectively zero and one. No two letters can fail, since an initial local event preserves insertion, a final local event descends and adjacent contacts compose. Literal discard and fresh preparation, a different implementation of the same local channel, erase the record.

\section{Which exchange families force intervention closure?}\label{sec:uniform}
Proposition~\ref{prop:reach} requires the physical spaces and the actually placed events. We now discard that information and retain only the family of table motions. The question becomes whether those motions force closure for all choices of the missing data. For a witness within a specified quotient under further hypotheses see \cite[Theorem~116.4]{Li137}.

\begin{theorem}[Uniform criterion]\label{thm:uniform}
Fix complex sites of orders $d,m\ge2$ and a finite family of continuous one-parameter unitary table motions with reciprocal readout and only scalar conserved local scores. In the class of realizations satisfying Section~\ref{sec:setup} with those table actions on inserted inputs for every word, intervention closure holds in every realization if and only if $\Obs=T$. When the span is proper one can choose either site in advance and obtain a failure using only resets at that site between words. The ordinary quantum realization of the same family still closes.
\end{theorem}

\paragraph{Structure of the converse.}
A proper span gives a Hermitian direction invisible to the sender. There are two obstacles to turning it into a physical discrepancy. A small displacement may leave the positive cone at a boundary point, and an invisible state need never arise from an independent input. The resets in the first step produce a channel whose Choi matrix is interior. The second step implements the displacement with a record made by the contacts themselves. The reset site is fixed before either step. In particular, several receiver resets can reveal a failure even though a single receiver event is safe by Theorem~\ref{thm:section} and its sequel.

\paragraph{Proof of sufficiency.}
Let $z\in V$. For every $g,h$, protection gives
\[
 a_0\U_h(\pi gz-\U_g\pi z)=ahgz-a_0\U_{hg}\pi z=0 .
\]
Full span gives descent on every input. The lift identity then permits arbitrary local events.

For necessity choose a nonzero $\Delta\in\Obs^\perp$ with operator norm at most one. It is Hermitian and traceless and satisfies $a_0\U_h\Delta=0$ for all words. Its receiver marginal can vanish as well. Some product effect detects it by spanning. We first produce a channel with room for a displacement along $\Delta$.

\subsection{A finite sequence of resets with full Choi rank}

Choose the sender as reset site and use $R(x)=I_d/d\otimes\tr_A x$ in this proof. Write $B_{ai}$ for the receiver blocks of a unitary implementing $\U_g$. The receiver channel between resets is
\[
 \Phi_g(y)=d^{-1}\sum_{a,i}B_{ai} y B_{ai}^*,\qquad
 \Phi_{g^{-1}}=\Phi_g^* .
\]
The Kraus span of $\Phi_{g^{-1}}\Phi_g$ contains $I$ by unitarity and is spanned by the $B_{ai}^*B_{cj}$. These are precisely blocks of transported sender matrix units. Across words they span $M_m(\C)$ by reverse readout and complexification. This is the familiar Kraus-product space \cite{DSW}. Choose actual words $g_1,\ldots,g_q$, with $1\le q\le m^2-1$, enlarging the cumulative span from $\C I$ until it is full. The Kraus span of the product of their paired channels contains each individual span, since all other positions admit identity as a linear combination. Hence
\[
 C_*=R\U_{g_q^{-1}}R\U_{g_q}\cdots R\U_{g_1^{-1}}R\U_{g_1}R
\]
has positive definite Choi matrix. Indeed it is the tensor of complete sender depolarization with the receiver product. In the input-first convention $J(C)=\sum_{ij} E_{ij}\otimes C(E_{ij})$, the Choi matrix is the sum of the outer products of the vectorized Kraus matrices. Conversely a positive such matrix yields a Kraus list by factoring and reshaping its columns \cite{Choi}. For resets on the receiver use forward separation and replace the bound on $q$ by $d^2-1$. The definition of $\Delta$ always uses the original sender.

\subsection{A reachable hidden difference}
Use the compact closure of the table group on $T$, writing $g$ for $\U_g$ in this construction. For $k$ in this group and $C$ any quantum channel on the pair put
\[
 p(k)=\|k-I\|_F^2/(4D^2),\quad
 \delta(C)=\det J(C)/D^{D^2-1},\quad
 M_{C,k}(x)=Cx+p(k)\delta(C)\Delta\,\tr x .
\]
Here $\|\cdot\|_F$ is the Frobenius norm on endomorphisms of the $D^2$-dimensional real table. Orthogonality gives $0\le p\le1$ with zero only at identity. The $D^2$ nonnegative Choi eigenvalues sum to $D$, so $0\le\delta\le\lambda_{\min}(J(C))$. The Choi perturbation is a multiple of $I\otimes\Delta$. Thus $M_{C,k}$ is completely positive and trace preserving even at singular $C$.

Use Section~\ref{sec:register} with a full quantum pair $x$ on each edge. The following specifies each edge's decoder, contact and special reset.
\begin{enumerate}
\item An ordinary edge has label $k$, with $I$ deleted, and decodes to $x$. A contact sends $(k,x)$ to $(gk,gx)$. Reset gives bare $Rx$ with probability $1-p(k)$ and otherwise starts level zero with label $R$ and unchanged $x$.
\item Levels $0,\ldots,2q-1$ have label $C$ and decode to $Cx$. A contact changes $C$ to $gC$. A reset changes $C$ to $RC$ and advances one level. On leaving the last level enter a final edge with the updated $C$ and $k=I$.
\item The final edge decodes to $M_{C,k}(x)$. A contact changes $(C,k)$ to $(gC,gk)$. A reset decodes and returns the reset output bare.
\end{enumerate}
Use all monomials in real entries through degree $D^2$ in $C$ and two in $k$, including products between the lists. Label substitutions are linear or constant in each variable. The sole weighted split consumes the old label. Thus all maps are well defined and the shifts implement the group relations continuously on the isolated pair. Each reset decodes to $R$ of the old table, including entry into a final edge. Only final edges can fail to descend under contacts, and there the difference is a linear combination of $\Delta$ and $g\Delta$, invisible to all future sender tests. This proves protection on the entire space.

Start at $I_D/D$, optionally apply a nonidentity word $h$, and perform the circuit for $C_*$ with the special resets. Every branch keeps the decoded maximally mixed state. Only a successful start at the very first reset can reach the final edge by the last reset. A later start in either history has insufficient time. After a nonidentity word $g$ the difference is
\[
 p(h)p(g)\delta(C_*)\Delta\ne0 .
\]
Nonidentity words exist by readout. This proves Theorem~\ref{thm:uniform} with at most $1+2(m^2-1)$ sender resets or $1+2(d^2-1)$ receiver resets. \hfill$\square$

A full-table prediction in one realization is consequently distinct from a guarantee based on the control family alone. No principle satisfied by all ordinary quantum realizations can force $\Obs=T$ for every admissible family, by Section~\ref{sec:clock}. A principle restricting the realization can still give full descent.

\subsection{One prescribed intervention}
The following refinement separates a particular branch from a whole family of controls. Fix the family of Theorem~\ref{thm:uniform}, an endpoint and a completely positive trace-nonincreasing endomorphism $F$ of that endpoint. A designated implementation with this isolated map may vary across realizations. Consider realizations in which
$\pi g\widetilde F h\iota$ is completely positive for all contact words $g,h$. This is automatic under the register assumptions in the second part of Corollary~\ref{cor:register} by applying it to the whole experiment. No such assertion is needed for Theorem~\ref{thm:section}.

\begin{proposition}[Single branch]\label{prop:branch}
In this class every such history has the predicted table in every realization if and only if the only completely positive map $M:T\to T$ satisfying
\[
                M^*|_{\Obs}=D_F^*|_{\Obs}
\]
is $D_F$.
\end{proposition}
\begin{proof}
For any given history take
$M=\U_g^{-1}\pi g\widetilde F h\iota\U_h^{-1}$.
For each word $l$, apply sender protection to $lg^{-1}$ after $g$ and then the local lift equation. This gives $a_0\U_l M=a_0\U_lD_F$, proving sufficiency.

Conversely let $M\ne D_F$ be such a map. Write $E=M^*(I)=D_F^*(I)\le I$. Both factor through $S(x)=\sqrt E x\sqrt E$ as channels $M',D'$ from the support of $E$, by conjugating inputs there by the inverse square root. Every Kraus operator vanishes on the kernel. Thus $M'-D'$ still has image in $\Obs^\perp$.

Use the ordinary edge and $p$ of the preceding construction, writing $g,h,k$ for table conjugations. The special outcome splits on an ordinary edge $(k,x)$ into bare $D_Fx$ with weight $1-p(k)$ and a stage storing $z=S(x)$ with weight $p(k)$ at label $I$. At label $k$ the stage decodes to
\[
              k\big((1-p(k))D'z+p(k)M'z\big).
\]
Contacts left multiply $k$ on this stage and leave $z$ unchanged. Monomials through degree three in the stage label suffice. On stages the special event first decodes and acts as usual. Complete the local instrument by an ordinary complementary outcome, for example a congruence by $\sqrt{I-F^*(I)}$ locally. Decoding after the special branch gives $D_F$ of the old table. Contact discrepancies on stages lie in the invariant $\Obs^\perp$. Thus Section~\ref{sec:register} applies, and the history maps are completely positive by the explicit channel formulas. For nonidentity prefix $h$ and suffix $g$ the difference map is
$p(h)p(g)g(M-D_F)h$, nonzero and hence detected on some independent input.
\end{proof}
\section{A test with one idle system}\label{sec:continuity}

There is another way to remove the obstruction. It concerns how a short pulse starts and places no rank requirement on its observed orbit. Use a fresh probe $B'$ of type $B$ and pulse $AB'$ beside the original idle $B$. Preparation, conditioning and discard refer to the same placement. The resulting local circuits on $AB$ obey the lift identities of Section~\ref{sec:setup}.

\begin{definition}[Continuity of a discarded probe]\label{def:probe}
For a fixed placement at each duration the induced map on $V$ is positive and bilinear in the probe preparation and destructive probe effect. The total effect gives the same placed discard. For each listed pulse there is an interior normalized probe preparation $y_*$ such that preparing it, pulsing $AB'$ for time $t>0$ and discarding $B'$ induces a map on $V$ tending in operator norm to $I_V$ as $t\downarrow0$.
\end{definition}

In finite dimension one can test this condition, given a spanning set of inputs and separating joint effects, by comparing the incoming and outgoing \emph{physical} pair on these settings. Verifying a limit requires arbitrarily short times or a model controlling them. Restriction to product tests would make the condition automatic. No differentiability, semigroup law or reversibility of the placement is required. A sequence tending to zero for each pulse suffices.

\begin{theorem}[Descent from a discarded probe]\label{thm:probe}
Under Theorem~\ref{thm:main} and Definition~\ref{def:probe},
$\pi g=\U_g\pi$ on $V$ for every selected word. All finite sequences with local interventions therefore have the predicted tables on arbitrary initial states.
\end{theorem}

We adapt two ideas from Li \cite[Theorem~2(ii) and Lemma~11]{Li05347}, nearly orthogonal postselection and amplification by conjugation. The issue here is that even a first derivative of a placed discard map may be unavailable. We take a limit of single-Kraus curves on the isolated site. Their lifts need only converge at the origin.

\subsection{Local lifts and a tangent argument}
Use the closed convex semigroup $\mathcal Q$ of simultaneous limits of rescaled sender events $(F,\widetilde F)$ on $A,V$, with the same rescaling in both components. Write $p$ for the first projection. A bounded set of first components gives bounded second components by the mass identity on a positive basis. Let $\mathfrak w$ consist of pairs $Y$ with $\exp(tY)\in\mathcal Q$ for $t\ge0$, and put $\mathfrak l=\mathfrak w\cap(-\mathfrak w)$. The product formula makes $\mathfrak w$ a closed convex cone. Its lineality space $\mathfrak l$ is the Lie algebra of the relatively closed group of units with inverses in $\mathcal Q$. This group acts on the cone by conjugation. If $I+\epsilon_n Y+o(\epsilon_n)\in\mathcal Q$ for $\epsilon_n\downarrow0$, taking powers with exponent $\lfloor t/\epsilon_n\rfloor$ puts $Y$ in $\mathfrak w$. We will use Li's nilpotent-kernel observation \cite[Eq.~(20)]{Li05347} and his frequency reversal by a compact rotation, in the following form.
\begin{equation}\label{eq:nil}
 Y\in\mathfrak w,\quad pY=0,\quad Y\text{ nilpotent}\quad\Longrightarrow\quad Y=0 .
\end{equation}
Indeed the exponential is a bounded polynomial. Represent pairs throughout by block diagonal matrices.

For a complex $d$-by-$d$ matrix $Z$ let $\rho(Z)x=Zx+xZ^*$ and $c(M)x=MxM^*$. Set
\[
 \mathfrak f=\{Z\in M_d(\C):\rho(Z),\rho(iZ)\in p\mathfrak l\}.
\]
It is a complex Lie subalgebra containing the scalars. The identity $[\rho(Z),\rho(W)]=\rho([Z,W])$ uses real Lie algebras.

\begin{lemma}[Amplifying a continuous lift]\label{lem:amplify}
Suppose $M(t)$ is analytic near zero with $M(0)=I$, and $c(M(t))$ has lifts in $\mathcal Q$ tending to the identity along positive times tending to zero. For each Hermitian $h\in\mathfrak f$,
$[h,M'(0)]\in\mathfrak f$.
\end{lemma}
\begin{proof}
Choose $J,K\in\mathfrak l$ over $\rho(h),\rho(ih)$. The group generated by $K$ has compact closure by boundedness of both signs and their inverses. Average $J$ over it, retaining its projection and making $[J,K]=0$.

The operator $\ad h$ is self-adjoint for the Hilbert--Schmidt form. Its eigenspaces split into parts in $\mathfrak f$ and in the complex orthogonal complement $W$, since the algebra is invariant. By the analytic inverse function theorem,
\[
 M(t)=e^{F(t)}e^{Z(t)},\qquad F(t)\in\mathfrak f,\quad Z(t)\in W,
 \qquad F(0)=Z(0)=0 .
\]
Left multiply the given lifts by exponentials of lifts of $-\rho(F(t))$ chosen by a real linear section on $p\mathfrak l$. The resulting pairs $B_t$ still tend to identity and project to $c(e^{Z(t)})$.

Assume some positive frequency component $Z_\nu(t)$, $[h,Z_\nu]=\nu Z_\nu$, is nonzero as a germ. Write $k_\nu\ge1$ for its order, $Z_{\nu,k_\nu}$ for its leading coefficient. Put $r=\max_{\nu>0}\nu/k_\nu$ over nonzero germs and $s=r^{-1}\log(1/t)$. Then
\[
 e^{sh}Z(t)e^{-sh}\longrightarrow Z_*=\sum_{\nu/k_\nu=r} Z_{\nu,k_\nu}\ne0 .
\]
It strictly raises $h$-weights. Hence $e^{sJ}B_te^{-sJ}$ has bounded projection tending to $c(e^{Z_*})$ and has a subsequential limit $I+N\in\mathcal Q$ with that projection. Here $N\ne0$ since a nonidentity unipotent cannot be scalar unitary. Also $N$ is nilpotent since characteristic polynomials are preserved by conjugation and $B_t\to I$.

Write $N_b=e^{-bJ}Ne^{bJ}$, $b\to+\infty$. Its projection tends to zero by the positive frequencies. Thus $I+N_b$ stays bounded. Each limit $I+N'$ lies in $\mathcal Q$, projects to identity and has nilpotent difference from identity. Its positive powers are bounded, forcing $N'=0$. Consequently $N_b\to0$. This avoids any semisimplicity assumption on the lift.

Pass to a limit $Y$ of $N_b/\|N_b\|$. It belongs to $\mathfrak w$ and to the linear subspace
$\{D:e^{-bJ}De^{bJ}\to0\}$, which is closed in finite dimension. Every member of that subspace is nilpotent by similarity, so $pY\ne0$ by \eqref{eq:nil}. If $\mu$ is the smallest frequency in $Z_*$ and $L$ its component there, then
\[
 pN_b=e^{-\mu b}\rho(L)+o(e^{-\mu b}).
\]
Here $\rho(L)\ne0$ since $L$ raises weights. Hence $pY$ is a positive multiple of $\rho(L)$. Conjugating $Y$ by $e^{\pi K/\mu}$ reverses this projection and preserves the contracting subspace since $J,K$ commute. The sum is zero by \eqref{eq:nil}, so $Y\in\mathfrak l$. Conjugation at half the angle gives the projection with $iL$. Thus $L\in\mathfrak f\cap W$, a contradiction. Apply the argument also to $-h$. It follows that $[h,Z(t)]=0$, proving the lemma.
\end{proof}

\subsection{From weak pulses to a spanning algebra}

Write the table Hamiltonian for a pulse as
\[
 H_X=A_X\otimes I+I\otimes B_X+\sum_j S_{Xj}\otimes T_j ,
\]
using a basis $T_j$ of traceless Hermitians, with the $S_{Xj}$ traceless. All coefficients are Hermitian. On a pure probe $xx^*$ and a rank-one effect $zz^*$ the isolated event is $c(M_{zx}(t))$, where
$M_{zx}(t)=\langle z|e^{-itH_X}|x\rangle$ is the receiver matrix element. This uses only the already proved table law on inserted inputs.

\begin{lemma}\label{lem:probecoeff}
All $S_{Xj}$ belong to $\mathfrak f$, and $i[A_X,h]\in\mathfrak f$ for every Hermitian $h\in\mathfrak f$.
\end{lemma}
\begin{proof}
Use the times in Definition~\ref{def:probe}. The lift of the return outcome $z=x$ tends to identity for each unit $x$. Indeed $y_*\ge c_0xx^*$ for some $c_0>0$. The lifted branch times $c_0$ is dominated in positive-map order by the full discarded experiment. Any limit of the branch is dominated by $I_V/c_0$ and preserves mass by its isolated limit. It fixes each extreme normalized state by extremality, hence is identity.

For unit $y\perp x$, take the effect proportional to
$(y+\epsilon x)(y+\epsilon x)^*$ with real $\epsilon$, undoing the normalization by rescaling both components. The corresponding pair is
\[
 B_t+\epsilon C_t+\epsilon^2 D_t ,
 \qquad B_t=O(t^2),\quad D_t\to I,\quad C_t=O(t).
\]
Indeed the orthogonal outcome has isolated norm $O(t^2)$, hence the same bound with the idle system. Using $\epsilon=\pm t$ bounds $C_t$ by taking the difference of positive pairs with bounded sum after division by $t^2$. Take a subsequence $C_t/t\to C$, so $pC=\rho(-i\langle y|H_X|x\rangle)$. Choose $\eta=\sqrt{t+\|D_t-I\|}$ so that $\|D_t-I\|=o(\eta)$ and use $\epsilon=\pm t/\eta$. Dividing by $\epsilon^2$ gives $I\pm\eta C+o(\eta)$, whence $C\in\mathfrak l$. Changing the phase of $y$ supplies the imaginary direction. The $xy^*$ for orthogonal $x,y$ span all traceless complex matrices by the matrix units and differences of diagonal units. Removing scalars gives every $S_{Xj}$.

For the return curve $M_{xx}$, Lemma~\ref{lem:amplify} applies. Its derivative is $-i\langle x|H_X|x\rangle$. Averaging over an orthonormal basis proves the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:probe}]
Let $E=\mathfrak f\cap\Herm_d(\C)$ and let $\mathcal D$ be the unital complex star algebra generated by $E$. It is invariant under the commutators with $iA_X$ by Lemma~\ref{lem:probecoeff} and the product rule. Thus $\mathcal D\otimes M_m(\C)$ contains the entire transported receiver orbit, by taking commutators with the Hamiltonians and exponentiating. If $\mathcal D$ were proper, a nonzero Hermitian orthogonal to it would be traceless and invisible in forward readout. Hence $\mathcal D=M_d(\C)$.

The real associative algebra generated on $A$ by $\rho(h)$, $h\in E$, is $\operatorname{End}_{\R}(A)$. Indeed $iE$ is a compact Lie algebra and its center consists only of scalars by the preceding paragraph. The perpendicular complement of its commutator algebra in $iE$ is its center by trace invariance. Thus the associative algebra contains $\rho(ih)$ also, by bracketing the $\rho(h)$ and observing that imaginary scalars act trivially. After complexification, sums and differences give separate left and right multiplications by all $h\in E$, hence by all matrices. These span all endomorphisms by the matrix units.

Put $P=\iota\pi$, positive by Theorem~\ref{thm:main}. This step does not require physical implementation of $P$. For a selected word $g$, the positive map $T_g=gPg^{-1}$ fixes every row $ak$ under right composition, by protection for $kg$ and $\pi P=\pi$. Take any lift $Y$ on $V$ of $\rho(h)$, $h\in E$, from $\mathfrak l$. Then $e^{sY}T_ge^{-sY}$ preserves mass because $aT_g=a$ and $ae^{sY}=e^{s\rho(h)}a$. It is uniformly bounded for all real $s$. Therefore $T_g$ preserves the sums of generalized eigenspaces of $Y$ having each given real part. This follows block by block since between unequal real parts an exponential times a nonzero matrix polynomial is unbounded in one direction. Thus $T_g$ commutes with the real semisimple part $Y_0$ acting by those real parts. By the intertwining identity,
$\pi Y_0=(\rho(h)\otimes I)\pi$ since $\rho(h)$ is real diagonalizable.

It follows that $T_g$ fixes the rows $a_0\U_k(L\otimes I)\pi$ for every $L\in\operatorname{End}_{\R}(A)$, by commuting products of these $Y_0$ through $T_g$. Matrix units isolate every receiver coefficient of $a_0\U_k$. They span $B^*$ by reverse readout including the mass test. Thus $\pi T_g=\pi$. Now $\pi g=\pi gP=\pi g\iota\pi=\U_g\pi$. Local events already intertwine, which proves the assertion.
\end{proof}

In particular continuity of the full placement at the idle identity suffices, even without a law for composing placements at different times. Reversible continuous group placements are a special case. The test concerns a single discarded probe on the protected side. It does not derive a spanning orbit for the prescribed controls. The ordinary two-qubit example of Section~\ref{sec:clock} satisfies the test with an incomplete orbit. Conversely a rule that erases a disjoint hidden correlation at the first active use can violate Definition~\ref{def:probe} even if it has perfectly continuous isolated statistics.
\space
\section{What the reconstruction explains}\label{sec:discussion}

\paragraph{The probability law.}
Under the local identifications the trace pairing represents every effect by a unique $E$ with $0\le E\le I$. Positivity and the upper bound follow by evaluation on rank-one projectors, and the full local interval is available by hypothesis. The joint probabilities are
\[
 \Pr(E,F\mid z)=\tr\big((E\otimes F)\pi z\big).
\]
For a pure table $ww^*$ and a rank-one product test this becomes
$|\langle e\otimes f,w\rangle|^2$. Any joint effect restricted to the inserted states likewise has a positive matrix representative bounded by identity, by positivity of $\iota$. Thus the trace rule and the modulus square are consequences in the resulting coordinates. Probabilities, convex mixing and linear evaluation were inputs. The proof selects a complex representation of them. It does not specify a physical meaning for the phase of a vector, select an absolute complex orientation, or derive a measurement update rule from probability alone.

\paragraph{Controls and information.}
Reciprocity is a separation requirement over experiments. It can hold for only one Hamiltonian as in Section~\ref{sec:clock}. It need not permit reliable recovery of an unknown state in one run or any prescribed reversible gate. Protection requires equality after \emph{every} contact word on \emph{every} pair of equal-table states. This is a strong restriction on what information can reappear locally, and it privileges one observational interface. No statement about all possible recovery procedures is implicit. Positivity on conditioned outputs, full local effect intervals and the possibility of placing derived circuits beside another wire are also substantial. The effect interval, for example, supplies a continuously varying detector at a boundary of the cone in Lemma~\ref{lem:multipliers}. None is a postulate of a complex field.

A simple ordinary example is the group generated by the full two-site special unitary Lie algebra. The orbit of any nonconstant local test spans the traceless part after centering by simplicity. This gives both readouts, full sender observability and no conserved local score. For an example with hidden states, use the ordinary edges of Section~\ref{sec:register} with a binary label, delete zero and let all contacts act on the quantum pair while keeping the label. All active operations on a proper part of an edge decode it. Hidden labels are distinguished by destructive joint tests. All tables still descend. This example can also violate Definition~\ref{def:probe} since touching one end with a fresh probe erases the old label even at arbitrarily short times. Thus the discarded-probe principle need not be necessary, and even complete sender observability of the table need not be physical local tomography.

\paragraph{A testable distinction.}
In a known finite-dimensional model, prepare spanning input sets, propagate rows by the specified generators and stop when the row span stabilizes. This works because the exponential and generator invariant subspaces coincide. The two marginal ranks, the common kernels of score changes and the inclusion of the entire hidden space in the sender's unobservable space are then finite linear tests. Empirically a single resolved sender difference from preparations with identical product probabilities would contradict protection. Detection of nonclosure after a verified discarded-probe limit would contradict the combined model. Unknown hidden dimension and finite precision limit such inferences. Testing the limit on product probabilities alone says nothing about continuity on physical states. The arguments give no dimension-independent noise tolerance.

\paragraph{Which protection is enough?}
The clock example has consistent operations on overlapping registers and perfect preservation of the isolated pair under reversal. Neither property protects the table under local interventions. Requiring indistinguishability after every possible continuation on reachable inputs simply imposes Proposition~\ref{prop:reach}. Insisting instead on literal discard and independent replacement implements a reset into $\iota T$. It need not constrain another device with the same isolated channel. A bound on the number of memory coordinates makes a finite test possible but gives no automatic closure. Even success on any prescribed finite number of intervening operations can be arranged in a failing realization when the hidden dimension is unrestricted (Appendix~\ref{app:filter}).

The discarded-probe principle compares a single local procedure with doing nothing. It is compatible with hidden states. For example take registers of ordinary quantum wires with an additional classical bit for each unordered pair, using the direct sum of quantum cones over bit configurations. Independent preparation sets all new crossing bits to zero. Permutations transport bits, discard deletes incident bits, and unitary contacts act on quantum wires while keeping all bits. Allow preparations and destructive interval tests, the latter reading only internal bits and contracting the appropriate quantum effect, and close under circuits. Disjoint primitives commute since neither reads the other's bits, and tracing over crossing bits gives the cut readout. No local circuit creates a crossing bit to an idle exterior, and its internal action is independent of such bits, proving the lift identities. A pulse with a fresh discarded probe leaves existing bits untouched and tends to identity on each sector. Thus neither the regularity test nor its consequence identifies a physical state with its table.

\paragraph{Conclusion.}
The result concerns finite-dimensional statistics and specified exchange dynamics. In the stated circuit setting the protected sender and reciprocal readout, with the score condition, select complex quantum cones, a positive inclusion of the table and a unitary action for the selected histories on that inclusion. General interventions require the additional distinctions above. Even when every table prediction composes, the theory may have extra states and joint effects. Availability of all quantum instruments at their intended probabilities, purification, universal unitary control, a particular physical implementation of reduction, and the dynamics of untested degrees of freedom have not been deduced.
\appendix
\section{Separating the assumptions}\label{app:independence}

The following exact models delimit the hypotheses. In each matrix example use the usual positive states, interval effects and circuits of the indicated matrix theory. A basis of the relevant compact Lie algebra supplies finitely many generators when a full connected action is specified.

\paragraph{Without protection.}
Take two real two-level systems in real quantum theory and the full connected orthogonal action on the pair. The span of the conjugates of a nonconstant local projection contains all traceless symmetric matrices. Indeed differences of equal-rank coordinate projections give diagonal differences, and rotations give off-diagonal entries. Thus both readouts hold. A conserved score on independent inputs is constant by averaging the conjugations, since the group average is scalar. For $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$, $J\otimes J$ is symmetric and invisible to product tests but visible to a transported sender projection. Compare the explicit coupling in \cite[Proposition~78.2]{Li137}.

\paragraph{Without either score condition.}
Give the corresponding site two classical sectors each carrying a qubit, and the other site one qubit. Use a direct sum of the two quantum pair cones and independent full special unitary actions in the sectors. Product statistics separate the physical states. Swapping within sector $j$ changes the unsplit output for a split-site input difference by $x_j-\tr(x_j)y$, with arbitrary probe $y$. Vanishing for all probes and both sectors forces the difference to be zero. The other direction is read by concentrating in one sector. The unsplit site has only constant conserved scores, but the split weights survive and its cone is reducible.

\paragraph{Without forward readout.}
Use two real two-level systems again with generators $J\otimes I,I\otimes J,J\otimes Z$, $Z=\operatorname{diag}(1,-1)$. The local rotations eliminate nonconstant fixed scores. Differentiating a sender test under the interaction detects $Z$ on the receiver, and local rotations give all its traceless directions. For traceless real symmetric $T$, $\{J,T\}=0$. Thus $I\otimes I$ and the traceless sender rows tensored with symmetric receiver rows span an invariant space by taking commutators, giving protection. Gates have sender coefficients in $\R I+\R J$. Their adjoint products pair with symmetric inputs only through trace.

\paragraph{Without reverse readout.}
Take a sender qubit and a receiver consisting of a qubit and a disk, the latter represented by its mass and two real coordinates. On all wires use the cone generated by arbitrary joint quantum states of the qubits tensored with product disk states, in the ordinary real tensor space of the state coordinates. With the disk inputs fixed, any destructive interval effect on the measured systems is a quantum effect on their qubits, so conditioning preserves the cone. Use preparations, these tests, quantum unitaries, disk rotations and classical circuits. On the pair take full qubit unitaries and independent disk rotations. There is no hidden space. Swap reads the sender and the receiver qubit but cannot reveal the disk. Averaging a conserved receiver score over disk rotations leaves only a qubit score, then swap makes it constant. The sender score is likewise constant. The receiver has dimension twelve, not a square.

\paragraph{Without continuous generation.}
Two classical bits with identity and swap in ordinary stochastic theory meet the two readout, score and protection tests. The group is disconnected.

\section{A singular filter and arbitrarily late detection}\label{app:filter}

For related delayed discrimination examples see \cite[Propositions~69.185 and~69.193]{Li137}. Here we keep both visible orders fixed, preserve sender protection and count interventions implemented by local circuits. Even an isolated event with one Kraus operator can reveal the obstruction. Take orders $3,2$ and label the basis $00,01,10,11,20,21$. Let $H$ be real symmetric with entries
\[
 H_{00,10}=1,\quad H_{01,21}=3,\quad H_{11,20}=9
\]
and their transposes, zero elsewhere. Use $\U_t=\Ad_{\exp(-4itH)}$. Reset is replaced by the successful projection $F(x)=P x P$ on the sender, $P=|0\rangle\langle0|$. In Section~\ref{sec:clock} replace $I/2$ by $P$ and $y$ on success by $\langle 0|x|0\rangle_A$. Thus the stage decoder is $\U_r(P\otimes D_r y)$. On a stage decode before applying the usual filter. The complementary outcome always decodes and projects with $I-P$. Ordinary zero deletion and the lift equations follow from the success formula, with $p$ used only inside that branch. Frequencies through $74=2\cdot36+2$ suffice on stages. The evolving columns from $00,01$ stay in orthogonal receiver sectors $0,1$, so the cross terms disappear under sender readout for all times. This proves protection as before.

Here are small integer certificates for both readouts. For output order $a$ form the matrices $(\ad H)^r(E_{ij}^{\rm out}\otimes I^{\rm other})$ in the fixed physical order above, with the indicated factors placed at their sites. Take block $(k,l)$ on the output site and flatten the resulting opposite matrix in row-major order. Stack rows by lexicographic $(r,i,j,k,l)$, $0\le r\le2$, $0\le i,j,k,l<a$. Direct expansion gives the following square minors with all columns, numbering from zero.
\[
\begin{array}{c|l|r}
 \text{output}&\text{rows}&\det\\ \hline
 A&0,82,92,100&-81\\
 B&0,17,18,21,32,35,36,39,40&-37192366944
\end{array}
\]
The entries can be obtained using $H^2$ diagonal and $H^2M-2HMH+MH^2$ at order two. Complexification and differentiation imply separation. A conserved sender score must commute with $E_{01}+E_{10}$ and $E_{02}+E_{20}$, which generate the sender algebra. A conserved receiver score commutes with both diagonal projections and the off-diagonal units by the same coefficient test.

Start at $P\otimes(I+X)/2$. Both contact times $\pi,\pi/2$ give identity on ordinary tables. After zero or $\pi$ time, the filter succeeds with certainty and leaves equal tables. After the final $\pi/2$ pulse the receiver $X=+1$ probabilities are one and zero. Congruences by $P+\epsilon(I-P)$ approximate the isolated filter. Its specified lift cannot be an operator limit of lifts preserving the section span of Theorem~\ref{thm:section}.

For any $L\ge1$ put $L-1$ extra ordinary levels between bare and stage, with the same clock and contact action but no zero deletion on the extra levels. A special success advances one level with probability $p(r)$, resetting the phase to zero, and otherwise returns bare. The last advance enters stage zero. Failure clears the level. These rules still decode to the isolated filter and interchange with every disjoint active operation by Section~\ref{sec:register}. In one local circuit with the opposite endpoint idle, a second special use cannot advance again because the first advance reset the phase and every other active use of that wire decodes. Thus fewer than $L$ local interventions cannot reach a stage from independent inputs. Repeating the pulse $\pi$ then success $L$ times, followed by $\pi/2$, gives the same certain discrepancy. This count concerns actual local circuits. It does not allow joint operations to be relabeled local by their final input-output equations.

\section{Readout with reducible marginal velocities}\label{app:drift}
Irreducibility of the two families of marginal velocities on a common local difference space, used in \cite{Li05347,Li05341}, is a genuinely different condition on the contact. In ordinary complex theory take two qutrits and one Hamiltonian. With indices from zero put
\[
 J=i(E_{01}-E_{10}),\quad K=i(E_{12}-E_{21}),\qquad
 H=J\otimes I+I\otimes J+K\otimes K .
\]
On either side the initial generator with opposite preparation $y$ is commutation with $-i(J+\tr(Ky)K)$. Both families preserve the same real three-space of imaginary skew-symmetric Hermitian matrices in the eight-dimensional traceless space. A conserved score commutes with $J,K$, hence is scalar since their squares separate the three diagonal positions and the two edges connect them. Protection is automatic.

With the row convention of Appendix~\ref{app:filter} through order five, the nine rows
\[
            0,92,172,173,253,273,334,335,416
\]
give determinant $-90$ on either side by swap symmetry. To check it, order their positions from zero as $(0,2,6,1,8,3,7,4,5)$ and the columns as $(0,4,8,5,7,2,6,1,3)$. The combined permutation has positive sign and the diagonal blocks have determinants $-3,5,-2,-3$. Each entry is the corresponding matrix entry of
$\sum_{j=0}^r(-1)^j\binom rj H^{r-j}M H^j$
for the embedded matrix unit $M$. Thus both readouts hold. Nevertheless $3H^3-11H$ is orthogonal to $\Obs$. It commutes with $H$, has $(00,22)$ entry six, and has vanishing partial trace since the receiver traces of $H^3,H$ are $11J,3J$ respectively.

For unequal sites of orders $3,2$ take instead
$H=J\otimes I+2I\otimes X+3K\otimes Z$
with Pauli $X,Z$. The same invariant sender subspace survives. The two local commutants are scalar by $J,K$ and $X,Z$ respectively. The corresponding certificates are
\[
\begin{array}{c|c|l|r}
 \text{output}&\text{last order}&\text{rows}&\det\\ \hline
 A&3&0,92,173,253&-5184\\
 B&6&0,21,37,42,53,68,69,84,100&-10663795450183680
\end{array}
\]
Now $H^3-22H$ is nonzero and invisible since the partial traces are $44J,2J$. These examples concern the specified pulses. The same systems may admit other choices of control.
\section{An alternative proof by matrix entries}\label{sec:alternative}

We give the alternative final argument for Theorem~\ref{thm:matrix}
used in the Lean formalization. We start from the reduction to irreducible odd modules in Section~\ref{sec:symmetric}. When the largest abelian subspace of a summand has dimension one, a trace argument replaces Lemma~\ref{lem:axial}. In higher rank we bypass the current algebra and spectral lists of Section~\ref{sec:currents}. The key to the higher-rank case is to
keep \emph{two} commuting odd directions. In a common receiver basis they
give two sender matrices at each receiver index. The possible differences
between these pairs of matrices constrain multiplication on the receiver.

\subsection{The reduction in matrix coordinates}\label{sec:altcoordinates}
Take the ordinary complex product representation of the native matrices
from Section~\ref{sec:gates}, with complex orders $d',m'$ (doubled for a
quaternionic factor). Write
\[
 R_{ab}(X)_{ij}=X_{ai,bj},\qquad B_{ij}(X)_{ab}=X_{ai,bj}.
\]
Here $R_{ab}$ denotes a receiver slice, unrelated to the maps
in~\eqref{eq:bracketfactor}, and $B_{ij}$ a sender block.
Even when both fields are complex and a single product representation
loses information on $\mathcal N$, it is injective separately on the odd
space and on the receiver-local even space. Indeed in~\eqref{eq:oddcoeff}
the real independent skew-Hermitian $C_a$ are complex independent by
separation into Hermitian and skew-Hermitian parts. Thus the $T_a(X)$
can be recovered as complex linear combinations of slices and conversely.
Likewise a real basis of $B$ is complex independent. Expanding $X$ in
this basis shows that its native sender coefficients are complex linear
combinations of its blocks. It suffices to prove commutation of all
blocks within each nontrivial irreducible summand $P$.

Fix such a nontrivial summand $P$. Use the identification
\[
 I\otimes\mathfrak h=[P,P],\qquad
 K\cdot X=[I\otimes K,X]\quad(K\in\mathfrak h,\ X\in P).
\]
All Lie spans are real. By the reduction in Section~\ref{sec:symmetric},
$\mathfrak h$ acts irreducibly and faithfully on $P$, and
$[[P,P],P]=P$. In particular no nonzero $S\in P$ commutes with all of
$P$, by invariance of the positive metric. Commuting odd elements have
mutually commuting receiver slices by~\eqref{eq:bracketfactor}. The slices
of all of $\mathfrak p$ together generate $M_{m'}(\C)$, and those of
the complementary summands commute with the slices of $P$. Since
$R_{ab}(X)^*=-R_{ba}(X)$, generation as a unital star algebra here
also gives generation by ordinary products.

\subsection{When every commuting pair in the summand is dependent}
Let $\mathcal B=\Span_{\C} B$ and let $\mathcal R_V$ be the unital complex
algebra generated by the slices of $V\in\mathfrak p$. We need the linear
inclusion
\begin{equation}\label{eq:altspan}
  \mathcal B\subseteq\Span_{\C}\bigcup_{V\in\mathfrak p}\mathcal R_V .
\end{equation}
For a maximal abelian subspace as in~\eqref{eq:projspan}, choose one
$V$ whose joint labels $ (T_a(V))_a $ distinguish all distinct joint
eigenspaces of the family. Each pair to be distinguished rules out one
proper linear subspace. The joint spectral projections are polynomials in
the $T_a(V)$, hence lie in $\mathcal R_V$. Their translates lie in the
algebras for the corresponding translates of $V$. Equation~\eqref{eq:projspan}
now proves~\eqref{eq:altspan}.

Fix two slices $R_p,R_q$, using ordered pairs for $p,q$, and set
\[
 \Omega(X,Y)=R_p(X)R_q(Y)-R_q(X)R_p(Y)\qquad (X,Y\in P).
\]
Commutation at $X=Y$ gives alternation. Thus $2\Omega(X,Y)$ is the
difference of the anticommutators of the two displayed pairs. Since
$\mathcal B$ is closed under adjoints and the Jordan product, both
$\Omega(X,Y)$ and its adjoint belong to $\mathcal B$.

Given any $V\in\mathfrak p$, choose $0\ne S\in P$ commuting with $V$,
using its $P$ component if nonzero and any nonzero member of $P$ otherwise.
By the hypothesis of this subsection,
\[
 P=\R S+\mathfrak h\cdot S .
\]
Indeed the orthogonal complement of $\mathfrak h\cdot S$ in $P$ is the
centralizer of $S$ there. For $Z\in\mathcal R_V$, put $A_p=R_p(S)$,
$A_q=R_q(S)$. They commute with $Z$. Cyclicity of the trace and
$R_p(K\cdot S)=[K,A_p]$ give
\[
\begin{aligned}
 \tr\bigl(Z\Omega(K\cdot S,Y)\bigr)
 &=\tr\bigl(ZK([A_p,R_q(Y)]-[A_q,R_p(Y)])\bigr)=0 .
\end{aligned}
\]
The last equality polarizes commutation of the two slices at one argument.
Alternation handles tangents in the second argument and $\Omega(S,S)=0$.
Hence $\tr(Z\Omega(X,Y))=0$ for all $X,Y\in P$. By~\eqref{eq:altspan}
we can substitute $Z=\Omega(X,Y)^*$, proving $\Omega=0$.

In products of slices from $P$ this identity exchanges the two slice
indices on any adjacent factors while keeping their arguments in place.
It therefore exchanges the outermost indices while fixing every inner
one. Slices from other summands can be moved outside the product.
By generation and linearity,
\[
 R_p(X) Z R_q(Y)=R_q(X) Z R_p(Y)\qquad(Z\in M_{m'}(\C)).
\]
Take $Z=E_{jk}$, $p=(a,c)$, $q=(c,b)$, extract entry $i\ell$ and sum
over $c$. This gives $[B_{ij}(X),B_{k\ell}(Y)]=0$, as required.

\subsection{Two independent commuting directions}\label{sec:altlabels}
Take independent commuting $S,T\in P$. The slices of $S,T$ commute
mutually and are closed under adjoints up to sign and index reversal.
Simultaneously diagonalize them by a receiver unitary. Such a change
only takes linear combinations of sender blocks and is invertible.
Write $A_i=B_{ii}(S)$ and $C_i=B_{ii}(T)$. These are skew-Hermitian,
$[A_i,C_i]=0$, and all off-diagonal blocks vanish. Replacing $S$ by
$S+tT$ outside a finite set of real $t$ ensures
\begin{equation}\label{eq:altgeneric}
 A_i=A_j\quad\Longrightarrow\quad C_i=C_j .
\end{equation}
Indeed for $C_i\ne C_j$ equality of the new labels excludes at most
one parameter per pair.

Call $ij$ an edge when $K_{ij}\ne0$ for some $K\in\mathfrak h$.
For such an edge abbreviate the four labels by
$A=A_i$, $B'=A_j$, $C=C_i$, $D'=C_j$. The $ij$ block of
$[S,[T,I\otimes K]]$ is scalar because it belongs to $I\otimes\mathfrak h$
at the level of the whole matrix. Dividing by $K_{ij}$ and also taking
the two repeated directions shows that
\[
 A(A-B')-(A-B')B',\qquad A(C-D')-(C-D')B',\qquad
 C(C-D')-(C-D')D'
\]
are scalar. For skew-Hermitian $Z$, subtracting the adjoint of
$AZ-ZB'$ gives $[A+B',Z]$. If scalar, this commutator vanishes by
trace. The first and third expressions thus give $[A,B']=[C,D']=0$.
The second gives $[D',A]=[C,B']$. The right side commutes with $A$
by Jacobi, while the left side lies in the image of $\ad A$, orthogonal
to its kernel in the Hilbert--Schmidt metric. Both vanish.

Thus the four labels commute pairwise. The square of $F=A-B'$ and
the product $F(C-D')$ are scalar. If $F\ne0$, skew-Hermiticity forces
$F^2$ to be a nonzero scalar multiple of the identity. Consequently
$C-D'=rF$ for a scalar $r$, real by skew-Hermiticity. If $F=0$, use
\eqref{eq:altgeneric}. We have proved that on every edge
\begin{equation}\label{eq:altedge}
 g_i-g_j=w_r(F),\qquad g_i=(A_i,C_i),\qquad w_r(F)=(F,rF),
 \qquad [A_i,F]=0
\end{equation}
for some real $r$.

\subsection{Commutation of receiver matrices at independent increments}
For a receiver matrix $K$, let $K[w]$ retain the entries with $g_i-g_j=w$,
setting all others to zero. Call $w$ their weight. Products and brackets
of two matrices supported at individual weights have the sum weight,
since $(g_i-g_k)+(g_k-g_j)=g_i-g_j$. This observation accommodates
repeated labels. We shall project in $\mathfrak h$ onto all weights of
a given slope at once. Individual $K[w]$ need not belong to $\mathfrak h$.

\paragraph{Projection and generation.}
For $0\ne H\in P$ define
\[
 \mathfrak z_H=\{K\in\mathfrak h:K\cdot H=0\},\qquad
 I\otimes\mathfrak u_H=[H,P].
\]
Invariance gives the orthogonal decomposition
$\mathfrak h=\mathfrak z_H\oplus\mathfrak u_H$.
We claim that
\begin{equation}\label{eq:altspread}
 \mathfrak h=\mathfrak u_H+[\mathfrak u_H,\mathfrak u_H].
\end{equation}
Indeed $\mathfrak z_H$ normalizes $\mathfrak u_H$ by Jacobi. The span
generated from $H$ by repeated $\mathfrak u_H$ actions, including $H$,
is therefore stable under $\mathfrak z_H$ as well, hence equals $P$.
Any $K$ orthogonal to the right side of~\eqref{eq:altspread} fixes $H$
infinitesimally and belongs to $\mathfrak z_H$. Also
$[K,\mathfrak u_H]\subseteq\mathfrak u_H$ is orthogonal to
$\mathfrak u_H$ by invariance. Thus $K$ centralizes $\mathfrak u_H$
and acts trivially on the generated span. Faithfulness gives $K=0$.

Now set $H=T-rS$, nonzero for every $r\in\R$. Its diagonal blocks at
$i,j$ agree precisely when $g_i-g_j=w_r(F)$ for some $F$, including
$F=0$. Elements of $\mathfrak z_H$ are supported on these pairs.
Elements of $\mathfrak u_H$ vanish there, since for $Y\in P$ the
corresponding block of $[H,Y]$ is both scalar and a commutator with the
common diagonal block. Thus retaining all entries of slope $r$ gives
exactly the projection onto $\mathfrak z_H$. Its complement consists
of matrices supported away from that slope.

\begin{lemma}\label{lem:altindependent}
For real-linearly independent sender increments $F,E$ and all
$K,L\in\mathfrak h$ and $r,t\in\R$,
\[
 [K[w_r(F)],L[w_t(E)]]=0 .
\]
\end{lemma}
\begin{proof}
Suppose $r\ne t$. Project $K,L$ onto slopes $r,t$ respectively and
take the bracket of these projections in $\mathfrak h$. Its component
at $w_r(F)+w_t(E)$ is exactly the bracket in the statement, since
$F+E$ and $rF+tE$ uniquely determine $F,E$ at these slopes. The sum
weight cannot occur on an edge by~\eqref{eq:altedge}. A slope $u$
would give $(r-u)F+(t-u)E=0$, impossible. Thus this component vanishes.

For $r=t$ decompose $L$ by~\eqref{eq:altspread} with $H=T-rS$.
The $\mathfrak u_H$ term contributes nothing at $w_r(E)$. In each
bracket of elements of $\mathfrak u_H$, split both arguments into
weights. A contributing pair satisfies
\[
 w_v(D)+w_u(J)=w_r(E),\qquad v,u\ne r.
\]
Hence $(v-u)D=(r-u)E$ and $(u-v)J=(r-v)E$. In particular $v\ne u$,
and $D,J$ are nonzero multiples of $E$. The distinct-slope case
shows that $K[w_r(F)]$ commutes with both components, hence also
with their bracket. Summing gives the result.
\end{proof}

\subsection{From receiver weights to all sender blocks}
Let $\mathcal W$ consist of all $K[w_r(F)]$ with $K\in\mathfrak h$,
$r\in\R$ and $F\ne0$. Let $\mathcal C$ be the commutant of all
receiver slices of $P$ in $M_{m'}(\C)$.

\paragraph{Generation.}
The unital complex algebra $\mathcal A$ generated by $\mathcal W$
contains $\mathfrak u_S$. Indeed, when $A_i=A_j$ the $ij$ block of
$[S,Y]$ is a scalar commutator and vanishes. All remaining entries
of $\mathfrak u_S$ are covered by~\eqref{eq:altedge} with $F\ne0$.
Thus $\mathfrak h\subseteq\mathcal A$ by~\eqref{eq:altspread}.
For $K\in\mathfrak u_S$ all slices of $[S,I\otimes K]$ also lie in
$\mathcal A$, as
\[
 R_{ab}\bigl([S,I\otimes K[w_r(F)]]\bigr)=F_{ab}K[w_r(F)] .
\]
Some $[S,[S,Y]]$ is nonzero, since otherwise the invariant metric
would give $\|[S,Y]\|^2=-\langle Y,[S,[S,Y]]\rangle=0$ for all $Y\in P$.
The elements of $P$ with slices in $\mathcal A$ therefore form a
nonzero subspace, invariant under $\mathfrak h$ by the commutator
formula for its action. Irreducibility gives all of $P$. The complementary
summands have slices in $\mathcal C$. Consequently $\mathcal W$ and
$\mathcal C$ together generate $M_{m'}(\C)$.

\paragraph{Nonzero products.}
Each $C\in\mathcal C$ commutes with $\mathfrak h$ since $I\otimes C$
commutes with $P$ and hence with $[P,P]$. Commuting with $S,T$ in
this way forces $C$ to be supported at weight zero. Therefore
$[C,K[w]]=[C,K][w]=0$ for $K\in\mathfrak h$.

Take independent increments $F,E$ occurring on edges, and corresponding
nonzero components $X=K[w_r(F)]$, $Y=L[w_t(E)]$.
Split $\mathcal W$ into the components along $\R F$ and all other
components, adjoining $\mathcal C$ to the second family. The families
commute across the split by Lemma~\ref{lem:altindependent} and the
preceding paragraph. If $XY=0$, every word $Z$ in the generators has
$XZY=0$. Indeed move the second-family letters to the left of $X$
and the first-family letters to the right of $Y$. By generation this
holds for every receiver matrix $Z$. Taking $Z=E_{jk}$ gives
$X_{ij}Y_{k\ell}=0$ for all indices, a contradiction.

\paragraph{Propagation.}
Choose $i,j$ with $(XY)_{ij}=(YX)_{ij}\ne0$. The first product gives
a $k$ with $X_{ik}Y_{kj}\ne0$ and the second an $\ell$ with
$Y_{i\ell}X_{\ell j}\ne0$. Thus $F=A_i-A_k$ and by~\eqref{eq:altedge}
$E$ commutes with both $A_k$ and $A_i$. Hence $[F,E]=0$. Dependent
increments already commute, so every pair of increments commutes.

For a fixed sender matrix $M$, the set
\[
 \{Y\in P:[M,B_{ij}(Y)]=0\text{ for all }i,j\}
\]
is $\mathfrak h$-invariant, since the receiver action takes linear
combinations of blocks. If $M$ commutes with the increments, this set
contains $\mathfrak h\cdot S$ by the block formula. The latter is nonzero
by irreducibility and nontriviality of the action. Thus the set is all
of $P$. Apply this first to each increment, then to each block of every
element of $P$. This proves pairwise commutation of the sender blocks.

We have reached the same conclusion for every summand as in
Section~\ref{sec:currents}. Its concluding argument now applies verbatim.
Cross-summand commutation and forward separation make the sender
coefficients scalar, contradicting reverse separation. This finishes
the alternative proof of Theorem~\ref{thm:matrix}. \hfill$\square$

\paragraph{Correspondence with the formal argument.}
In the modular Lean source the trace and index exchanges occur in
\textsf{SummandAxial} and \textsf{CatalogSwap}. The two directions are
chosen in \textsf{CatalogDiagonal} and \textsf{GenericDiagonal}.
The generation identity~\eqref{eq:altspread} is proved in
\textsf{SummandMoving}. Lemma~\ref{lem:altindependent} corresponds to
\textsf{Exchange.SignEntry.BandLaw.independent}.
The final argument uses \textsf{MatrixGeneration}, \textsf{MatrixLink},
\textsf{MatrixBands} and \textsf{MatrixPropagation}, assembled in
\textsf{MatrixConclusion}. The presentation here uses the preceding
sections to supply the input identities, including~\eqref{eq:altspan}.
The formal development establishes its own reductions from the
represented systems.
\clearpage
\section*{Formal verification and reproducibility}\phantomsection\label{sec:verification}
\addcontentsline{toc}{section}{Formal verification and reproducibility}
\paragraph{Scope.}
The \href{https://github.com/jlinder8787/reciprocal-information-exchange/releases/tag/lean-v1.0.0}{Lean~4 supplement (lean-v1.0.0)} accompanies the matrix classification in Theorem~\ref{thm:matrix}. Its starting point is a pair of represented simple special Jordan systems. The reduction from physical circuits to those systems in Sections~\ref{sec:local}--\ref{sec:quotient}, the insertion argument and the intervention theorems lie outside the scope of that check. The same formalization accompanied the earlier manuscript \href{https://hexagonmath.org/2701.00874v1}{Hexagon 2701.00874v1} (author's version 2).

\paragraph{Reading the statement.}
The declaration \textsf{Exchange.Orbit.Classification.\allowbreak CommonOrbit.classify} takes any base block in the nonempty finite family. For comparison with the printed theorem, the relevant definitions and conclusions are as follows.

\smallskip
{\small\noindent\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.31\linewidth}p{.64\linewidth}@{}}
\toprule
\textbf{Formal name} & \textbf{Mathematical content}\\\midrule
\textsf{System} & Real Jordan data with an associative positive inner product and unital irreducible representations. Take the Jordan trace form here.\\
\textsf{CommonOrbit} & Continuous action by conjugations, implemented by unitaries. A common real tensor row satisfies~\eqref{eq:common}. The representatives need no continuous phase choice.\\
\textsf{ReverseReadout}, \textsf{ForwardReadout} & Distinguish distinct normalized states. Every nonzero traceless direction is a multiple of such a difference. For the matrix trace normalization take a primitive idempotent as reference.\\
\textsf{Model.Full}, \textsf{Model.Matches} & Both images fill the Hermitian spaces. Each comparison with the base block uses one transpose choice shared by both sites, up to unitary changes of basis.\\
\bottomrule
\end{tabular}}

\smallskip
\noindent
The companion declaration \textsf{CommonOrbit.densityClassification} records the state bijections and uniqueness of the shared transpose choice with trace-one references. Formal checking applies to the encoded statement. The translation above and the mathematical exposition remain subject to review. Appendix~\ref{sec:alternative} explains why the formal proof does not require a verification of each lemma of the current-algebra argument.

\paragraph{Reproducing the check.}
In a Lake project with Lean and Mathlib v4.19.0, place the released \textsf{ReciprocalExchange.lean} in the project root and run the following command on one line.
\begin{center}
\footnotesize\sffamily
lake env lean -s65536 -j3 -{}-trust=0 -DwarningAsError=true ReciprocalExchange.lean
\end{center}
The final commands print the endpoint types and audit their transitive axioms. The recorded audit uses only \textsf{propext}, \textsf{Classical.choice} and \textsf{Quot.sound}. The manuscript source bundle includes the Lean file, its checksum and a separate exact-arithmetic script for the examples in Section~\ref{sec:clock} and Appendices~\ref{app:filter}--\ref{app:drift}.
\section*{AI disclosure}
The author used ChatGPT and Codex (OpenAI) extensively to develop and test proofs, search the literature, write and run computational checks, and draft and revise the manuscript. Claude (Anthropic) was used to review selected proofs, check examples and suggest improvements to the exposition. The author takes full responsibility for the contents of the paper.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\small\raggedright


\begin{thebibliography}{99}
\bibitem{Hardy} L. Hardy, Quantum theory from five reasonable axioms, \href{https://arxiv.org/abs/quant-ph/0101012v4}{arXiv:quant-ph/0101012v4} (2001).

\bibitem{MM} Ll. Masanes and M. P. M\"uller, A derivation of quantum theory from physical requirements, \href{https://doi.org/10.1088/1367-2630/13/6/063001}{New J. Phys. \textbf{13}, 063001 (2011)}, \href{https://arxiv.org/abs/1004.1483}{arXiv:1004.1483}.

\bibitem{CDP} G. Chiribella, G. M. D'Ariano and P. Perinotti, Informational derivation of quantum theory, \href{https://doi.org/10.1103/PhysRevA.84.012311}{Phys. Rev. A \textbf{84}, 012311 (2011)}, \href{https://arxiv.org/abs/1011.6451}{arXiv:1011.6451}.

\bibitem{BUW} H. Barnum, C. Ududec and J. van de Wetering,
Self-duality and Jordan structure of quantum theory follow from homogeneity and pure transitivity,
\href{https://arxiv.org/abs/2306.00362v2}{arXiv:2306.00362v2} (2026).

\bibitem{BW} H. Barnum and A. Wilce,
Local tomography and the Jordan structure of quantum theory,
\href{https://doi.org/10.1007/s10701-014-9777-1}{Found. Phys. \textbf{44}, 192 (2014)}, \href{https://arxiv.org/abs/1202.4513v2}{arXiv:1202.4513v2}.

\bibitem{BGW} H. Barnum, M. A. Graydon and A. Wilce,
Composites and Categories of Euclidean Jordan Algebras,
\href{https://doi.org/10.22331/q-2020-11-08-359}{Quantum \textbf{4}, 359 (2020)}, \href{https://arxiv.org/abs/1606.09331v3}{arXiv:1606.09331v3}.

\bibitem{Ball} Ll. Masanes, M. P. M\"uller, D. P\'erez-Garc\'ia and R. Augusiak,
Entanglement and the three-dimensionality of the Bloch ball,
J. Math. Phys. \textbf{55}, 122203 (2014), \href{https://arxiv.org/abs/1111.4060}{arXiv:1111.4060}.

\bibitem{Kato} G. Kato, M. Owari and K. Maruyama,
Algebra and Hilbert space structures induced by quantum probes,
\href{https://doi.org/10.1016/j.aop.2019.168046}{Ann. Phys. \textbf{412}, 168046 (2020)}, \href{https://arxiv.org/abs/1803.11128v3}{arXiv:1803.11128v3}.

\bibitem{Nakahira} K. Nakahira,
Two Operational Principles Single Out Quantum Theory,
\href{https://arxiv.org/abs/2605.23217v2}{arXiv:2605.23217v2} (2026).

\bibitem{Zhou} X. Zhou,
Reconstructing finite-dimensional quantum statistics from natural probabilistic postulates,
\href{https://arxiv.org/abs/2612.32878v4}{arXiv:2612.32878v4} (2026).

\bibitem{Nistal} Conjecture Lab (Jaime Nistal),
An irreducible non-embeddable probabilistic theory with reversible entanglement,
\href{https://conjectures.nist.al/papers/f12-irreducible-gpt/paper.pdf}{Conjecture Lab preprint} (3 December 2026).

\bibitem{Garner} A.~J.~P. Garner and M.~P. M\"uller,
Characterization of the probabilistic models that can be embedded in quantum theory,
\href{https://arxiv.org/abs/2004.06136v2}{arXiv:2004.06136v2} (2023).

\bibitem{MG} M. P. M\"uller and A. J. P. Garner, Testing quantum theory by generalizing noncontextuality, \href{https://doi.org/10.1103/PhysRevX.13.041001}{Phys. Rev. X \textbf{13}, 041001 (2023)}, \href{https://arxiv.org/abs/2112.09719}{arXiv:2112.09719}.

\bibitem{Shadows} H. Barnum, M. A. Graydon and A. Wilce,
Locally Tomographic Shadows (Extended Abstract),
\href{https://doi.org/10.4204/EPTCS.384.3}{Electron. Proc. Theor. Comput. Sci. \textbf{384}, 47--57 (2023)}, \href{https://arxiv.org/abs/2308.16494v1}{arXiv:2308.16494v1}.

\bibitem{Pollock} F. A. Pollock, C. Rodríguez-Rosario, T. Frauenheim, M. Paternostro and K. Modi,
Operational Markov condition for quantum processes,
\href{https://doi.org/10.1103/PhysRevLett.120.040405}{Phys. Rev. Lett. \textbf{120}, 040405 (2018)}, \href{https://arxiv.org/abs/1801.09811v1}{arXiv:1801.09811v1}.

\bibitem{Milz} S. Milz, F. A. Pollock and K. Modi,
Reconstructing open quantum system dynamics with limited control,
\href{https://doi.org/10.1103/PhysRevA.98.012108}{Phys. Rev. A \textbf{98}, 012108 (2018)}, \href{https://arxiv.org/abs/1610.02152v2}{arXiv:1610.02152v2}.

\bibitem{Taranto} P. Taranto, F. A. Pollock, S. Milz, M. Tomamichel and K. Modi,
Quantum Markov Order,
\href{https://doi.org/10.1103/PhysRevLett.122.140401}{Phys. Rev. Lett. \textbf{122}, 140401 (2019)}, \href{https://arxiv.org/abs/1805.11341v3}{arXiv:1805.11341v3}.

\bibitem{Li137} Y. Li, \emph{Quantum Reconstruction from Operational Principles}, \href{https://liyc-math.github.io/quantum-reconstruction/r000001-be05fb3540ee/monograph.pdf}{edition 137, complete monograph} (2027). Section and theorem numbers refer to this edition.

\bibitem{LiGuide} Y. Li, Reconstructing quantum theory from physical operations, \href{https://hexagonmath.org/2701.01254v1}{Hexagon 2701.01254v1} (2027).

\bibitem{Li13258} Y. Li, Quantum Reconstruction from a Short Exchange,
\href{https://hexagonmath.org/2612.13258v1}{Hexagon 2612.13258v1} (2026).

\bibitem{Li13249} Y. Li, Quantum Instruments Before Local Tomography: Retaining and Replacing Physical Carriers,
\href{https://hexagonmath.org/2612.13249v1}{Hexagon 2612.13249v1} (2026).

\bibitem{Li03937} Y. Li, Quantum State Spaces from a Single Reversible Orbit on Two Copies,
\href{https://hexagonmath.org/2612.03937v1}{Hexagon 2612.03937v1} (2026).

\bibitem{Li05347} Y. Li, Energy Conservation on Overlapping Bonds and the Complex Quantum State Space,
\href{https://hexagonmath.org/2612.05347v1}{Hexagon 2612.05347v1} (2026).

\bibitem{Li05341} Y. Li, Zero Curvature of a Local Response Table Selects Complex Quantum State Spaces,
\href{https://hexagonmath.org/2612.05341v1}{Hexagon 2612.05341v1} (2026).

\bibitem{LocalKnapp} A. W. Knapp,
\href{https://www.math.stonybrook.edu/~aknapp/books/beyond2.html}{\emph{Lie Groups Beyond an Introduction}},
2nd ed., Progress in Mathematics \textbf{140}, Birkh\"auser (2002).

\bibitem{LocalSteering} H. Barnum, C. P. Gaebler and A. Wilce,
Ensemble steering, weak self-duality, and the structure of probabilistic theories,
\href{https://doi.org/10.1007/s10701-013-9752-2}{Found. Phys. \textbf{43}, 1411--1427 (2013)}, \href{https://arxiv.org/abs/0912.5532v2}{arXiv:0912.5532v2}.

\bibitem{LocalFK} J. Faraut and A. Kor\'anyi,
\href{https://doi.org/10.1093/oso/9780198534778.001.0001}{\emph{Analysis on Symmetric Cones}},
Oxford University Press (1994).

\bibitem{LocalHelgason} S. Helgason,
\emph{Differential Geometry, Lie Groups, and Symmetric Spaces},
Academic Press (1978).

\bibitem{LocalGH} S. K. Gupta and K. E. Hare,
The smoothness of orbital measures on noncompact symmetric spaces,
\href{https://arxiv.org/abs/2009.13976}{arXiv:2009.13976v1} (2020), \href{https://doi.org/10.1017/S1446788721000033}{doi:10.1017/S1446788721000033}.

\bibitem{CYgate} S.~M. Cohen and L.~Yu,
All unitaries having operator Schmidt rank 2 are controlled unitaries,
\href{https://doi.org/10.1103/PhysRevA.87.022329}{Phys. Rev. A \textbf{87}, 022329 (2013)}.

\bibitem{DNPgate} J.~Deschamps, I.~Nechita and C.~Pellegrini,
On some classes of bipartite unitary operators,
\href{https://doi.org/10.1088/1751-8113/49/33/335301}{J. Phys. A \textbf{49}, 335301 (2016)}.

\bibitem{Loringgate} T.~A. Loring, Factorization of matrices of quaternions,
\href{https://arxiv.org/abs/1107.0500}{Expo. Math. \textbf{30}, 250--267 (2012)}.

\bibitem{HLVCgate} P.~Horodecki, M.~Lewenstein, G.~Vidal and I.~Cirac,
Operational criterion and constructive checks for the separability of low rank density matrices,
\href{https://doi.org/10.1103/PhysRevA.62.032310}{Phys. Rev. A \textbf{62}, 032310 (2000)}.

\bibitem{Molnargate} L.~Moln\'ar, Jordan triple endomorphisms and isometries of unitary groups,
\href{https://doi.org/10.1016/j.laa.2013.09.013}{Linear Algebra Appl. \textbf{439}, 3518--3531 (2013)}.

\bibitem{JMTgate} M.~H. Jafari, A.~R. Madadi and G.~Traustason,
On triple homomorphisms of Lie algebras,
\href{https://doi.org/10.1142/S0219498823501682}{J. Algebra Appl. \textbf{22}, 2350168 (2023)}.

\bibitem{LieBZ} M.~Bre\v sar and K.~Zhao,
Biderivations and commuting linear maps on Lie algebras,
\href{https://doi.org/10.5802/jolt.1031}{J. Lie Theory \textbf{28}, 885--900 (2018)}.

\bibitem{LieHu} H.~Hu, On exterior powers of reflection representations, II,
\href{https://doi.org/10.4153/S0008414X25000215}{Canad. J. Math. \textbf{78}, 2084--2106 (2026)}.

\bibitem{LieGWX} S.~Gautam, C.~Wendlandt and S.~Xu, On the uniqueness of Yangians,
\href{https://arxiv.org/abs/2506.21904v2}{arXiv:2506.21904v2} (2026),
\href{https://doi.org/10.1007/s10468-026-10434-0}{doi:10.1007/s10468-026-10434-0}.

\bibitem{LieNSS} E.~Neher, A.~Savage and P.~Senesi,
Irreducible finite-dimensional representations of equivariant map algebras,
\href{https://doi.org/10.1090/S0002-9947-2011-05420-6}{Trans. Amer. Math. Soc. \textbf{364}, 2619--2646 (2012)}.

\bibitem{Choi} M.-D. Choi, Completely positive linear maps on complex matrices,
\href{https://doi.org/10.1016/0024-3795(75)90075-0}{Linear Algebra Appl. \textbf{10}, 285--290 (1975)}.

\bibitem{DA} D. D'Alessandro,
On Quantum State Observability and Measurement,
\href{https://doi.org/10.1088/0305-4470/36/37/310}{J. Phys. A \textbf{36}, 9721--9735 (2003)}, \href{https://arxiv.org/abs/quant-ph/0307127v1}{arXiv:quant-ph/0307127v1}.

\bibitem{Pech} C. A. Rodríguez-Rosario, K. Modi and A. Aspuru-Guzik,
Linear Assignment Maps for Correlated System-Environment States,
\href{https://doi.org/10.1103/PhysRevA.81.012313}{Phys. Rev. A \textbf{81}, 012313 (2010)}, \href{https://arxiv.org/abs/0910.5568v2}{arXiv:0910.5568v2}.

\bibitem{DSW} R. Duan, S. Severini and A. Winter,
Zero-error communication via quantum channels, non-commutative graphs and a quantum Lovasz theta function,
\href{https://doi.org/10.1109/TIT.2012.2221677}{IEEE Trans. Inf. Theory \textbf{59}, 1164--1174 (2013)}, \href{https://arxiv.org/abs/1002.2514v2}{arXiv:1002.2514v2}.
\end{thebibliography}
\end{document}